\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}
\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{signed-permutation-snarks}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{signed-permutation-snarks}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.markings}
\definecolor{ink}{HTML}{174D56}
\definecolor{accent}{HTML}{9B3815}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}

\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}
\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{question}{Question}{Questions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{signed-permutation-snarks}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{signed-permutation-snarks}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{signed-permutation-snarks}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{signed-permutation-snarks}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}% (\prevgraf reads as 0 inside \write)
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@B83\endcsname{%
  Andr\'e Bouchet.
  \href{https://doi.org/10.1016/0095-8956(83)90041-2}{\emph{Nowhere-zero integral flows on a bidirected graph}}.
  J.~Combin. Theory Ser.~B \textbf{34}(3) (1983), 279--292.}
\expandafter\def\csname paper@CH67\endcsname{%
  Gary Chartrand and Frank Harary.
  \href{https://www.numdam.org/item/AIHPB_1967__3_4_433_0/}{\emph{Planar permutation graphs}}.
  Ann. Inst. H. Poincar\'e Sect.~B \textbf{3}(4) (1967), 433--438.}
\expandafter\def\csname paper@EH26\endcsname{%
  Henry Echeverr\'ia and Owen Henderschedt.
  \href{https://arxiv.org/abs/2612.06685}{\emph{Every flow-admissible signed graph has a nowhere-zero $8$-flow}}.
  Preprint, arXiv:2612.06685 (2026).}
\expandafter\def\csname paper@FF56\endcsname{%
  Lester R. Ford, Jr. and Delbert R. Fulkerson.
  \href{https://doi.org/10.4153/CJM-1956-045-5}{\emph{Maximal flow through a network}}.
  Canad. J. Math. \textbf{8} (1956), 399--404.}
\expandafter\def\csname paper@GRV26\endcsname{%
  Jan Goedgebeur, Jarne Renders and Steven Van Overberghe.
  \href{https://doi.org/10.1090/mcom/4247}{\emph{Generation of cycle permutation graphs and permutation snarks}}.
  Math. Comp., published online (2026).}
\expandafter\def\csname paper@H35\endcsname{%
  Philip Hall.
  \href{https://doi.org/10.1112/jlms/s1-10.37.26}{\emph{On representatives of subsets}}.
  J.~London Math. Soc. \textbf{10}(1) (1935), 26--30.}
\expandafter\def\csname paper@HLLL26\endcsname{%
  Miaomiao Han, Jiaao Li, You Lu and Rong Luo.
  \href{https://arxiv.org/abs/2612.40142}{\emph{A proof of Bouchet's 6-flow conjecture}}.
  Preprint, arXiv:2612.40142 (2026).}
\expandafter\def\csname paper@KM19\endcsname{%
  Anna Kompi\v{s}ov\'a and Edita M\'a\v{c}ajov\'a.
  \href{https://www.iam.fmph.uniba.sk/amuc/ojs/index.php/amuc/article/view/1312}{\emph{Flow number and circular flow number of signed cubic graphs}}.
  Acta Math. Univ. Comenian. (N.S.) \textbf{88}(3) (2019), 877--883.}
\expandafter\def\csname paper@KM22\endcsname{%
  Anna Kompi\v{s}ov\'a and Edita M\'a\v{c}ajov\'a.
  \href{https://doi.org/10.1016/j.disc.2022.112917}{\emph{Flow number and circular flow number of signed cubic graphs}}.
  Discrete Math. \textbf{345}(8) (2022), 112917.}
\expandafter\def\csname paper@N26\endcsname{%
  Kathryn Nurse.
  \href{https://arxiv.org/abs/2601.05692}{\emph{Bouchet's conjecture for cyclically $5$-edge-connected, cubic signed graphs}}.
  Preprint, arXiv:2601.05692 (2026).}
\expandafter\def\csname paper@P25\endcsname{%
  Leila Parsaei-Majd.
  \href{https://arxiv.org/abs/2510.01716}{\emph{Nowhere-zero $5$-flow on signed ladders}}.
  Preprint, arXiv:2510.01716 (2025).}
\expandafter\def\csname paper@SS15\endcsname{%
  Michael Schubert and Eckhard Steffen.
  \href{https://doi.org/10.1016/j.ejc.2015.02.007}{\emph{Nowhere-zero flows on signed regular graphs}}.
  European J.~Combin. \textbf{48} (2015), 34--47.}
\expandafter\def\csname paper@T47\endcsname{%
  William T. Tutte.
  \href{https://doi.org/10.1112/jlms/s1-22.2.107}{\emph{The factorization of linear graphs}}.
  J.~London Math. Soc. \textbf{22}(2) (1947), 107--111.}
\expandafter\def\csname paper@U26\endcsname{%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2612.10593}{\emph{Graph Puzzles V.7-preview: Signed cubic graphs with flow number $6$ and circular flow number close to $4$}}.
  Hexagon preprint 2612.10593 (2026).}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\Ff}{\mathbb{F}_5}
\newcommand{\Fx}{\mathbb{F}_5^{\times}}
\newcommand{\Phic}{\Phi_c}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\iv}[1]{[#1]}
\newcommand{\bd}{\partial}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\prv}{\operatorname{prev}}
\newcommand{\sym}{\mathbin{\triangle}}
\tikzset{
  gv/.style={circle,fill=black,inner sep=0pt,minimum size=3.4pt},
  ov/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=3.6pt,line width=.6pt},
  pe/.style={line width=.7pt},
  ne/.style={line width=.7pt,densely dashed}}

\title[Graph Puzzles V.8-preview: Nowhere-zero 5-flows on signed permutation snarks]{Graph Puzzles V.8-preview: Nowhere-zero $5$-flows on signed permutation snarks}
\author{Nikolay Ulyanov + AI-Slop}
\date{29 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles V.8-preview: Nowhere-zero 5-flows on signed permutation snarks},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
A permutation snark is a cubic graph without a proper
$3$-edge-colouring whose vertex set is covered by two disjoint
induced circuits. We prove that every flow-admissible signature of
a permutation snark admits a nowhere-zero $5$-flow, with one
exception up to switching and isomorphism: the Petersen graph whose
negative edges form a circuit of length five. For this signed graph
the flow number and the circular flow number are both equal to $6$.
Consequently the flow number $\Phi$ and the circular flow number
$\Phic$ of every flow-admissible signed permutation snark satisfy
$\Phi-\Phic\le 1$. This inequality was conjectured by
Kompi\v{s}ov\'a and M\'a\v{c}ajov\'a for all flow-admissible signed
cubic graphs, and it fails for some signed cubic graphs with edge
cuts of size two. The $5$-flows are obtained from flows over the
field with five elements, which we construct from perfect matchings
of auxiliary graphs and lift to the integers by a further perfect
matching. Cyclic edge cuts of size four are treated by induction on
the length of the two circuits. The same conclusion holds, without
any assumption on edge colourings, for cyclically $5$-edge-connected
cubic graphs that are covered by two disjoint induced circuits of
odd length.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
A \emph{signed graph} $(G,\sigma)$ is a graph $G$ together with a
\emph{signature} $\sigma\colon E(G)\to\set{1,-1}$. Bouchet~\bothcite[-1.4cm]{B83}
began the systematic study of nowhere-zero flows on signed graphs. A
flow assigns to the two ends of every edge $e$ real numbers $z$ and
$-\sigma(e)z$, the \emph{contributions} of $e$ at its ends, in such a
way that the contributions at every vertex sum to zero. For a real
number $r\ge 2$, a \emph{circular $r$-flow} is a flow with
$1\le\abs{z}\le r-1$ on every edge, and a \emph{nowhere-zero
$k$-flow} is a circular $k$-flow all of whose contributions are
integers. A signed graph is \emph{flow-admissible} if it has a
nowhere-zero $k$-flow for some integer $k$. The \emph{flow number}
$\Phi(G,\sigma)$ of a flow-admissible signed graph is the least such
$k$, and its \emph{circular flow number} $\Phic(G,\sigma)$ is the
infimum of the numbers $r$ for which it has a circular $r$-flow.
Bouchet conjectured that $\Phi(G,\sigma)\le 6$ for every
flow-admissible signed graph, and Han, Li, Lu and
Luo~\bothcite[-2.6cm]{HLLL26} recently gave a proof of this
conjecture.

If all edges are positive, then $\Phi=\lceil\Phic\rceil$. For signed
graphs the two numbers can differ by more. Kompi\v{s}ov\'a and
M\'a\v{c}ajov\'a~\bothcite[-1.0cm]{KM22} studied them for cubic
graphs. By a theorem of Schubert and Steffen~\bothcite{SS15}, quoted
as Theorem~3 in~\citep{KM22}, the circular flow number of a
flow-admissible signed cubic graph is either $3$ or at least $4$.
Theorem~2 of~\citep{KM22} states that $\Phi=3$ if and only if
$\Phic=3$, that $\Phi=4$ implies $\Phic=4$, and that $\Phi=5$ implies
$4\le\Phic\le 5$. The case $\Phi=6$ led them to the following
conjecture.

\Needspace{5\baselineskip}
\begin{conjecture}[Kompi\v{s}ov\'a and M\'a\v{c}ajov\'a~\citep{KM22}]\label{conj:gap}
Every flow-admissible signed cubic graph $(G,\sigma)$ satisfies
$\Phi(G,\sigma)-\Phic(G,\sigma)\le 1$.
\end{conjecture}

\Cref{conj:gap} is Conjecture~4 of~\citep{KM22}, and it was first
stated in~\bothcite[-0.5cm]{KM19}. It is false: for every integer $n\ge 3$ there is a
connected bridgeless signed cubic graph on $6n$ vertices with
$\Phi=6$ and $\Phic=4+2/n$~\bothcite{U26}. Each of these graphs has
an edge cut of size $2$. This leaves the question raised in~\citep{U26}
for $3$-edge-connected signed cubic graphs. In this paper we
prove it for a class of cyclically $4$-edge-connected cubic graphs.

A \emph{display} of a cubic graph $G$ consists of two disjoint
induced circuits that together cover $V(G)$. These circuits are the
\emph{rims}, and the remaining edges, the \emph{spokes}, form a
perfect matching between the rims. The two rims have the same
length, the \emph{length} of the display. A cubic graph with a
display is a \emph{cycle permutation graph}. Chartrand and
Harary~\bothcite[-0.9cm]{CH67} introduced this construction. A cycle
permutation graph without a proper $3$-edge-colouring is a
\emph{permutation snark}. The Petersen graph is the smallest one,
and Goedgebeur, Renders and Van Overberghe~\bothcite[-0.4cm]{GRV26}
generated all permutation snarks with at most $46$ vertices. Let
$P^{\sigma}$ denote the Petersen graph with a signature whose
negative edges are the five edges of a circuit of length $5$. Since
the automorphism group of the Petersen graph acts transitively on
its circuits of length $5$, the signed graph $P^{\sigma}$ is
determined up to isomorphism.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:main}
Let $G$ be a permutation snark and let $\sigma$ be a flow-admissible
signature of $G$. Then $(G,\sigma)$ has a nowhere-zero $5$-flow,
unless $(G,\sigma)$ is isomorphic after switching to $P^{\sigma}$.
\end{theorem}

Switching is recalled in \Cref{sec:prelim}. It preserves both flow
numbers. The signed graph $P^{\sigma}$ is flow-admissible, and
$\Phi(P^{\sigma})=\Phic(P^{\sigma})=6$ by Theorem~5
of~\citep{KM22}. Hence \Cref{thm:main} determines the flow-admissible
signed permutation snarks without a nowhere-zero $5$-flow.

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:gap}
Every flow-admissible signed graph $(G,\sigma)$ whose underlying
graph $G$ is a permutation snark satisfies
$\Phi(G,\sigma)-\Phic(G,\sigma)\le 1$.
\end{corollary}

\begin{proof}
If $\Phic(G,\sigma)<4$, then $\Phic(G,\sigma)=3$ by the theorem of
Schubert and Steffen, and $\Phi(G,\sigma)=3$ by Theorem~2
of~\citep{KM22}. If $\Phic(G,\sigma)\ge 4$ and $(G,\sigma)$ has a
nowhere-zero $5$-flow, then $\Phi(G,\sigma)-\Phic(G,\sigma)\le 5-4$.
By \Cref{thm:main} the remaining case is $P^{\sigma}$ up to switching
and isomorphism. The difference is then $0$.
\end{proof}

The proof of \Cref{thm:main} uses the absence of a
$3$-edge-colouring in one place only. For rims of odd length it can
be replaced by a connectivity assumption. A cubic graph is
\emph{cyclically $5$-edge-connected} if no set of fewer than five
edges separates two of its circuits.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:c5}
Let $G$ be a cyclically $5$-edge-connected cubic graph with a
display of odd length, and let $\sigma$ be a flow-admissible
signature of $G$. Then $(G,\sigma)$ has a nowhere-zero $5$-flow,
unless $(G,\sigma)$ is isomorphic after switching to $P^{\sigma}$.
\end{theorem}

Some hypothesis of this kind is needed. The cube has a display of
length $4$, and with three pairwise non-adjacent negative edges, one
in each of its three directions, it has flow number
$6$~\citep{KM22}. Parsaei-Majd~\bothcite{P25} proved that every
flow-admissible signed circular ladder with rims of length at least
$5$ has a nowhere-zero $5$-flow \citep[Theorem~2.8]{P25}. In a circular
ladder the two rims carry the spokes in the same cyclic order.
Nurse~\bothcite{N26} proved Bouchet's conjecture for
cyclically $5$-edge-connected signed cubic graphs before the general
proof~\citep{HLLL26}. Neither $6$-flow theorem is used in this
paper.

\paragraph{Method.}
Write $\Ff$ for the field with five elements. A flow over $\Ff$ is
defined like a real flow, with contributions in $\Ff$. We first
show (\Cref{lem:lift}) that on a cycle permutation graph of length
at least $4$ every nowhere-zero flow over $\Ff$, for any signature,
can be replaced by a nowhere-zero $5$-flow with the same residues.
The choice of the integer representatives is a perfect matching of
an auxiliary graph, and its existence follows from the theorem of
Tutte~\bothcite{T47} on perfect matchings. Echeverr\'ia and
Henderschedt~\bothcite{EH26} lift flows modulo $6$ in a similar way.
The proof of \Cref{lem:lift} uses only cubicity, $3$-edge-connectivity
and the fact that every $3$-edge cut isolates a vertex.

The flows over $\Ff$ are also found by perfect matchings. After
switching, the values of a flow along a rim form a sequence of
elements of $\Ff\setminus\set{0}$ in which consecutive terms differ
by the value of a spoke. We look for sequences that take two
prescribed values at even positions and two at odd positions, and a
perfect matching of a graph built from the two rims and the spokes
selects one of the two values at each position
(\Cref{sec:encoding}). When there is no such matching, Tutte's
theorem yields a set of vertices whose removal leaves too many
components of odd order. Because every edge cut of the graph is
large, this set has a rigid form (\Cref{lem:four}), and comparing
the forms obtained from different attempts gives a contradiction or
determines the display. Two steps use the bipartite case of the
same principle, the theorem of Hall~\bothcite{H35}, and one uses the
integral form of the max-flow min-cut theorem of Ford and
Fulkerson~\bothcite{FF56}.

A signature of a display has one of three types according to the
signs of the two rims. If both rims are negative, a perfect matching
gives a nowhere-zero $4$-flow directly (\Cref{sec:matchings}). If
both are positive, we argue by induction on the length; this is the
only case in which the missing $3$-edge-colouring is used
(\Cref{sec:positive}). If the rims have opposite signs, the proof
again proceeds by induction and takes up
\Cref{sec:mixed,sec:blocks,sec:tests,sec:shores,sec:moving}; the
signed graph $P^{\sigma}$ is of this type. In both inductive cases a
cyclic edge cut of size $4$ splits off a part of the display that
can be replaced by a single spoke or removed altogether, and
\Cref{sec:local} shows which values on the four cut edges extend to
a flow on the removed part.
\adaptivemeasure

\section{Signed displays}\label{sec:prelim}

Graphs are finite and simple unless otherwise specified. For a statement $S$ we write
$\iv{S}$ for the number that is $1$ if $S$ holds and $0$ otherwise.

\subsection{Flows and switching}

Let $(G,\sigma)$ be a signed graph and let $\Gamma$ be one of the
additive groups $\ZZ$, $\RR$ and $\Ff$. A \emph{$\Gamma$-flow} of
$(G,\sigma)$ assigns an element $z(e,v)\in\Gamma$, the
\emph{contribution} of $e$ at $v$, to every edge $e$ and each of its
two ends $v$, such that
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=3.2em]
\item\label{F1} $z(e,v')=-\sigma(e)\,z(e,v)$ for the two ends $v,v'$
of every edge $e$, and
\item\label{F2} the contributions at every vertex sum to zero.
\end{enumerate}
The flow is \emph{nowhere-zero} if all contributions are non-zero.
The flows of the Introduction are the $\RR$-flows, and a nowhere-zero
$k$-flow is a $\ZZ$-flow with $1\le\abs{z(e,v)}\le k-1$ throughout.
Reducing a nowhere-zero $5$-flow modulo $5$ gives a nowhere-zero
$\Ff$-flow.

\emph{Switching} at a vertex $v$ replaces $\sigma$ by the signature
that differs from $\sigma$ exactly on the edges incident with $v$,
and replaces a flow $z$ by the flow that differs from $z$ in the
sign of the contributions at $v$. Conditions \ref{F1} and \ref{F2}
are preserved. Two signatures are \emph{switching equivalent} if one
arises from the other by a sequence of switchings. Switching
equivalent signatures have the same nowhere-zero $k$-flows, circular
$r$-flows and nowhere-zero $\Ff$-flows up to the signs of the
contributions. The \emph{sign} of a circuit is the product of the
signs of its edges; it does not change under switching.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:path}
Let $P$ be a path of a signed graph $(G,\sigma)$. Some sequence of
switchings at vertices of $P$ makes all edges of $P$ positive. If
$C$ is a circuit and $e$ an edge of $C$, some sequence of switchings
at vertices of $C$ makes all edges of $C-e$ positive, and then
$\sigma(e)$ is the sign of $C$.
\end{lemma}

\begin{proof}
Let $P=v_0v_1\cdots v_m$. For $j=1,\dots,m$ in turn, switch at $v_j$
if the edge $v_{j-1}v_j$ is negative at that moment. The switching
at $v_j$ does not affect the edges $v_0v_1,\dots,v_{j-2}v_{j-1}$.
The second statement follows by applying the first to the path
$C-e$.
\end{proof}

A signature need not be flow-admissible. The only obstruction that
occurs in this paper is a single negative edge.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:onenegative}
A signed graph with exactly one negative edge is not flow-admissible.
\end{lemma}

\begin{proof}
Add condition \ref{F2} over all vertices of a $\ZZ$-flow $z$. By
\ref{F1} the two contributions of a positive edge cancel, and the two
contributions of the negative edge $e$ are equal. Hence
$2z(e,v)=0$ for an end $v$ of $e$, and $z$ is not nowhere-zero.
\end{proof}

\subsection{Displays}

Let $G$ be a cubic graph with a display of length $n\ge 3$, with rims
$C_A$ and $C_B$. We number the spokes $s_1,\dots,s_n$ and write $a_i$
and $b_i$ for the ends of $s_i$ on $C_A$ and on $C_B$. The elements
of $V=\set{1,\dots,n}$ are the \emph{labels}. Two labels $i,j$ are
\emph{$A$-adjacent} if $a_ia_j$ is an edge and \emph{$B$-adjacent} if
$b_ib_j$ is an edge. Thus the display amounts to two cyclic orders
$A$ and $B$ of $V$, and conversely any two cyclic orders of a set of
$n\ge 3$ labels arise from a display. A non-empty proper subset $I$
of $V$ is an \emph{$A$-arc} if the vertices $a_i$, $i\in I$, induce a
path of $C_A$; a \emph{$B$-arc} is defined in the same way. A
\emph{common interval} is a set of labels that is both an $A$-arc and
a $B$-arc. It is \emph{nontrivial} if $2\le\abs{I}\le n-2$. The
complement of a common interval is a common interval. For a set $I$
of labels let $X_I=\set{a_i,b_i:i\in I}$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:structure}
Let $G$ be a cubic graph with a display of length $n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every edge cut of $G$ has at least three edges. If $n\ge 4$,
a cut with exactly three edges has a single vertex on one side.
\item If $G$ has no proper $3$-edge-colouring, then $n$ is odd,
$n\ge 5$, and no two labels are both $A$-adjacent and $B$-adjacent.
\item If $I$ is a nontrivial common interval, then exactly four
edges leave $X_I$, and both $G[X_I]$ and $G-X_I$ contain circuits.
In particular a cyclically $5$-edge-connected graph with a display
has no nontrivial common interval, and its display has length at
least $5$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $X$ be a non-empty proper subset of $V(G)$. If $X$ contains
some but not all vertices of a rim, at least two edges of that rim
leave $X$. So at least four edges leave $X$ if this happens for both
rims. Suppose it happens for $C_A$ only. Replacing $X$ by its
complement if necessary, we may assume that $X\subseteq V(C_A)$.
Then the $\abs{X}$ spokes at $X$ and at least two edges of $C_A$
leave $X$, which gives at least three edges, and exactly three only
if $\abs{X}=1$. Finally, if $X$ is the vertex set of a rim, the $n$
spokes leave $X$.

(b) If $n$ is even, colour the spokes with one colour and the edges
of each rim alternately with two others. Suppose that the labels
$i,j$ are both $A$-adjacent and $B$-adjacent. The paths $C_A-a_ia_j$
and $C_B-b_ib_j$ together with the spokes $s_i$ and $s_j$ form a
Hamilton circuit of $G$. Colour its edges alternately with two
colours and the remaining edges, which form a perfect matching, with
a third. If $n=3$, any two labels are adjacent in both orders. Hence
a graph without a proper $3$-edge-colouring has $n$ odd, $n\ge 5$,
and no such pair of labels.

(c) No spoke leaves $X_I$. On each rim the labels of $I$ form a path
with at least two vertices, and exactly two edges of the rim, one at
each end of this path, leave $X_I$. So exactly four edges leave
$X_I$. Let $a_ia_j$ be an edge of the path of $C_A$ on $I$. The path
of $C_B$ on $I$ contains a path from $b_i$ to $b_j$. The edge
$a_ia_j$, the spokes $s_i$ and $s_j$ and this path form a circuit of
$G[X_I]$. The complement of $I$ is also a nontrivial common
interval, so $G-X_I$ contains a circuit as well. Finally, the $n$
spokes separate the two rims, so $n\ge 5$ if $G$ is cyclically
$5$-edge-connected.
\end{proof}

\subsection{The three types of signatures}

Let $\sigma$ be a signature of $G$. By \Cref{lem:path} a rim can be
switched so that all its edges are positive if and only if its sign
is positive, and a rim of odd length can be switched so that all its
edges are negative if and only if its sign is negative. We treat the
three possible combinations of rim signs separately. Recall that an
$\Ff$-flow is a flow with contributions in the field $\Ff$.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:nn}
Let $G$ have a display of odd length. If both rims are negative in
$(G,\sigma)$, then $(G,\sigma)$ has a nowhere-zero $4$-flow.
\end{proposition}

Suppose that both rims are positive, and switch so that all rim
edges are positive. Let $N$ be the set of labels $i$ for which the
spoke $s_i$ is negative. Switching at all vertices of $C_B$ replaces
$N$ by $V\setminus N$ and leaves the rim edges positive. If
$\abs{N}=1$ or $\abs{V\setminus N}=1$, then $\sigma$ is switching
equivalent to a signature with exactly one negative edge, and
$(G,\sigma)$ is not flow-admissible by \Cref{lem:onenegative}. When
$n$ is odd, exactly one of the sets $N$ and $V\setminus N$ has an odd
number of elements. We call it the \emph{odd class} $\cO$ and its
complement the \emph{even class} $\cE$. So $\abs{\cO}\ge 3$ for
every flow-admissible signature with two positive rims.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:pp}
Let $G$ have a display of odd length $n\ge 5$ and let $\sigma$ be a
signature for which both rims are positive and $\abs{\cO}\ge 3$.
Suppose that $G$ has no proper $3$-edge-colouring, or that the
display has no nontrivial common interval. Then $(G,\sigma)$ has a
nowhere-zero $\Ff$-flow.
\end{proposition}

Suppose finally that the rims have opposite signs, and name them so
that $C_A$ is positive and $C_B$ is negative. Switch so that all
edges of $C_A$ are positive, and then at the vertices $b_i$ of the
negative spokes, so that all spokes are positive. All negative edges
now lie on $C_B$. Let $D=D(G,\sigma)$ be their number. It is odd
because $C_B$ is negative. A switching that keeps the edges of $C_A$
and the spokes positive is a switching at all vertices or at none, so
$D$ depends only on $\sigma$ and the display. If $D=1$, then
$(G,\sigma)$ is not flow-admissible by \Cref{lem:onenegative}.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:pn}
Let $G$ have a display of odd length $n\ge 3$ and let $\sigma$ be a
signature for which $C_A$ is positive, $C_B$ is negative and $D\ge 3$.
Then $(G,\sigma)$ has a nowhere-zero $\Ff$-flow, unless $n=5$, $D=5$
and no two labels are both $A$-adjacent and $B$-adjacent.
\end{proposition}

In the exceptional case $(G,\sigma)$ is $P^{\sigma}$ up to switching and isomorphism.
To see this, number the labels so that $A$ is the cyclic order
$(1,2,3,4,5)$, and read labels modulo $5$. Five of the ten pairs of
labels are $A$-adjacent, and the five $B$-adjacent pairs are
different from these. Hence the $B$-adjacent pairs are the five pairs
$\set{i,i+2}$, and the edges of $G$ are $a_ia_{i+1}$, $a_ib_i$ and
$b_ib_{i+2}$ for $1\le i\le 5$. This is the Petersen graph. After the
switching described above all negative edges lie on $C_B$, and their
number is $D=5$. So they are the five edges of $C_B$, which is a
circuit of length $5$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:lift}
Let $G$ be a cubic graph with a display of length $n\ge 4$ and let
$\sigma$ be any signature of $G$. For every nowhere-zero $\Ff$-flow
$z$ of $(G,\sigma)$ there is a nowhere-zero $5$-flow $z'$ of
$(G,\sigma)$ with $z'(e,v)\equiv z(e,v)\pmod 5$ for all $e$ and $v$.
\end{lemma}

\Cref{prop:nn} and \Cref{lem:lift} are proved in
\Cref{sec:matchings}, \Cref{prop:pp} in \Cref{sec:positive}, and
\Cref{prop:pn} in
\Cref{sec:mixed,sec:blocks,sec:tests,sec:shores,sec:moving}.

\begin{proof}[Proof of \Cref{thm:main,thm:c5}]
Let $G$ be a permutation snark, or a cyclically $5$-edge-connected
cubic graph with a display of odd length, and fix a display. Its
length $n$ is odd and at least $5$, by \Cref{lem:structure}(b) in the
first case and by \Cref{lem:structure}(c) in the second. In the
second case the display has no nontrivial common interval. Let
$\sigma$ be a flow-admissible signature. If both rims are negative,
\Cref{prop:nn} gives a nowhere-zero $4$-flow, which is a nowhere-zero
$5$-flow. If both rims are positive, then $\abs{\cO}\ge 3$, and
\Cref{prop:pp} gives a nowhere-zero $\Ff$-flow. If the rims have
opposite signs, then $D\ge 3$, and \Cref{prop:pn} gives a
nowhere-zero $\Ff$-flow unless $(G,\sigma)$ is $P^{\sigma}$ up to
switching and isomorphism. By \Cref{lem:lift} a nowhere-zero $\Ff$-flow yields a
nowhere-zero $5$-flow.
\end{proof}

\subsection{Strips and currents}

The proofs of \Cref{prop:pp,prop:pn} work with the values of a flow
along the rims. The following notion isolates the part of a display
between four rim edges.

A \emph{strip} $T=(\alpha,\beta,\rho)$ consists of two linear orders
$\alpha=(\alpha_1,\dots,\alpha_m)$ and
$\beta=(\beta_1,\dots,\beta_m)$ of a set $I$ of $m\ge 1$ labels, the
\emph{rows} of $T$, and a map $\rho\colon I\to\set{1,-1}$. We call
$m$ the \emph{length} of $T$ and $\rho_i$ the \emph{ratio} of the
label $i$. The \emph{$\alpha$-rank} of $\alpha_j$ is $j$, and the
\emph{$\beta$-rank} of $\beta_k$ is $k$. The two sets
$\set{i:\rho_i=1}$ and $\set{i:\rho_i=-1}$ are the \emph{ratio
classes}; $T$ is \emph{constant} if one of them is empty. A
\emph{current system} on $T$ consists of elements
$x_0,\dots,x_m$ and $y_0,\dots,y_m$ of $\Fx=\Ff\setminus\set{0}$
such that every label $i$, of $\alpha$-rank $j$ and $\beta$-rank $k$,
satisfies
\begin{equation}\label{eq:ratio}
  y_k-y_{k-1}=\rho_i\,(x_j-x_{j-1})\ne 0 .
\end{equation}
The elements $x_j$ and $y_k$ are the \emph{currents}, the difference
$x_j-x_{j-1}$ is the \emph{increment} at $i$ on the first row, and
$y_k-y_{k-1}$ is the increment at $i$ on the second row. The
\emph{boundary} of the current system is the quadruple
$(x_0,x_m;y_0,y_m)$. A quadruple $(x,x';y,y')$ of elements of $\Fx$
\emph{extends over $T$} if it is the boundary of a current system on
$T$. We call it a \emph{through quadruple} if $x'=x$ and $y'=y$, and
a \emph{jump of ratio $\tau$}, for $\tau\in\set{1,-1}$, if
$y'-y=\tau(x'-x)\ne 0$. A strip of length $1$ whose label has ratio
$\tau$ is extended exactly by the jumps of ratio $\tau$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:symmetry}
Suppose that $(x,x';y,y')$ extends over $T=(\alpha,\beta,\rho)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $c\in\Fx$ the quadruple $(cx,cx';cy,cy')$ extends
over $T$.
\item The quadruple $(-x',-x;y,y')$ extends over the strip obtained
by reversing the row $\alpha$, and $(x,x';-y',-y)$ extends over the
strip obtained by reversing the row $\beta$.
\item The quadruple $(x,x';-y,-y')$ extends over
$(\alpha,\beta,-\rho)$.
\item The quadruple $(y,y';x,x')$ extends over
$(\beta,\alpha,\rho)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $(x_j)$, $(y_k)$ be a current system with the given boundary.
The required current systems are $(cx_j)$, $(cy_k)$ for (a), the
sequences $(-x_{m-j})$, $(y_k)$ for the first part of (b), the
sequences $(x_j)$, $(-y_k)$ for (c), and $(y_k)$, $(x_j)$ for (d).
In (b) the label of rank $j$ on the reversed row has the increment
$-x_{m-j}+x_{m-j+1}$, which is its increment on the row $\alpha$.
\end{proof}

A \emph{block} of $T$ is a non-empty set $J\subseteq I$ whose labels
occupy consecutive ranks in both rows. The \emph{restriction} $T|J$
is the strip formed by the labels of $J$ in the orders of $\alpha$
and $\beta$, with their ratios. If $J$ occupies the $\alpha$-ranks
$p+1,\dots,p+\ell$ and the $\beta$-ranks $q+1,\dots,q+\ell$, every
current system on $T$ restricts to a current system on $T|J$ with
boundary $(x_p,x_{p+\ell};y_q,y_{q+\ell})$. For
$\tau\in\set{1,-1}$ let $T/_{\!\tau}J$ be the strip in which the
labels of $J$ are replaced, in both rows, by one new label of ratio
$\tau$, and for $J\ne I$ let $T-J$ be the strip in which they are
deleted. The strip $T$ is \emph{primitive} if it has no block $J$
with $2\le\abs{J}<m$. A strip of length $2$ is primitive.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:glue}
Let $J$ be a block of a strip $T$, with $\alpha$-ranks
$p+1,\dots,p+\ell$ and $\beta$-ranks $q+1,\dots,q+\ell$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $(x_j)$, $(y_k)$ be a current system on $T/_{\!\tau}J$. If
$(x_p,x_{p+1};y_q,y_{q+1})$ extends over $T|J$, then $T$ has a
current system with the same boundary as $(x_j)$, $(y_k)$.
\item Let $J\ne I$ and let $(x_j)$, $(y_k)$ be a current system on
$T-J$. If $(x_p,x_p;y_q,y_q)$ extends over $T|J$, then $T$ has a
current system with the same boundary as $(x_j)$, $(y_k)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Insert the currents of the extension over $T|J$ between $x_p$ and
$x_{p+1}$ and between $y_q$ and $y_{q+1}$ in (a), and at $x_p$ and
$y_q$ in (b). Condition \eqref{eq:ratio} holds at the labels of $J$
by the choice of the extension and at all other labels because their
increments have not changed.
\end{proof}

We now relate strips to displays. Let $\alpha$ and $\beta$ be linear
orders of $V$ that list the labels along the rims, so that
$a_{\alpha_1}a_{\alpha_2}\cdots a_{\alpha_n}$ and
$b_{\beta_1}b_{\beta_2}\cdots b_{\beta_n}$ are paths of $C_A$ and
$C_B$. The edges $e_A=a_{\alpha_n}a_{\alpha_1}$ and
$e_B=b_{\beta_n}b_{\beta_1}$ are the \emph{closing edges}. A
signature $\sigma$ is \emph{in cut form} with respect to
$(\alpha,\beta)$ if all rim edges other than the closing edges are
positive. Then $\varepsilon_A=\sigma(e_A)$ and
$\varepsilon_B=\sigma(e_B)$ are the signs of the rims. By
\Cref{lem:path} every signature is switching equivalent to one in cut
form with respect to $(\alpha,\beta)$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:currents}
Let $\sigma$ be in cut form with respect to $(\alpha,\beta)$, and
put $\rho_i=-\sigma(s_i)$ for $i\in V$. Then $(G,\sigma)$ has a
nowhere-zero $\Ff$-flow if and only if the strip
$(\alpha,\beta,\rho)$ has a current system with
\begin{equation}\label{eq:closing}
  x_0=\varepsilon_A x_n \qquad\text{and}\qquad y_0=\varepsilon_B y_n .
\end{equation}
\end{lemma}

\begin{proof}
Let $z$ be a nowhere-zero $\Ff$-flow. Put
$x_j=z(a_{\alpha_j}a_{\alpha_{j+1}},a_{\alpha_j})$ for $1\le j<n$,
$x_n=z(e_A,a_{\alpha_n})$ and $x_0=-z(e_A,a_{\alpha_1})$. Then
$x_0=\varepsilon_Ax_n$ by \ref{F1}. Since the edges of the path
$a_{\alpha_1}\cdots a_{\alpha_n}$ are positive, the two rim edges at
$a_{\alpha_j}$ contribute $-x_{j-1}$ and $x_j$ there, for every
$1\le j\le n$. By \ref{F2} the spoke at this vertex contributes
$x_{j-1}-x_j$. Define $y_0,\dots,y_n$ in the same way on $C_B$. For
a label $i$ of ranks $j$ and $k$, condition \ref{F1} for the spoke
$s_i$ reads $y_{k-1}-y_k=\rho_i(x_{j-1}-x_j)$, which is
\eqref{eq:ratio}. Conversely, a current system with
\eqref{eq:closing} defines a nowhere-zero $\Ff$-flow by the same
formulas.
\end{proof}

We call a current system with \eqref{eq:closing} \emph{closed}. Let
$I$ be a common interval of the display. We can choose $\alpha$ and
$\beta$ so that $I$ is an initial segment of both; then the closing
edges are rim edges that leave $X_I$, and $I$ is a block of the
strip $(\alpha,\beta,\rho)$. The ratios on $I$ depend on these
choices only as follows. Reversing the direction of a positive rim
does not change them. Reversing the direction of a negative rim, or
choosing the other edge of that rim leaving $X_I$ as closing edge,
requires a switching at all vertices of the path on $I$ in that rim,
which multiplies all ratios on $I$ by $-1$. So the sizes of the two
ratio classes of $I$, as an unordered pair, are determined by
$\sigma$ and $I$, and so is the property of being constant. We say
that $I$ is primitive or constant if the strip
$(\alpha,\beta,\rho)|I$ has this property.

If $J$ is a block of $(\alpha,\beta,\rho)$ with $\abs{V\setminus
J}\ge 2$, the strip $(\alpha,\beta,\rho)/_{\!\tau}J$, together with the
signs $\varepsilon_A$, $\varepsilon_B$, describes a display of length
$n-\abs{J}+1\ge 3$ with a signature in cut form, and for
$\abs{V\setminus J}\ge 3$ the strip $(\alpha,\beta,\rho)-J$ describes
a display of length $n-\abs{J}$ in the same way. We say that the
smaller display arises by \emph{replacing} $J$ by a label of ratio
$\tau$, or by \emph{erasing} $J$. The signs of the rims are the same
as before. By \Cref{lem:glue} a closed current system on the smaller
display yields one on the original display whenever the relevant
quadruple extends over the restriction to $J$.

\section{Perfect matchings}\label{sec:matchings}

For a graph $H$ and a set $S\subseteq V(H)$ let $o(H-S)$ be the
number of components of $H-S$ with an odd number of vertices. By
Tutte's theorem~\citep{T47}, $H$ has a perfect matching if and only
if $o(H-S)\le\abs{S}$ for every $S\subseteq V(H)$. A set $S$ with
$o(H-S)>\abs{S}$ is a \emph{Tutte set} of $H$. For a set
$X\subseteq V(H)$ we write $\bd X$ for the set of edges with exactly
one end in $X$. If $w$ assigns a positive integer to every edge, the
\emph{weight} of a set of edges is the sum of the values of $w$ on
it, and the \emph{weighted degree} of a vertex is the weight of the
set of edges incident with it. Weights are used only for counting;
matchings are matchings of the graph $H$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:weighted}
Let $H$ be a graph, let $w$ assign a positive integer to every edge,
and let $d\ge 1$. Suppose that every vertex has weighted degree $d$
and that $\bd X$ has weight at least $d$ for every set $X$ with an
odd number of vertices. Then $H$ has a perfect matching.
\end{lemma}

\begin{proof}
Let $S\subseteq V(H)$. For every odd component $K$ of $H-S$ the set
$\bd V(K)$ has weight at least $d$, and its edges join $K$ to $S$.
The edges at $S$ have total weight at most $d\abs{S}$. Hence
$o(H-S)\le\abs{S}$.
\end{proof}

\begin{proof}[Proof of \Cref{lem:lift}]
Let $z$ be a nowhere-zero $\Ff$-flow of $(G,\sigma)$ and let
$r(e,v)\in\set{1,2,3,4}$ be the representative of $z(e,v)$. The
three representatives at a vertex have a sum that is divisible by
$5$ and lies between $3$ and $12$, so the sum is $5$ or $10$. A
switching at a vertex replaces the representatives there by
$5-r(e,v)$. After switching at all vertices with sum $10$ every sum
equals $5$. A nowhere-zero $5$-flow with the required residues for
the new signature gives one for $\sigma$ when the switchings are
undone. So we may assume that all sums are $5$. By \ref{F1} the two
representatives of a negative edge are equal, and those of a
positive edge add up to $5$.

Let $H$ be the graph obtained from $G$ by subdividing every positive
edge $e$ once, by a new vertex $t_e$. Give a negative edge $e$ of
$G$ the weight $r(e,v)$, where $v$ is an end of $e$, and for a
positive edge $e$ give the edge $vt_e$ of $H$ the weight $r(e,v)$,
for both ends $v$ of $e$. Then every vertex of $H$ has weighted
degree $5$. For an end $v$ of an edge $e$ of $G$ let $h(e,v)$ be the
edge of $H$ at $v$ that is $e$ or a part of $e$. Suppose that $M$ is
a perfect matching of $H$, and put
\[
  z'(e,v)=r(e,v)-5\,\iv{h(e,v)\in M}.
\]
Exactly one edge of $M$ contains $v$, so the values $z'(e,v)$ at $v$
sum to $5-5=0$. For a negative edge $h(e,v)=e$ at both ends, so its
two values are equal. For a positive edge $e$ with ends $u,v$ the
vertex $t_e$ is matched to exactly one of them, say to $v$, and then
$z'(e,v)=r(e,v)-5=-r(e,u)=-z'(e,u)$. Thus $z'$ is a $\ZZ$-flow with
values between $-4$ and $4$ that are congruent to $z$ modulo $5$.

It remains to find $M$ by \Cref{lem:weighted} with $d=5$. The sum of
all representatives is $5\abs{V(G)}$, an even number. A negative
edge contributes an even number to it and a positive edge
contributes $5$. So the number of positive edges is even, and $H$
has an even number of vertices. Let $X\subseteq V(H)$ have an odd
number of vertices. The weight of $\bd X$ is $5\abs{X}$ minus twice
the weight of the edges inside $X$, so it is odd, and we have to
exclude the values $1$ and $3$. The complement of $X$ is also odd
and has the same boundary. If $X$ or its complement consists of
vertices $t_e$ only, the boundary contains all edges at these
vertices and has weight at least $5$. Otherwise the set $Y$ of
vertices of $G$ in $X$ is a non-empty proper subset of $V(G)$. By
\Cref{lem:structure}(a) at least three edges of $G$ leave $Y$. Each
of them is an edge of $\bd X$ or is subdivided into two edges, one
of which lies in $\bd X$. So $\bd X$ has weight at least $3$, with
equality only if exactly three edges of $G$ leave $Y$ and each of
them gives an edge of $\bd X$ of weight $1$. In this case
\Cref{lem:structure}(a) shows that $Y$ or its complement is a single
vertex $v$; passing to the complement of $X$ if necessary, let
$Y=\set{v}$. The edges of $G$ that leave $Y$ are the three edges at
$v$. A negative edge $e$ at $v$ lies in $\bd X$ itself, so
$r(e,v)=1$. For a positive edge $e$ at $v$ one of the two edges at
$t_e$ lies in $\bd X$ and has weight $1$. These two edges have the
weights $r(e,v)$ and $5-r(e,v)$, so $r(e,v)$ is $1$ or $4$. Thus all
three representatives at $v$ are congruent to $1$ modulo $3$, and
their sum is divisible by $3$. But this sum is $5$. This contradiction
completes the proof.
\end{proof}

\begin{proof}[Proof of \Cref{prop:nn}]
Since both rims are negative and have odd length, we can switch so
that all rim edges are negative. Let $q$ be the number of positive
spokes. A switching at all vertices of $C_B$ keeps the rim edges
negative and replaces $q$ by $n-q$. As $n$ is odd, we may assume that
$q$ is even. Let $H$ arise from $G$ by subdividing every positive
spoke $s_i$ once, by a vertex $t_i$. Give the rim edges weight $1$
and the negative spokes and the two parts of every positive spoke
weight $2$. All weighted degrees are $4$, and $H$ has $2n+q$
vertices, an even number.

Let $X\subseteq V(H)$ have an odd number of vertices. As $H$ has an
even number of vertices, $X$ and its complement are not empty. The
weight of $\bd X$ is even. If $X$ or its complement consists of
vertices $t_i$ only, this weight is at least $4$. Otherwise at least
three edges of $G$ leave the set of vertices of $G$ in $X$, by
\Cref{lem:structure}(a), and as in the previous proof each of them
gives an edge of $\bd X$. So the weight is at least $3$ and, being
even, at least $4$. By \Cref{lem:weighted} the graph $H$ has a
perfect matching $M$.

Give every rim edge the contribution $-3$ at both ends if it belongs
to $M$, and $1$ at both ends otherwise. Let $v$ be a vertex of $G$.
If $v$ is matched along a rim edge, the two rim edges contribute
$-2$ in total at $v$, and we let the spoke at $v$ contribute $2$. If
not, they contribute $2$, and we let the spoke contribute $-2$. Then
\ref{F2} holds, and \ref{F1} holds for the rim edges. A negative
spoke belongs to $M$ or both its ends are matched along rim edges,
so its two contributions are equal. For a positive spoke $s_i$ the
vertex $t_i$ is matched to exactly one end of $s_i$, so exactly one
end of $s_i$ is matched along a rim edge and the two contributions
are $2$ and $-2$. This is a nowhere-zero $4$-flow.
\end{proof}

\section{Currents from perfect matchings}\label{sec:encoding}

For an integer $j\ge 0$ and $c\in\set{0,1}$ let
\begin{equation}\label{eq:h}
  h_j(c)=2\,(-1)^j(1+c)\in\Ff .
\end{equation}
Thus $h_j(0)=2$ and $h_j(1)=4$ for even $j$, while $h_j(0)=3$ and
$h_j(1)=1$ for odd $j$. For $j\ge 1$ and $c,c'\in\set{0,1}$ with
$c+c'\le 1$ we have $h_j(c')-h_{j-1}(c)=2(-1)^j(2+c+c')$, and since
$4=-1$ and $6=1$ in $\Ff$,
\begin{equation}\label{eq:step}
  h_j(c')-h_{j-1}(c)=(-1)^{\,j-1+c+c'} .
\end{equation}
We shall look for current systems whose currents on a row are
$d\,h_j(c_j)$ for a fixed $d\in\Fx$ and bits $c_j$ without two
consecutive ones. Such bits are the same as a matching of a path,
and condition \eqref{eq:ratio} turns into the requirement that the
matchings of the two rows fit together to a perfect matching of the
following graph.

Let $T=(\alpha,\beta,\rho)$ be a strip of length $m\ge 2$ on the
label set $I$, and let $t\colon I\to\set{0,1}$. The \emph{matching
graph} $H(T,t)$ has vertices $u_1,\dots,u_m$ and $v_1,\dots,v_m$,
the \emph{row vertices}, and a vertex $w_i$ for every label $i$ with
$t_i=1$. Its edges are the \emph{row edges} $u_ju_{j+1}$ and
$v_kv_{k+1}$ for $1\le j,k<m$ and, for every label $i$ of
$\alpha$-rank $j$ and $\beta$-rank $k$, the edge $u_jv_k$ if $t_i=0$
and the two edges $u_jw_i$ and $w_iv_k$ if $t_i=1$. These one or two
edges form the \emph{spoke path} of $i$. The vertices $u_1$, $u_m$,
$v_1$, $v_m$ are the \emph{ends} of $H(T,t)$. For a set $J$ of
labels we write $t(J)\in\set{0,1}$ for the residue of
$\sum_{i\in J}t_i$ modulo $2$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:encode}
Let $d\in\Fx$ and $\lambda\in\set{1,-1}$, and suppose that every
label $i$, of $\alpha$-rank $j$ and $\beta$-rank $k$, has
\begin{equation}\label{eq:phase}
  t_i\equiv j+k+\iv{\rho_i\ne\lambda}\pmod 2 .
\end{equation}
Let $Q$ be a set of ends such that $H(T,t)-Q$ has a perfect matching.
Then the quadruple
\[
 \bigl(d\,h_0(\iv{u_1\in Q}),\;d\,h_m(\iv{u_m\in Q});\;
 \lambda d\,h_0(\iv{v_1\in Q}),\;\lambda d\,h_m(\iv{v_m\in Q})\bigr)
\]
extends over $T$.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $H(T,t)-Q$. Put
$c_0=\iv{u_1\in Q}$, $c_m=\iv{u_m\in Q}$ and
$c_j=\iv{u_ju_{j+1}\in M}$ for $1\le j<m$, and define
$c'_0,\dots,c'_m$ in the same way on the second row. Let
$x_j=d\,h_j(c_j)$ and $y_k=\lambda d\,h_k(c'_k)$. For a row vertex
$u_j$ let $p(u_j)=c_{j-1}+c_j$. If $u_j\in Q$, then $u_j$ is an end,
no edge of $M$ contains it, and $p(u_j)=1$. Otherwise $p(u_j)$ is the
number of row edges of $M$ at $u_j$, which is $0$ or $1$. The same
holds for $p(v_k)=c'_{k-1}+c'_k$. By \eqref{eq:step},
\[
 x_j-x_{j-1}=d\,(-1)^{j-1+p(u_j)},\qquad
 y_k-y_{k-1}=\lambda d\,(-1)^{k-1+p(v_k)} .
\]
Let $i$ be a label of ranks $j$ and $k$. If $t_i=0$, then either
$u_jv_k\in M$ and $p(u_j)=p(v_k)=0$, or neither $u_j$ nor $v_k$ is
matched along the spoke path and $p(u_j)=p(v_k)=1$. If $t_i=1$, the
vertex $w_i$ is matched to exactly one of $u_j$ and $v_k$; this
vertex has $p=0$ and the other one has $p=1$. In both cases
$p(u_j)+p(v_k)\equiv t_i$, and by \eqref{eq:phase} the quotient of
the two increments is $\lambda(-1)^{j+k+t_i}=\rho_i$. This is
\eqref{eq:ratio}.
\end{proof}

When $t$ is given by \eqref{eq:phase} we say that $t$ \emph{has
multiplier $\lambda$}. For a block $J$ occupying the $\alpha$-ranks
$p,\dots,p+\ell-1$ and the $\beta$-ranks $q,\dots,q+\ell-1$ the two
sums of ranks over $J$ add up to $\ell(p+q)+\ell(\ell-1)$, so
\begin{equation}\label{eq:blocksum}
  t(J)\equiv \ell\,(p+q)+\abs{\set{i\in J:\rho_i\ne\lambda}}\pmod 2 .
\end{equation}
In particular, if all labels of $J$ have the same ratio, then
$t(J)\equiv\ell\,(p+q+\iv{\rho_i\ne\lambda})$, which is $0$ for even
$\ell$.

\subsection{Failed matchings}

Let $\cJ$ be a set of pairwise disjoint blocks of $T$, each with at
least two labels. The \emph{compressed rows} $\alpha/\cJ$ and
$\beta/\cJ$ are the sequences obtained from $\alpha$ and $\beta$ by
replacing the labels of every $J\in\cJ$ by the single entry $J$. An
\emph{obstruction} for $(T,t,Q)$, where $Q$ is a set of ends, is a
triple $(\cJ,s_\alpha,s_\beta)$ in which $s_\alpha$ and $s_\beta$
assign $0$ or $1$ to the entries of $\alpha/\cJ$ and of
$\beta/\cJ$, such that
\begin{enumerate}[label=\textup{(O\arabic*)},leftmargin=3.2em]
\item\label{O1} $t(J)=1$ and $s_\alpha(J)=s_\beta(J)=0$ for every
$J\in\cJ$;
\item\label{O2} consecutive entries of $\alpha/\cJ$ have different
values of $s_\alpha$, and consecutive entries of $\beta/\cJ$ have
different values of $s_\beta$;
\item\label{O3} the first entry of $\alpha/\cJ$ has $s_\alpha=1$ if
and only if $u_1\in Q$, the last entry has $s_\alpha=1$ if and only
if $u_m\in Q$, and the same holds for $\beta/\cJ$ with $v_1$ and
$v_m$;
\item\label{O4} $s_\alpha(i)+s_\beta(i)\equiv 1+t_i\pmod 2$ for
every label $i$ outside the blocks of $\cJ$.
\end{enumerate}
The blocks of $\cJ$ are the \emph{blocks of the obstruction}.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:four}
Let $T$ be a strip of length $m\ge 2$, let $t\colon I\to\set{0,1}$,
and let $Q$ be a set of ends of $H=H(T,t)$ with
$\abs{Q}\equiv\sum_i t_i\pmod 2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\abs{Q}\le 1$, then $H-Q$ has a perfect matching.
\item If $\abs{Q}=2$ and $H-Q$ has no perfect matching, there is an
obstruction for $(T,t,Q)$.
\item Let $Q$ consist of both ends of one row and one end $e$ of the
other row, and let $Q'$ arise from $Q$ by replacing $e$ by the other
end of its row. If neither $H-Q$ nor $H-Q'$ has a perfect matching,
there is an obstruction for $(T,t,Q\cup Q')$.
\end{enumerate}
\end{lemma}

\begin{proof}
Give the row edges weight $1$ and all other edges weight $2$. Every
vertex has weighted degree $4$, except the four ends, which have
weighted degree $3$. For a set $S$ of vertices and a component $K$
of $H-S$, the \emph{cost} $c(K)$ is the weight of $\bd V(K)$ plus
the number of ends in $K$. A \emph{run} of $K$ is a maximal set of
vertices of $K$ that are consecutive on one row. At each of the two
extremities of a run either a row edge leaves $K$ or the extreme
vertex is an end, so every run contributes $2$ to $c(K)$. Call a
label \emph{split} by $K$ if $K$ contains some but not all vertices
of its spoke path; then an edge of weight $2$ of this path lies in
$\bd V(K)$. Hence
\begin{equation}\label{eq:cost}
  c(K)\ge 2\cdot(\text{number of runs of }K)
       +2\cdot(\text{number of labels split by }K).
\end{equation}
We claim that $c(K)\ge 4$, and that $c(K)=4$ only in the following
cases:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $K$ is a single vertex;
\item $K$ consists of one row vertex $u_j$ or $v_k$ and the vertex
$w_i$ of its label;
\item $K$ consists of all row vertices and all vertices $w_i$ of the
labels of a block.
\end{enumerate}
If $K$ has no row vertex, it is a single vertex $w_i$, of cost $4$.
If $K$ has row vertices on one row only, each of their labels is
split, so \eqref{eq:cost} gives $c(K)\ge 4$, with equality only if
$K$ has a single row vertex; this is case (i) or (ii). If $K$ meets
both rows, it has at least two runs, and $c(K)=4$ only if it has one
run on each row and splits no label. Then the two runs carry the
same labels, which form a block, and we are in case (iii).

Now let $H-Q$ have no perfect matching, with $\abs{Q}\le 2$. The
graph $H-Q$ has $2m+\sum_it_i-\abs{Q}$ vertices, an even number. Let
$S_0$ be a Tutte set of $H-Q$ that is maximal under inclusion, and
put $S=S_0\cup Q$. The number of vertices of $H-S$ has the parity of
$\abs{S_0}$ and also that of $o(H-S)$. Hence
\begin{equation}\label{eq:odd}
  o(H-S)\ge\abs{S_0}+2=\abs{S}-\abs{Q}+2 .
\end{equation}
Let $e_S$ be the number of ends in $S$ and $w_S$ the weight of the
edges with both ends in $S$. Adding the weighted degrees over $S$
shows that the costs of all components of $H-S$ sum to
\begin{equation}\label{eq:total}
  (4\abs{S}-e_S)-2w_S+(4-e_S)\le 4\abs{S}+4-2\abs{Q},
\end{equation}
because $e_S\ge\abs{Q}$. As every component costs at least $4$,
there are at most $\abs{S}+1-\abs{Q}/2$ components. With
\eqref{eq:odd} this gives $\abs{Q}\ge 2$, which proves (a). In (b)
equality holds throughout: $e_S=2$, so $Q$ is the set of ends in
$S$; $w_S=0$, so $S$ is independent; and every component of $H-S$
is odd and has cost $4$.

In the situation of (c), let $Q_0$ be the set of the two ends in
$Q\cap Q'$; by the symmetry between the rows we may assume that
$Q_0=\set{v_1,v_m}$. Let $H'$ arise from $H$ by adding a vertex $z$
joined to $u_1$ and to $u_m$ by edges of weight $1$. A perfect
matching of $H'-Q_0$ contains $zu_1$ or $zu_m$, and removing this
edge leaves a perfect matching of $H-Q$ or of $H-Q'$. So $H'-Q_0$
has no perfect matching, and it has an even number of vertices. Let
$S_0$ be a maximal Tutte set of $H'-Q_0$ and $S=S_0\cup Q_0$; as
before, $o(H'-S)\ge\abs{S_0}+2=\abs{S}$. In $H'$ the only ends are
$v_1$ and $v_m$, which lie in $S$, and $z$ has weighted degree $2$.
So the costs of the components of $H'-S$ sum to
\begin{equation}\label{eq:totalz}
  4\abs{S}-2-2\,\iv{z\in S}-2w_S .
\end{equation}
The lower bound $c(K)\ge 4$ remains true in $H'$ for every component $K$
other than the single vertex $z$, where runs on the first row are
now taken on the circuit $zu_1\cdots u_m$. This is clear if
$z\notin K$. If $z\in K$ and $K$ does not contain the whole circuit,
the run through $z$ contributes $2$, and a label with its first-row
vertex in $K$ is split or gives a run on the second row. If $K$
contains the whole circuit, the labels $\beta_1$ and $\beta_m$ are
split, because $v_1,v_m\in S$. In each case $c(K)\ge 4$. By
\eqref{eq:totalz}, $z\in S$ would leave at most $\abs{S}-1$
components. So $z\notin S$, and by the same count the single vertex
$z$ is a component of cost $2$. The other components then number at
most $\abs{S}-1$, and together with $z$ there are at least
$\abs{S}$ odd components. Hence $w_S=0$, all components are odd, and
all except $z$ have cost $4$. Both neighbours $u_1,u_m$ of $z$ lie
in $S$. We discard $z$ and regard $S$ as a subset of $V(H)$; it
contains all four ends.

In (b) and in (c) all components of $H-S$ are odd, so case (ii),
where $K$ has two vertices, does not occur. Moreover, no component
$K$ of $H-S$ with more than one vertex has a vertex $x$ with exactly
one neighbour $x'$ in $K$. Otherwise add $x'$ to $S_0$. The component
$K$ is replaced by the single vertex $x$ and by components with
$\abs{K}-2$ vertices in total, an odd number, so the number of odd
components grows by at least $1$, and $S_0\cup\set{x'}$ is a larger
Tutte set. This excludes blocks with a single label in case (iii),
where $K$ would be the spoke path. So every component of $H-S$ is a
single vertex or consists of the row vertices and the vertices $w_i$
of a block $J$ with at least two labels; in the latter case
$2\abs{J}+\sum_{i\in J}t_i$ is odd, that is, $t(J)=1$.

Let $\cJ$ be the set of these blocks, let $s_\alpha(J)=s_\beta(J)=0$
for $J\in\cJ$, and for a label $i$ outside the blocks, of ranks $j$
and $k$, let $s_\alpha(i)=\iv{u_j\in S}$ and
$s_\beta(i)=\iv{v_k\in S}$. Then \ref{O1} holds. Two row vertices
that are adjacent on a row and lie outside $S$ belong to the same
component, which then has more than one vertex. So of two
consecutive entries of a compressed row at most one is a block, a
label next to a block has its row vertex in $S$, and of two
consecutive labels exactly one has its row vertex in $S$, because
$S$ is independent. This is \ref{O2}. The ends in $S$ are the ends
in $Q$ in case (b) and all four ends in case (c), and a vertex of
$S$ lies in no block; this gives \ref{O3}. Finally let $i$ be a
label outside the blocks. No two vertices of its spoke path that are
adjacent both lie in $S$, and no two of them both lie outside $S$,
since the component containing them would be a block containing $i$.
So membership in $S$ alternates along the spoke path, which has
$1+t_i$ edges, and \ref{O4} follows.
\end{proof}

We shall use obstructions through the following two observations.
Let $(\cJ,s_\alpha,s_\beta)$ be an obstruction for $(T,t,Q)$. By
\ref{O2} and \ref{O3} the entry at position $c$ of $\alpha/\cJ$ has
\begin{equation}\label{eq:alt}
  s_\alpha\equiv\iv{u_1\in Q}+c-1\pmod 2 ,
\end{equation}
and the number of entries of $\alpha/\cJ$ is odd if and only if
$\iv{u_1\in Q}=\iv{u_m\in Q}$; the same holds for $\beta$. Moreover,
a label of $\alpha$-rank $j$ outside the blocks stands at a position
$c$ of $\alpha/\cJ$ with
\begin{equation}\label{eq:pos}
  c\equiv j+(\text{number of blocks of even size before it in
  }\alpha)\pmod 2 ,
\end{equation}
because a block with $\ell$ labels takes $\ell$ ranks and one
position. In particular, if all blocks of the obstruction have odd
size, then positions and ranks have the same parity, and $m$ has the
parity of the number of entries.

\section{Extension over a strip}\label{sec:local}

This section collects the quadruples that are known to extend over a
strip. The first lemma is used for strips that come from common
intervals of a display.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:easy}
Let $T=(\alpha,\beta,\rho)$ be a strip of length $m$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $m$ be odd, let $T$ be primitive or constant, and let
$\tau$ be the ratio of an odd number of labels. Then every jump of
ratio $\tau$ extends over $T$.
\item Let $m$ be even, let both ratio classes have even size, and
let $T$ be primitive or constant. Then every through quadruple
extends over $T$. So does every jump $(x,x';y,y')$ of a ratio that
some label has, provided that $x'\ne -x$ and $y'\ne -y$.
\item Let $m$ be even and let both ratio classes have odd size. Then
$(2,1;1,1)$ and $(4,3;1,1)$ extend over $T$.
\end{enumerate}
\end{lemma}

\begin{proof}
In each case we choose $d$, $\lambda$ and a set $Q$ of ends, let $t$
be the function with multiplier $\lambda$, and apply
\Cref{lem:encode} to the graph $H=H(T,t)$. By \eqref{eq:blocksum}
for $J=I$,
\begin{equation}\label{eq:total-bits}
  \textstyle\sum_{i\in I}t_i\equiv\abs{\set{i:\rho_i\ne\lambda}}\pmod 2 .
\end{equation}
When $H-Q$ has no perfect matching and $\abs{Q}=2$,
\Cref{lem:four}(b) gives an obstruction $(\cJ,s_\alpha,s_\beta)$. We
use two facts about it. First, if $Q$ contains an end of the first
row, then $I\notin\cJ$, because by \ref{O1} and \ref{O3} the only
entry of $\alpha/\set{I}$ would have $s_\alpha=0$ and $s_\alpha=1$;
the same holds for the second row. Secondly, if $T$ is primitive
then $\cJ\subseteq\set{I}$, and if $T$ is constant then every block
of $\cJ$ has odd size, by \ref{O1} and the remark after
\eqref{eq:blocksum}. Hence, whenever $T$ is primitive or constant
and $Q$ is not empty, ranks and positions have the same parity in
both rows by \eqref{eq:pos}, and both compressed rows have a number
of entries of the parity of $m$.

(a) For $m=1$ the statement was noted in \Cref{sec:prelim}. Let
$m\ge 3$, let $(x,x';y,y')$ be a jump of ratio $\tau$, and put
$\delta=x'-x$. Since $x$ and $x+\delta$ are non-zero, $x/\delta$ is
$2$, $1$ or $3$. Recall that $h_0$ takes the values $2,4$ and that
$h_m$ takes the values $3,1$. Accordingly
\[
  (x,x')=(2\delta,3\delta),\qquad
  (x,x')=(-4\delta,-3\delta),\qquad
  (x,x')=(-2\delta,-\delta) ,
\]
so $(x,x')=(d\,h_0(c),d\,h_m(c'))$ with $d=\delta$ and $c=c'=0$ in
the first case, with $d=-\delta$, $c=1$, $c'=0$ in the second, and
with $d=-\delta$, $c=0$, $c'=1$ in the third. Thus
$d=(-1)^{c+c'}\delta$ and $c+c'\le 1$. In the same way
$(y,y')=(d'h_0(e),d'h_m(e'))$ with $d'=(-1)^{e+e'}\tau\delta$ and
$e+e'\le 1$. Let $Q$ consist of the ends $u_1$, $u_m$, $v_1$, $v_m$
for which $c$, $c'$, $e$, $e'$, respectively, equals $1$, and let
$\lambda=\tau(-1)^{\abs{Q}}$, so that $d'=\lambda d$. If $\abs{Q}$
is even, then $\lambda=\tau$ and the sum \eqref{eq:total-bits} is
even; if $\abs{Q}$ is odd, then $\lambda=-\tau$ and it is odd. So
\Cref{lem:four} applies. If $\abs{Q}\le 1$, there is a perfect
matching. If $\abs{Q}=2$, then $Q$ has exactly one end in each row.
An obstruction would have an even number of entries in each
compressed row, whereas this number has the parity of $m$. So there
is a perfect matching in all cases, and \Cref{lem:encode} shows that
$(x,x';y,y')$ extends.

(b) Here $h_0$ and $h_m$ both take the values $2,4$, and the sum
\eqref{eq:total-bits} is even for both values of $\lambda$. Let
$(x,x;y,y)$ be a through quadruple, and let $d=x/2$. If $y=\pm x$,
let $\lambda=y/x$ and $Q=\emptyset$; then $y=2\lambda d$, and
\Cref{lem:four}(a) gives a perfect matching. Otherwise $y=\pm 2x$;
let $\lambda=y/(2x)$ and $Q=\set{v_1,v_m}$, so that $y=4\lambda d$.
By \ref{O2} and \ref{O3} an obstruction would have an odd number of
entries in $\beta/\cJ$, whereas $m$ is even. In both cases
\Cref{lem:encode} gives the extension.

Now let $(x,x';y,y')$ be a jump of ratio $\tau$ with $x'\ne-x$ and
$y'\ne-y$, where $\tau$ is the ratio of some label. Then $x'/x$ is
$2$ or $3$. If $x'=2x$, then $(x,x')=(2d,4d)$ for $d=x/2$; if
$x'=3x$, then $(x,x')=(4d,2d)$ for $d=x'/2$. Let $a=0$ in the first
case and $a=1$ in the second. Then $(x,x')=(d\,h_0(a),d\,h_m(1-a))$
and $x'-x=(-1)^a\,2d$. Define $d'$ and $b$ in the same way for
$(y,y')$. Then $(-1)^b\,2d'=\tau(-1)^a\,2d$, so $d'=\lambda d$ for
$\lambda=\tau(-1)^{a+b}$. Let $Q$ consist of $u_1$ if $a=1$ and of
$u_m$ if $a=0$, together with $v_1$ if $b=1$ and $v_m$ if $b=0$.
Suppose that $H-Q$ has no perfect matching, and take an obstruction.
Let $i$ be a label outside its blocks, of ranks $j$ and $k$. By
\eqref{eq:alt}, and since ranks and positions have the same parity,
$s_\alpha(i)\equiv a+j-1$ and $s_\beta(i)\equiv b+k-1$. By \ref{O4}
and \eqref{eq:phase},
\[
  a+b+j+k\equiv 1+t_i\equiv 1+j+k+\iv{\rho_i\ne\lambda}\pmod 2 .
\]
So $\rho_i\ne\lambda$ if and only if $a+b$ is even, which means that
$\rho_i=-\tau$. If $T$ is primitive, the obstruction has no blocks,
and no label has ratio $\tau$. If $T$ is constant, all labels have
ratio $\tau$, and the first or the last entry of $\alpha/\cJ$ has
$s_\alpha=1$, so it is a label outside the blocks. Both conclusions
are absurd. Hence $H-Q$ has a perfect matching, and
\Cref{lem:encode} gives the extension.

(c) For the first quadruple let $d=3$, $\lambda=1$ and
$Q=\set{u_1}$; for the second let $d=2$, $\lambda=-1$ and
$Q=\set{u_m}$. In both cases $\lambda d=3$, and the quadruple of
\Cref{lem:encode} is $(3\cdot 4,3\cdot 2;3\cdot 2,3\cdot 2)=(2,1;1,1)$
in the first case and $(2\cdot 2,2\cdot 4;3\cdot 2,3\cdot 2)=(4,3;1,1)$
in the second. The sum \eqref{eq:total-bits} is odd, so
\Cref{lem:four}(a) gives the perfect matching.
\end{proof}

\subsection{Compressing blocks in a matching graph}

Let $T=(\alpha,\beta,\rho)$ be a strip, let $t\colon I\to\set{0,1}$,
and let $\cJ$ be a set of pairwise disjoint blocks of $T$, each with
at least two labels, such that $\alpha/\cJ$ has at least two
entries. We write $T/\cJ$ for a strip whose rows are $\alpha/\cJ$
and $\beta/\cJ$, with the entries as labels; the ratios of the new
labels will be specified when they matter. Let $t/\cJ$ agree with
$t$ on the labels outside the blocks and take the value $t(J)$ on
$J\in\cJ$. The ends of $H(T/\cJ,t/\cJ)$ are identified with those of
$H(T,t)$: the first vertex of the first row with $u_1$, and so on.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:compress}
Suppose that every $J\in\cJ$ has one of the following properties.
\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=3.2em]
\item\label{C1} $t(J)=1$.
\item\label{C2} $t(J)=0$, the size of $J$ is odd, and $t(J')=0$ for
every block $J'\subseteq J$ of $T$ of even size.
\end{enumerate}
Let $Q$ be a set of ends. If $H(T/\cJ,t/\cJ)-Q$ has a perfect
matching, then so has $H(T,t)-Q$.
\end{lemma}

By the remark after \eqref{eq:blocksum}, the last condition of
\ref{C2} holds if all labels of $J$ have the same ratio and $t$ has
a multiplier.

\begin{proof}
Let $M'$ be a perfect matching of $H(T/\cJ,t/\cJ)-Q$, and let
$J\in\cJ$. Let $u'$ and $v'$ be the row vertices of the entry $J$,
and consider the graph $H_J=H(T|J,t|J)$, which is a subgraph of
$H(T,t)$. Let $Q_J$ contain the first vertex of the first row of
$H_J$ if $u'$ is matched in $M'$ to the preceding row vertex, or if
$u'$ is the first vertex of its row and lies in $Q$; let $Q_J$
contain the last vertex of that row if $u'$ is matched to the
following row vertex, or is the last vertex of its row and lies in
$Q$. Define the ends of the second row in $Q_J$ in the same way from
$v'$. Thus $Q_J$ has no end in the first row if $u'$ is matched
along the spoke path of $J$, and one end otherwise. If $t(J)=1$, the
middle vertex of the spoke path is matched to exactly one of $u'$
and $v'$, so $\abs{Q_J}=1$, and $H_J-Q_J$ has a perfect matching by
\Cref{lem:four}(a). Let $t(J)=0$. If $u'v'\in M'$, then
$Q_J=\emptyset$, and \Cref{lem:four}(a) applies again. Otherwise
$Q_J$ has exactly one end in each row. If $H_J-Q_J$ had no perfect
matching, an obstruction for it would have an even number of entries
in each compressed row. Its blocks $J'$ are blocks of $T$ with
$t(J')=1$, so they have odd size by \ref{C2}, and the number of
entries would have the parity of $\abs{J}$, which is odd. So
$H_J-Q_J$ has a perfect matching $M_J$ in all cases.

A perfect matching of $H(T,t)-Q$ is now formed by the matchings
$M_J$, the edges of $M'$ on the spoke paths of the labels outside
the blocks, and, for every row edge of $M'$, the row edge of
$H(T,t)$ that joins the last vertex of the earlier entry to the
first vertex of the later one.
\end{proof}

\subsection{An integral test}

In two places we need currents that the matching graph does not
provide. There all ratios can be made equal to $1$, and currents are
sought among the integers $1,2,3,4$ with increments $\pm 1$.

A \emph{segment} $(u;i_1,\dots,i_\ell;u')$ consists of a sequence of
$\ell\ge 0$ distinct labels and two numbers $u,u'\in\set{1,2,3,4}$
such that $u'-u\equiv\ell\pmod 2$, and $u'=u$ if $\ell=0$. Its
\emph{gaps} are numbered $0,\dots,\ell$; the gaps $1,\dots,\ell-1$
are \emph{inner}. The \emph{allowed set} of the gap $j$ is $\set{u}$
for $j=0$, $\set{u'}$ for $j=\ell$, and consists of the two elements
of $\set{1,2,3,4}$ congruent to $u+j$ modulo $2$ if $j$ is inner.
Let $c^-_j$ and $c^+_j$ be the least and the greatest element of the
allowed set of the gap $j$. A \emph{run} is a non-empty set of labels
$\set{i_{p+1},\dots,i_q}$ at consecutive places of one segment. Its
\emph{maximal gain} is $c^+_q-c^-_p$ and its \emph{minimal gain} is
$c^-_q-c^+_p$.

A \emph{segment problem} on a set $I$ of labels consists of two
families of segments, the \emph{first row} and the \emph{second
row}, such that every label occurs exactly once in each row and the
sum of the differences $u'-u$ over the segments of the first row
equals the corresponding sum for the second row. A \emph{solution}
is a map $\varepsilon\colon I\to\set{1,-1}$ such that for every
segment $(u;i_1,\dots,i_\ell;u')$ of either row the numbers
$c_j=u+\varepsilon_{i_1}+\dots+\varepsilon_{i_j}$, $0\le j\le\ell$,
lie in $\set{1,2,3,4}$ and $c_\ell=u'$. For a set $X$ of labels let
$M(X)$ be the sum of the maximal gains of the maximal runs of $X$ in
the first row, and let $m(X)$ be the sum of the minimal gains of the
maximal runs of $X$ in the second row.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:net}
If a segment problem on $I$ has no solution, there are sets
$X,Y\subseteq I$ with
\begin{equation}\label{eq:net}
  m(Y)-M(X)-\abs{X\sym Y}\ge 2 .
\end{equation}
\end{lemma}

\begin{proof}
In a solution the number $c_j$ lies in the allowed set of the gap
$j$, by parity. So a solution is the same as a choice of numbers
$f_g\in\set{0,1}$ for the inner gaps $g$ and $f_i\in\set{0,1}$ for
the labels $i$, with $c_g=c^-_g+2f_g$ and $\varepsilon_i=2f_i-1$,
that satisfies the following equations, in which $f_g=0$ for gaps
that are not inner. If the label $i$ stands between the gaps $g^-$
and $g^+$ of a segment of the first row, then
\[
  f_{g^-}+f_i-f_{g^+}=d(a_i),\qquad
  d(a_i)=\tfrac12\bigl(c^-_{g^+}-c^-_{g^-}+1\bigr),
\]
and if it stands between the gaps $g^-$ and $g^+$ of a segment of
the second row, then
\[
  f_{g^+}-f_{g^-}-f_i=d(b_i),\qquad
  d(b_i)=\tfrac12\bigl(c^-_{g^-}-c^-_{g^+}-1\bigr).
\]
The numbers $d(a_i)$ and $d(b_i)$ are integers, since consecutive
gaps have allowed sets of different parity.

Let $N$ be the directed graph with vertices $a_i$ and $b_i$ for
$i\in I$ and the following arcs: for every inner gap of the first
row an arc from $a_i$ to $a_{i'}$, where $i$ is the label before the
gap and $i'$ the label after it; for every inner gap of the second
row an arc from $b_{i'}$ to $b_i$, with $i$ before and $i'$ after
the gap; and for every label $i$ an arc from $b_i$ to $a_i$. The
equations say that $f$, as a function on the arcs with values in
$\set{0,1}$, has at every vertex $v$ of $N$ an inflow that exceeds
the outflow by $d(v)$. The sum of all $d(v)$ is half the difference
of the two sums of $u'-u$ in the definition of a segment problem,
hence zero.

Add to $N$ a source with an arc of capacity $-d(v)$ to every vertex
$v$ with $d(v)<0$, and a sink with an arc of capacity $d(v)$ from
every vertex $v$ with $d(v)>0$, and give the arcs of $N$ capacity
$1$. Let $\Delta$ be the total capacity of the arcs at the source,
which is also that of the arcs at the sink. An integral flow of
value $\Delta$ from the source to the sink restricts to a function
$f$ as required. If the problem has no solution, the integral form
of the max-flow min-cut theorem~\citep{FF56} gives a set $W$ of
vertices of $N$ such that the arcs leaving $W$ together with the
source have total capacity less than $\Delta$. This capacity is the
number $\operatorname{out}(W)$ of arcs of $N$ leaving $W$, plus the
sum of $d(v)$ over the vertices $v\in W$ with $d(v)>0$, plus the sum
of $-d(v)$ over the vertices $v\notin W$ with $d(v)<0$. Hence
\[
  \operatorname{out}(W)+\sum_{v\in W}d(v)\le -1 .
\]
Let $X=\set{i:a_i\in W}$ and $Y=\set{i:b_i\in W}$. For a maximal run
of $X$ between the gaps $p<q$ of a segment of the first row, the
numbers $-2d(a_i)$ sum to $c^-_p-c^-_q$ minus the size of the run.
An arc of the first row leaves $W$ exactly at the gap $q$ of such a
run when this gap is inner; then $c^+_q-c^-_q=2$, and otherwise
$c^+_q=c^-_q$. So the first row contributes $-M(X)-\abs{X}$ to
$-2\operatorname{out}(W)-2\sum_{v\in W}d(v)$. In the same way the
second row contributes $m(Y)+\abs{Y}$; here an arc leaves $W$ at the
gap $p$ before a maximal run. The arcs from $b_i$ to $a_i$ that
leave $W$ are those with $i\in Y\setminus X$. Altogether
\[
  2\le -2\operatorname{out}(W)-2\sum_{v\in W}d(v)
     =m(Y)-M(X)+\abs{Y}-\abs{X}-2\abs{Y\setminus X} ,
\]
and the right side equals $m(Y)-M(X)-\abs{X\sym Y}$.
\end{proof}

The first application of \Cref{lem:net} concerns strips in which all
ratios are equal.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:oddthrough}
Let $T$ be a strip of odd length $m\ge 3$ in which all ratios are
$1$. Then $(x,x;x,x)$ extends over $T$ for every $x\in\Fx$.
\end{lemma}

\begin{proof}
By \Cref{lem:symmetry}(a) we may take $x=2$. Suppose first that
$\alpha_1=\beta_m$ and $\alpha_m=\beta_1$. The labels other than
$\alpha_1$ and $\alpha_m$ form a block $J$ of odd size $m-2$, and
$(3,1;3,1)$ is a jump of ratio $1$. By \Cref{lem:easy}(a) it extends
over the constant strip $T|J$. Together with $x_0=y_0=2$ and
$x_m=y_m=2$ this is a current system on $T$: the labels $\alpha_1$
and $\alpha_m$ have increment $1$ in both rows.

Otherwise $\alpha_1\ne\beta_m$ or $\beta_1\ne\alpha_m$, and by
\Cref{lem:symmetry}(d) we may assume the former. Let $r=\alpha_1$,
and let $\beta=(L,r,R)$, where $R$ is not empty. Let $a\in\set{0,1}$
be the common parity of $\abs{L}$ and $\abs{R}$. Consider the
segment problem on $I\setminus\set{r}$ with the first row
$(4;\alpha_2,\dots,\alpha_m;2)$ and the second row consisting of
$(2;L;2-a)$ and $(4-a;R;2)$. All segments satisfy the parity
condition, $L$ is empty only if $a=0$, and both rows have total
difference $-2$. A solution gives a current system on $T$ with
boundary $(2,2;2,2)$ in which $r$ has increment $2$ in both rows and
every other label has the increment $\varepsilon_i$ in both rows.

Suppose that there is no solution, and let $X,Y$ be as in
\Cref{lem:net}. A run lies between two gaps $p<q$ of its segment, so $p$ is not
the last gap and $q$ is not the gap $0$. In the segment $(2;L;2-a)$
every gap other than the gap $0$ has $c^-_j\le 2$ and every gap
other than the last has $c^+_j\ge 2$, so every run has minimal gain
at most $0$. In $(4-a;R;2)$ every gap other than the gap $0$ has
$c^-_j\le 2$ and every gap other than the last has $c^+_j\ge 3$, so
every run has minimal gain at most $-1$.
Hence $m(Y)\le 0$, and $m(Y)\le-1$ if $Y$ contains a label of $R$.
In the first row the gap $0$ has allowed set $\set{4}$, the last gap
has $\set{2}$, and an inner gap has $c^-_j\le 2$ and $c^+_j\ge 3$. So
a run has maximal gain at least $3-4=-1$ if it begins at the gap $0$
and does not contain all labels, at least $2-2=0$ if it ends at the
last gap and does not begin at the gap $0$, and at least $3-2=1$ if it
lies between inner gaps. A set $X$ has at most one maximal run of each
of the first two kinds, so $M(X)\ge-1$ unless $X=I\setminus\set{r}$. Then
\eqref{eq:net} forces $X=I\setminus\set{r}$, where $M(X)=-2$, and
then $m(Y)\ge\abs{X\setminus Y}\ge 0$. So $m(Y)=0$ and $Y=X$. But $X$
contains the labels of $R$, and $R$ is not empty, so $m(Y)\le-1$, a
contradiction.
\end{proof}

The second application treats a strip whose second row consists of
labels of ratio $1$ followed by labels of ratio $-1$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:split}
Let $T=(\alpha,\beta,\rho)$ be a strip of odd length $m$, and let
$1\le \pi<m$ with $\pi$ even, such that the labels
$\beta_1,\dots,\beta_\pi$ have ratio $1$ and the labels
$\beta_{\pi+1},\dots,\beta_m$ have ratio $-1$. Then $(2,1;3,1)$
extends over $T$, or there is an even number $2\le q\le\pi$ such
that $\set{\beta_1,\dots,\beta_q}$ is a block of $T$ whose least
$\alpha$-rank is even.
\end{lemma}

\begin{proof}
We look for a current system $(x_j)$, $(y_k)$ with boundary
$(2,1;3,1)$ and $y_\pi=4$. Put $\tilde x_j=3x_j$ for all $j$,
$\tilde y_k=3y_k$ for $k\le\pi$, and $\tilde z_k=-3y_k$ for
$k\ge\pi$. The requirements become $\tilde x_0=1$, $\tilde x_m=3$,
$\tilde y_0=4$, $\tilde y_\pi=2$, $\tilde z_\pi=3$, $\tilde z_m=2$,
and every label must have the same non-zero increment in its two
sequences.

Let $r=\beta_1$, let $\alpha=(L,r,R)$, and let $a\in\set{0,1}$ be the
common parity of $\abs{L}$ and $\abs{R}$. Consider the segment
problem on $I\setminus\set{r}$ with the first row consisting of
$(1;L;1+a)$ and $(3+a;R;3)$ and the second row consisting of
$S_1=(1;\beta_2,\dots,\beta_\pi;2)$ and
$S_2=(3;\beta_{\pi+1},\dots,\beta_m;2)$. The parity conditions hold,
$L$ or $R$ is empty only if $a=0$, and both rows have total
difference $0$. A solution gives sequences as required, in which $r$
has increment $2$ in both rows: from $1+a$ to $3+a$ in the first
row, and from $\tilde y_0=4$ to $\tilde y_1=1$ in the second. Then
$x_j=2\tilde x_j$, $y_k=2\tilde y_k$ for $k\le\pi$ and
$y_k=-2\tilde z_k$ for $k\ge\pi$ form a current system on $T$ with
boundary $(2,1;3,1)$.

Suppose that there is no solution, and let $X,Y$ be as in
\Cref{lem:net}. In $S_1$ the gap $0$ has allowed set $\set{1}$, the
last gap has $\set{2}$, and the inner gap $j$ has $\set{2,4}$ for
odd $j$ and $\set{1,3}$ for even $j$. The number of labels of $S_1$
is odd. So a run of $S_1$ that begins at the gap $0$ has minimal
gain $1$ if it has an odd number of labels and $0$ otherwise, and
every other run of $S_1$ has minimal gain at most $2-3=-1$. In $S_2$
every gap other than the last has $c^+_j\ge 3$ and every gap other
than the gap $0$ has $c^-_j\le 2$, so every run has minimal gain at
most $-1$. Hence $m(Y)\le 1$, with equality only if
$Y=\set{\beta_2,\dots,\beta_q}$ for an even number $q\le\pi$.

In $(1;L;1+a)$ the inner gap $j$ has allowed set $\set{2,4}$ for odd
$j$ and $\set{1,3}$ for even $j$. The run of all labels of $L$ has
maximal gain $a$. A run that begins at the gap $0$ and ends at an
inner gap has maximal gain at least $3-1=2$, a run between inner
gaps at least $1$, and a run from the inner gap $j$ to the last gap
has maximal gain $1+a-c^-_j$, which is $a-1$ for odd $j$ and $a$
for even $j$. So the labels of $X$ in $L$ contribute at least $a-1$
to $M(X)$, with equality only if they are the labels after the gap
$j$ for some odd $j\le\abs{L}$; for $j=\abs{L}$ there are no such
labels, and this case occurs only if $a=1$. In $(3+a;R;3)$ a run
that does not begin at the gap $0$ has maximal gain at least
$3-2=1$, and a run that begins there has maximal gain at least
$3-(3+a)=-a$. So the labels of $X$ in $R$ contribute at least $-a$,
with equality only if they stand at the first places of $R$, or
there are none. Therefore $M(X)\ge-1$. Now \eqref{eq:net} forces
$m(Y)=1$, $M(X)=-1$ and $X=Y$. So
$X\cup\set{r}=\set{\beta_1,\dots,\beta_q}$ for an even $q$ with
$2\le q\le\pi$, and in the first row the labels of $X\cup\set{r}$
are those after the gap $j$ of $L$, for an odd $j$, followed by $r$
and by the labels at the first places of $R$. They occupy
consecutive $\alpha$-ranks, the least of which is $j+1$.
\end{proof}

\section{Two positive rims}\label{sec:positive}

In this section we prove \Cref{prop:pp}. Let $G$ have a display of
odd length $n$, and let $\sigma$ be a signature for which both rims
are positive. We switch so that all rim edges are positive. Then
$\sigma$ is in cut form with respect to every pair $(\alpha,\beta)$
of linear orders that list the labels along the rims, starting at any
label and running in any direction, and
$\varepsilon_A=\varepsilon_B=1$. As in \Cref{lem:currents} we put
$\rho_i=-\sigma(s_i)$. All labels of $\cO$ have the same ratio, and
all labels of $\cE$ have the opposite ratio. Switching at all
vertices of $C_B$ keeps the rim edges positive and multiplies all
ratios by $-1$. So we may assume that
\begin{equation}\label{eq:pos:ratios}
  \rho_i=1\ \text{ for } i\in\cO,\qquad
  \rho_i=-1\ \text{ for } i\in\cE .
\end{equation}
Displays with these properties are called \emph{positive} in this
section. By \Cref{lem:currents}, $(G,\sigma)$ has a nowhere-zero
$\Ff$-flow if and only if the strip $(\alpha,\beta,\rho)$ has a
closed current system, that is, one with $x_0=x_n$ and $y_0=y_n$,
and this property does not depend on the choice of $(\alpha,\beta)$.
Replacing a block by a label of ratio $\pm1$ and erasing a block
lead again to positive displays whenever the new length and the new
number of labels of ratio $1$ are odd.

We shall often use the following remark on common intervals.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pos:overlap}
Let $I$ and $J$ be common intervals of a display with label set $V$.
If $I\cap J\ne\emptyset$ and $I\cup J\ne V$, then $I\cap J$ and
$I\cup J$ are common intervals. If $I\not\subseteq J$ and
$J\not\subseteq I$, then $I\setminus J$ and $J\setminus I$ are common
intervals.
\end{lemma}

\begin{proof}
For the first assertion choose a label $x\notin I\cup J$ and list the
other labels along each rim, beginning immediately after $x$. A
non-empty subset of $V\setminus\set{x}$ is a common interval if and
only if its labels are consecutive in both lists, and in a linear
order the intersection and the union of two intersecting intervals
are intervals. For the second assertion note that $V\setminus J$ is a
common interval, that it meets $I$ because $I\not\subseteq J$, and
that $I\cup(V\setminus J)\ne V$ because $J\not\subseteq I$. So
$I\setminus J=I\cap(V\setminus J)$ is a common interval by the first
assertion. The same argument applies to $J\setminus I$.
\end{proof}

\subsection{A minimal counterexample}\label{sec:pos:minimal}

The induction erases a common interval of even size or replaces a
common interval of odd size by a single label. Both operations
preserve the absence of a proper $3$-edge-colouring.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pos:colour}
Let $G$ have a display of odd length without a proper
$3$-edge-colouring, and let $I$ be a common interval with
$\abs{I}\ge 2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\abs{I}$ is even and $\abs{V\setminus I}\ge 3$, the display
obtained by erasing $I$ has odd length, and its graph has no proper
$3$-edge-colouring.
\item If $\abs{I}$ is odd and $\abs{V\setminus I}\ge 2$, the display
obtained by replacing $I$ by a single label has odd length, and its
graph has no proper $3$-edge-colouring.
\end{enumerate}
In both cases the new length is at least $5$.
\end{lemma}

\begin{proof}
The new lengths are $n-\abs{I}$ in (a) and $n-\abs{I}+1$ in (b). Both
are odd. Suppose that the smaller graph $G'$ has a proper
$3$-edge-colouring. On each rim of $G$ there are $\abs{I}+1$ edges
with an end in $X_I$. They form a path $P_A$ of $C_A$ and a path
$P_B$ of $C_B$. All edges of $G$ outside $P_A$, $P_B$ and the
spokes of $I$ are edges of $G'$ and keep their colours.

(a) In $G'$ the path $P_A$ is replaced by one edge, of colour $p$
say, and $P_B$ by one edge, of colour $q$. Let $c$ be a colour
different from $p$ and $q$. Give the colour $c$ to the spokes of $I$.
Colour the edges of $P_A$ alternately with $p$ and the colour
different from $p$ and $c$, beginning with $p$. Since $P_A$ has an
odd number of edges, its last edge also has colour $p$. Treat $P_B$
in the same way with $q$.

(b) In $G'$ the path $P_A$ is replaced by two edges that meet at a
vertex of the new spoke. If $c$ is the colour of this spoke, the two
edges have the two other colours $p$ and $p'$, in this order along
$C_A$. Give the colour $c$ to the spokes of $I$ and colour the edges
of $P_A$ alternately with $p$ and $p'$, beginning with $p$. Since
$P_A$ has an even number of edges, its last edge has colour $p'$.
Treat $P_B$ in the same way.

In both cases every vertex of $X_I$ is incident with edges of three
different colours, and at the vertices outside $X_I$ the colours are
those of $G'$. So $G$ has a proper $3$-edge-colouring, a
contradiction. The last statement follows from
\Cref{lem:structure}(b).
\end{proof}

In this section a \emph{minimal counterexample} is a positive display
of odd length $n\ge 5$ with $\abs{\cO}\ge 3$ whose graph has no
proper $3$-edge-colouring and which has no closed current system,
such that $n$ is minimal among all displays with these properties. If
the first alternative of \Cref{prop:pp} does not always lead to a
nowhere-zero $\Ff$-flow, a minimal counterexample exists.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pos:basic}
Let a minimal counterexample be given.
\begin{enumerate}[label=\textup{(\alph*)}]
\item No common interval has size $2$ or $3$.
\item No common interval of size at least $2$ is contained in $\cE$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Two labels that form a common interval are both $A$-adjacent and
$B$-adjacent, which is excluded by \Cref{lem:structure}(b). In a
common interval of size $3$, two of the three pairs of labels are
$A$-adjacent and two of them are $B$-adjacent. So some pair is both,
which is excluded in the same way.

(b) Let $I\subseteq\cE$ be a common interval with $\abs{I}\ge 2$.
Then $\abs{V\setminus I}\ge\abs{\cO}\ge 3$. Choose $(\alpha,\beta)$
so that $I$ is a block of $T=(\alpha,\beta,\rho)$. The strip $T|I$
is constant with all ratios $-1$.

If $\abs{I}$ is even, erase $I$. The labels of ratio $1$ are
unchanged, so the smaller display is positive with the same class
$\cO$. By \Cref{lem:pos:colour}(a) and the minimality of $n$ it has a
closed current system. The two ratio classes of $T|I$ have the even
sizes $\abs{I}$ and $0$. By \Cref{lem:easy}(b) every through
quadruple extends over $T|I$, and \Cref{lem:glue}(b) gives a closed
current system of the original display, a contradiction.

If $\abs{I}$ is odd, replace $I$ by a label of ratio $-1$. Again the
labels of ratio $1$ are unchanged, and by \Cref{lem:pos:colour}(b)
and the minimality of $n$ the smaller display has a closed current
system. Its currents at the new label form a jump of ratio $-1$. By
\Cref{lem:easy}(a) this jump extends over $T|I$, and
\Cref{lem:glue}(a) gives a contradiction as before.
\end{proof}

\subsection{Tests for strips with one label of ratio
\texorpdfstring{$1$}{1}}\label{sec:pos:tests}

For the common intervals that contain exactly one label of $\cO$ we
use a variant of the matching graph in which a few labels receive
prescribed increments. Throughout this subsection,
$T=(\alpha,\beta,\rho)$ is a strip of length $m$ on the label set
$I$, one label $s$ has ratio $1$, and all other labels have ratio
$-1$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pos:normal}
Suppose that for every strip $T'$ that arises from $T$ by reversing
none, one or both of the rows, all quadruples $(x,x';y,y')$ with
$(x,x'),(y,y')\in\set{(1,2),(2,3)}$ extend over $T'$. Then every jump
of ratio $1$ extends over $T$.
\end{lemma}

\begin{proof}
Let $(x,x';y,y')$ be a jump of ratio $1$. By \Cref{lem:symmetry}(a)
we may multiply it by $(x'-x)^{-1}$, so we may assume that
$x'-x=y'-y=1$. Since the four elements are non-zero, each of the two
pairs is $(1,2)$, $(2,3)$ or $(3,4)$. By \Cref{lem:symmetry}(b),
reversing a row with the pair $(3,4)$ replaces this pair by
$(-4,-3)=(1,2)$. After these reversals both pairs lie in
$\set{(1,2),(2,3)}$. By hypothesis the new quadruple extends over the
new strip, and reversing the same rows again gives the claim.
\end{proof}

A row with the pair $(1,2)$ is said to be of \emph{type N}, and a row
with the pair $(2,3)$ of \emph{type C}. Reversing a row of type C
replaces its pair $(2,3)$ by $(-3,-2)=(2,3)$, so the row remains of
type C.

\paragraph{Tests.}
Each row of $T$ has $m+1$ \emph{gaps}, numbered $0,\dots,m$. Gap
$j$ follows the first $j$ entries and carries the current $x_j$ or
$y_j$. A \emph{test} on
$T$ consists of the following data.
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=3.2em]
\item\label{pos:T1} A set of \emph{omitted} labels, which does not
contain $s$, such that the number $M$ of the other labels, the
\emph{ordinary} labels, is odd. In each row, a maximal set of
ordinary labels at consecutive ranks is a \emph{portion}. The
\emph{index} of a gap is the number of ordinary labels before it in
its row. A gap is \emph{inner} if it lies between two ordinary
labels, and \emph{outer} otherwise.
\item\label{pos:T2} A number $d\in\set{0,1}$ for each of the two rows.
\item\label{pos:T3} A \emph{prescribed} current in $\Fx$ for every outer
gap. If an outer gap of index $j$ is next to an ordinary label, its
prescribed current is
\begin{equation}\label{eq:pos:value}
  (-1)^{j+d}(2+2b)\qquad\text{for some } b\in\set{0,1},
\end{equation}
where $d$ is the number of the row; $b$ is the \emph{bit} of the gap.
\item\label{pos:T4} At every omitted label the prescribed currents have
non-zero increments in the two rows, and these are negatives of each
other.
\end{enumerate}
Every portion is preceded by one outer gap and followed by one outer
gap. We call these two gaps, taken together with the portion, the
\emph{initial tip} and the \emph{final tip} of the portion. So a
portion with a single label has two different tips at this label. A
tip is \emph{selected} if its bit is $1$.

Let $u_1,\dots,u_M$ be vertices that stand for the ordinary labels in
the order of the first row, and $v_1,\dots,v_M$ vertices for the
ordinary labels in the order of the second row. These are the
\emph{row vertices}; $u_j$ and $v_k$ are the \emph{occurrences} of
their labels. The vertex of an initial tip is the occurrence of the
first label of the portion, and the vertex of a final tip is the
occurrence of its last label. The \emph{colour} of the row vertex
number $j$ of a row with number $d$ is the residue
\begin{equation}\label{eq:pos:col}
  c\equiv j+d\pmod 2,\qquad c\in\set{0,1}.
\end{equation}
The colour of a tip is the colour of its vertex. The \emph{preferred
value} of a tip of colour $c$ and bit $b$ is the residue
$\pi\in\set{0,1}$ of $c+b$ modulo $2$. So a selected tip prefers
$1-c$, and an unselected one prefers $c$.

The graph $H$ of the test has the row vertices and, for every
ordinary label $i\ne s$ whose two occurrences have the same colour, a
vertex $w_i$. Its \emph{row edges} join consecutive occurrences within the
same portion of a single row. Moreover, for every
ordinary label $i\ne s$, the two occurrences of $i$ are joined by an
edge if they have different colours, and both are joined to $w_i$ if
they have the same colour (the \emph{spoke path} of $i$). There is no
spoke path for $s$. Let $D$ be the set of the vertices of the
selected tips and of the occurrences of $s$ of colour $1$. We require
in addition:
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=3.2em]
\setcounter{enumi}{4}
\item\label{pos:T5} No vertex is the vertex of two selected tips, and no
occurrence of $s$ of colour $1$ is the vertex of a selected tip.
\end{enumerate}
The \emph{boundary} of the test is the quadruple of the currents
prescribed for the gaps $0$ and $m$ of the two rows.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pos:test}
If $H-D$ has a perfect matching, then the boundary of the test
extends over $T$.
\end{lemma}

\begin{proof}
Let $F$ be a perfect matching of $H-D$. Give every inner gap the bit
$b=1$ if the row edge between its two neighbouring labels belongs to
$F$, and $b=0$ otherwise, and let its current be given by
\eqref{eq:pos:value}. All currents are now defined, and they are
non-zero. For a row vertex $x$ let $p(x)$ be the sum of the bits of
the two gaps next to its label.

If $x$ is the vertex of a selected tip, then the gap on the other
side of $x$ has bit $0$: if it is outer, this holds by \ref{pos:T5}, and
if it is inner, because $x\in D$ is not covered by $F$. So $p(x)=1$.
If $x$ is an occurrence of $s$ of colour $1$, then $p(x)=0$ for the
same reasons. For every other $x$ the number $p(x)$ counts the row
edges of $F$ at $x$. In all cases $p(x)\le 1$. Let $x$ be the vertex
number $j$ of its row. By \eqref{eq:h} the currents next to it are
$(-1)^dh_{j-1}(b)$ and $(-1)^dh_j(b')$ with $b+b'=p(x)$. By
\eqref{eq:step} the increment at $x$ is
\begin{equation}\label{eq:pos:inc}
  (-1)^{d+j-1+p(x)}=(-1)^{c+1+p(x)},
\end{equation}
where $c$ is the colour of $x$.

Consider an occurrence $x$ of $s$. If it has colour $1$, then
$p(x)=0$. If it has colour $0$, it is the vertex of a selected tip or
is covered by $F$. In the second case it is covered by a row edge,
because $s$ has no spoke path. So $p(x)=1$ in both cases. By
\eqref{eq:pos:inc} the increment is $1$ at both occurrences of $s$,
in accordance with $\rho_s=1$.

Let $i\ne s$ be an ordinary label with occurrences $x$ and $y$ of
colours $c$ and $c'$. An occurrence of $i$ that is not covered by an
edge of the spoke path is the vertex of a selected tip or is covered
by a row edge, and then its value of $p$ is $1$. If $c\ne c'$, either
$xy\in F$ and $p(x)=p(y)=0$, or $p(x)=p(y)=1$. If $c=c'$, then $w_i$
is matched to exactly one of $x$ and $y$, and $p(x)+p(y)=1$. In both
cases $p(x)+p(y)\equiv 1+c+c'$ modulo $2$. By \eqref{eq:pos:inc} the
product of the two increments is $(-1)^{c+c'+p(x)+p(y)}=-1$. Both
are $\pm1$, so they are negatives of each other, in accordance with
$\rho_i=-1$. At the omitted labels \eqref{eq:ratio} holds by
\ref{pos:T4}. So the currents form a current system on $T$.
\end{proof}

\paragraph{The cost of a failed test.}
For a given test let $f$ be the number of tips, $f_1$ the number of
tips of colour $1$, and $q_0$ and $q_1$ the numbers of selected tips
of colour $0$ and of colour $1$. The \emph{budget} of the test is
\begin{equation}\label{eq:pos:budget}
  K=f_1-4+3q_0-q_1 .
\end{equation}
The test is \emph{balanced} if
\begin{equation}\label{eq:pos:balance}
  2f_1-f=4(1+q_1-q_0).
\end{equation}

Let $\zeta$ be a function that assigns $0$ or $1$ to every row
vertex. For a portion with the vertices $x_1,\dots,x_\ell$ and with
the preferred values $\pi$ and $\pi'$ of its initial and final tip,
the \emph{cost} of the portion is the number of places at which two
consecutive terms of the sequence
\begin{equation}\label{eq:pos:seq}
  \pi,\ \zeta(x_1),\ \dots,\ \zeta(x_\ell),\ \pi'
\end{equation}
are different. An ordinary label $i\ne s$ \emph{disagrees} if
$\zeta$ has different values at its two occurrences, and it
\emph{agrees} otherwise.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pos:hall}
Suppose that a balanced test is given and that $H-D$ has no perfect
matching. Then there is a function $\zeta$ from the row vertices to
$\set{0,1}$ with the following properties.
\begin{enumerate}[label=\textup{(Z\arabic*)},leftmargin=3.2em]
\item\label{pos:Z1} At the vertex of every selected tip of colour $c$ the
value of $\zeta$ is the preferred value $1-c$ of the tip.
\item\label{pos:Z2} The sum of the costs of all portions, plus $2$ for
every label that disagrees, plus $2$ for every occurrence of $s$ at
which $\zeta=1$, is at most $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
Give the vertices $w_i$ a colour as well: if the two occurrences of
$i$ have colour $c$, let $w_i$ have colour $1-c$. Consecutive row
vertices of a portion have consecutive numbers and hence different
colours. So every edge of $H$ joins two vertices of different
colours. Give the row edges weight $1$ and all other edges weight
$2$. Let the \emph{load} of a row vertex be the number of tips at it,
plus $2$ if it is an occurrence of $s$, and let the vertices $w_i$
have load $0$. On each side of a row vertex there is either a row
edge or a tip, and the vertex either has an edge of a spoke path or
is an occurrence of $s$. Hence at every vertex the weighted degree
and the load add up to $4$.

\emph{The two sides of $H-D$ have the same size.} Let $n_c$ be the
number of vertices of colour $c$, and let $h$ be the number of
occurrences of $s$ of colour $1$. The loads of the vertices of colour
$1$ sum to $f_1+2h$, and those of colour $0$ to $(f-f_1)+2(2-h)$. Both
$4n_1-(f_1+2h)$ and $4n_0-(f-f_1)-2(2-h)$ equal the total weight of the
edges. So
\[
  n_1-n_0=\frac{2f_1-f}{4}+h-1=h+q_1-q_0
\]
by \eqref{eq:pos:balance}. By \ref{pos:T5} the set $D$ consists of a set
$D_0$ of $q_0$ vertices of colour $0$ and a set $D_1$ of $q_1+h$
vertices of colour $1$. Hence $H-D$ has equally many vertices of the
two colours.

\emph{The set $X$.} Since $H-D$ has no perfect matching, Hall's
theorem~\citep{H35} gives a set $Y$ of vertices of colour $1$ in
$H-D$ whose set $N(Y)$ of neighbours in $H-D$ satisfies
$\abs{N(Y)}\le\abs{Y}-1$. Let
\[
  X=Y\cup N(Y)\cup D_0,
\]
and let $\zeta(x)=\iv{x\in X}$ for every row vertex $x$. The vertices
of colour $1$ in $X$ are those of $Y$, so $X\cap D_1=\emptyset$. The
vertex of a selected tip of colour $0$ lies in $D_0\subseteq X$, and
the vertex of a selected tip of colour $1$ lies in $D_1$. This is
\ref{pos:Z1}.

Let $X_0=N(Y)\cup D_0$. All neighbours in $H$ of a vertex of $Y$ lie
in $X_0$. So every edge in $\bd X$ has its end of colour $0$ in $X$
and its end of colour $1$ outside $X$. Let $W$ be the weight of the
edges inside $X$ and $\omega$ the weight of $\bd X$. Let $L_1$ be the
sum of the loads over $Y$ and $L_0$ the sum of the loads over $X_0$.
Counting weighted degrees over $Y$ and over $X_0$ we get
\[
  4\abs{Y}=W+L_1,\qquad 4\abs{X_0}=W+\omega+L_0 .
\]
Hence $\omega+L_0-L_1=4(\abs{X_0}-\abs{Y})$. The vertices of colour
$1$ outside $X$ have total load $f_1+2h-L_1$. Let $R$ be the sum of
$\omega$, of the loads of the vertices of colour $0$ in $X$, and of
the loads of the vertices of colour $1$ outside $X$. Then
\begin{equation}\label{eq:pos:R}
  R=\omega+L_0+f_1+2h-L_1
   =f_1+2h+4(\abs{X_0}-\abs{Y})\le f_1+2h-4+4q_0 ,
\end{equation}
because $\abs{X_0}\le\abs{N(Y)}+q_0\le\abs{Y}-1+q_0$.

\emph{The payments.} The loads counted in $R$ are those of the row
vertices $x$ at which $\zeta(x)$ differs from the colour of $x$. By
\ref{pos:Z1} every selected tip is counted among them, which accounts for
$q_0+q_1$. The $h$ occurrences of $s$ of colour $1$ lie in $D_1$,
have $\zeta=0$, and account for $2h$. By \eqref{eq:pos:R} the other
contributions to $R$ sum to at most
$f_1-4+4q_0-q_0-q_1=K$. They are the following.
\begin{enumerate}
\item The weight of $\bd X$. A row edge belongs to $\bd X$ if and
only if $\zeta$ has different values at its two vertices. If an
ordinary label $i\ne s$ disagrees, at least one edge of its spoke
path belongs to $\bd X$, and it has weight $2$.
\item The number of unselected tips at whose vertex $\zeta$ differs
from the colour, that is, from the preferred value of the tip. At
selected tips $\zeta$ equals the preferred value, by \ref{pos:Z1}. So
these tips together with the row edges in $\bd X$ account exactly for
the costs of the portions.
\item The amount $2$ for every occurrence of $s$ of colour $0$ in
$X$. As the occurrences of $s$ of colour $1$ have $\zeta=0$, these
are all occurrences of $s$ with $\zeta=1$.
\end{enumerate}
This proves \ref{pos:Z2}.
\end{proof}

We say that the amounts listed in \ref{pos:Z2} are \emph{paid}. The
following immediate consequences of the definition of the cost of a
portion are used throughout. Let $\pi$ and $\pi'$ be the preferred
values of the tips of a portion.
\begin{enumerate}[label=\textup{(Z\arabic*)},leftmargin=3.2em]
\setcounter{enumi}{2}
\item\label{pos:Z3} If $\pi\ne\pi'$, the portion costs at least $1$. If
it costs exactly $1$, the values of $\zeta$ along the portion are
first $\pi$ and then $\pi'$, where one of the two parts may be empty.
\item\label{pos:Z4} If $\pi=\pi'$, the portion costs $0$ if $\zeta=\pi$
on the whole portion, and at least $2$ otherwise. If it costs exactly
$2$, the labels with $\zeta=1-\pi$ occupy consecutive ranks in the
portion.
\end{enumerate}

\subsection{Odd common intervals with one label of
\texorpdfstring{$\cO$}{O}}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pos:odd}
In a minimal counterexample no common interval of odd size at least
$3$ contains exactly one label of $\cO$.
\end{lemma}

\begin{proof}
Suppose that there are such common intervals, and let $U$ be one of
least size. By \Cref{lem:pos:basic}(a), $\abs{U}\ge 5$. Let
$T=(\alpha,\beta,\rho)$ be the strip formed by the labels of $U$ in
their orders along the rims, and let $s$ be the label of $\cO$ in
$U$. We show that every jump of ratio $1$ extends over $T$. This
gives a contradiction as follows. The set $V\setminus U$ contains at
least two labels of $\cO$. Replace $U$ by a label of ratio $1$. The
number of labels of ratio $1$ remains $\abs{\cO}$, and by
\Cref{lem:pos:colour}(b) and the minimality of $n$ the smaller
display has a closed current system. Its currents at the new label
form a jump of ratio $1$, which extends over $T$, and
\Cref{lem:glue}(a) gives a closed current system of the
counterexample.

We use \Cref{lem:pos:normal}. The strips $T'$ in that lemma arise
from $T$ by a change of the directions of the rims. So it suffices to
consider $T$ itself, with arbitrary directions, and a quadruple whose
rows are of type N or C.

\emph{The first test.} Let all labels of $U$ be ordinary, so that
$M=\abs{U}$ is odd and each row is a single portion. Let $d=1$ for a
row of type N and $d=0$ for a row of type C. Prescribe the bit $d$
for the gap $0$ and the bit $0$ for the gap $M$. The currents
\eqref{eq:pos:value} are $(-1)^d(2+2d)$ and $(-1)^{1+d}\cdot 2$. For
$d=1$ these are $-4=1$ and $2$, and for $d=0$ they are $2$ and
$-2=3$. So the boundary of the test is the required quadruple. By
\eqref{eq:pos:col} the vertices number $1$ and $M$ of a row have the
colour $1-d$. The initial tip of a row of type N has colour $0$ and
is selected, and no other tip is selected. In particular \ref{pos:T5}
holds. The preferred values of the tips of a row are
\[
  1-d+d=1\qquad\text{and}\qquad 1-d .
\]
Let $z$ be the number of rows of type N. Then
\[
  f=4,\quad f_1=2(2-z),\quad q_1=0,\quad q_0=z,\quad
  K=4-2z-4+3z=z ,
\]
and $2f_1-f=4-4z=4(1+q_1-q_0)$, so the test is balanced.

If $H-D$ has a perfect matching, the quadruple extends over $T$ by
\Cref{lem:pos:test}. Suppose that there is none, and let $\zeta$ be
as in \Cref{lem:pos:hall}. Each of the $z$ rows of type N has
different preferred values and costs at least $1$. So all of $K$ is
used: these rows cost exactly $1$, a row of type C costs $0$, every
label other than $s$ agrees, and $\zeta=0$ at both occurrences of
$s$. In a row of type C both preferred values are $1$, so $\zeta=1$
on the whole row by \ref{pos:Z4}, also at $s$, a contradiction. Hence
both rows are of type N. By \ref{pos:Z3} the labels with $\zeta=1$ form
an initial segment of each row, and it is not empty, since the
initial tips are selected and prefer $1$. As all labels other than
$s$ agree, and $s$ has $\zeta=0$ in both rows, the two initial
segments consist of the same labels. They form a common interval
contained in $\cE$. By \Cref{lem:pos:basic}(b) it consists of a
single label $t$, and $\alpha_1=\beta_1=t\ne s$.

\emph{The second test.} It remains to show that $(1,2;1,2)$ extends
over $T$ in this case. We reverse both rows. By
\Cref{lem:symmetry}(b) we now have to show that $(3,4;3,4)$ extends
over $T$, where $\alpha$ and $\beta$ both end with $t$. The set
$U'=U\setminus\set{t}$ is a common interval of even size
$\ell=\abs{U}-1\ge 4$, and it occupies the ranks $1,\dots,\ell$ in
both rows. If $\alpha_\ell=\beta_\ell=s$, then $U'\setminus\set{s}$
is a common interval of size $\ell-1\ge 3$ contained in $\cE$, which
contradicts \Cref{lem:pos:basic}(b). By \Cref{lem:symmetry}(d) we may
interchange the rows, so we may assume that $q=\beta_\ell$ is
different from $s$. Let $p$ be the $\alpha$-rank of $q$. If $p=1$ or
$p=\ell$, then $U'\setminus\set{q}$ is a common interval of odd size
$\ell-1\ge 3$ that contains exactly one label of $\cO$ and is smaller
than $U$, a contradiction to the choice of $U$. So $1<p<\ell$.

We omit $t$ and $q$. The ordinary labels are those of
$U'\setminus\set{q}$; their number $M=\ell-1$ is odd. Let $d=1$ in
both rows, so that \eqref{eq:pos:value} reads $(-1)^{j+1}(2+2b)$. In
the first row there are two portions, before $q$ and after $q$, and
both are non-empty. The outer gaps and their prescribed currents are
as follows.
\begin{enumerate}
\item The gap $0$ has index $0$ and bit $0$, and its current is
$-2=3$.
\item The gap $p-1$ before $q$ and the gap $p$ after $q$ have index
$p-1$. Let their bits be the residues of $p+1$ and of $p$. Their
currents are $(-1)^p(2+2b)$. For even $p$ they are $4$ and $2$, and
for odd $p$ they are $-2=3$ and $-4=1$. In both cases the increment
at $q$ is $-2$.
\item The gap $\ell$ before $t$ has index $M$, bit $0$ and current
$2$, and the gap $\ell+1$ has current $4$. The increment at $t$ is
$2$.
\end{enumerate}
In the second row the last two labels are $q$ and $t$, and there is
one portion. The gap $0$ has bit $0$ and current $3$. The gap before
$q$ has index $M$, bit $1$ and current $4$. The two gaps after $q$
and after $t$ have the currents $1$ and $4$. So the increments at $q$
and at $t$ are $1-4=2$ and $4-1=-2$ in $\Ff$. Thus \ref{pos:T4} holds,
and the boundary of the test is $(3,4;3,4)$.

By \eqref{eq:pos:col} the vertex number $j$ has the colour of $j+1$.
The tips are listed in the following table, in the order in which
they appear in the rows; the entries of the last three lines are to be
read modulo $2$.
\[
\begin{array}{l|cccc|cc}
 & \multicolumn{4}{c|}{\text{first row}} &
   \multicolumn{2}{c}{\text{second row}}\\
\hline
\text{number of the vertex} & 1 & p-1 & p & M & 1 & M\\
\text{colour} & 0 & p & p+1 & 0 & 0 & 0\\
\text{bit} & 0 & p+1 & p & 0 & 0 & 1\\
\text{preferred value} & 0 & 1 & 1 & 0 & 0 & 1
\end{array}
\]
Exactly one of the two tips next to $q$ in the first row has colour
$1$, and exactly one is selected. Since the preferred value of both
is $1$, the selected one has colour $0$. The other selected tip is
the final tip in the second row, which also has colour $0$. The two
selected tips lie in different rows and have colour $0$, so \ref{pos:T5}
holds. We obtain
\[
  f=6,\quad f_1=1,\quad q_1=0,\quad q_0=2,\quad K=1-4+6=3,
\]
and $2f_1-f=-4=4(1+q_1-q_0)$, so the test is balanced.

Suppose that $H-D$ has no perfect matching, and let $\zeta$ be as in
\Cref{lem:pos:hall}. The three portions have the preferred values
$(0,1)$, $(1,0)$ and $(0,1)$. Each of them costs at least $1$, so
each costs exactly $1$, all labels other than $s$ agree, and
$\zeta=0$ at both occurrences of $s$. Hence the labels with $\zeta=1$
in the first row and in the second row form the same set
$Z\subseteq\cE$. By \ref{pos:Z3}, in the first row $Z$ consists of the
labels at the last places of the portion before $q$ and those at the
first places of the portion after $q$; one of these two parts may be
empty. In the second row $Z$ consists of the labels at the last
places before $q$. So $Z\cup\set{q}$ is a common interval contained
in $\cE$. The final tip in the second row is selected and prefers
$1$, so $Z$ is not empty by \ref{pos:Z1}, and
$\abs{Z\cup\set{q}}\ge 2$. This contradicts
\Cref{lem:pos:basic}(b). So $H-D$ has a perfect matching, and
$(3,4;3,4)$ extends over $T$ by \Cref{lem:pos:test}.
\end{proof}

\subsection{Even primitive strips with one label of ratio
\texorpdfstring{$1$}{1}}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:singleton}
Let $T=(\alpha,\beta,\rho)$ be a primitive strip of even length
$m\ge 4$ in which one label $s$ has ratio $1$ and all other labels
have ratio $-1$. Then every jump of ratio $1$ extends over $T$.
\end{lemma}

The proof occupies the rest of this subsection. Reversing a row and
interchanging the rows preserve the hypotheses. By
\Cref{lem:pos:normal} it suffices to show, for every strip $T$ as in
the lemma, that the quadruples whose rows are of type N or C extend
over $T$. The primitivity of $T$ is used in the following form.
\begin{enumerate}[label=\textup{(P\arabic*)},leftmargin=3.2em]
\item\label{pos:P1} No label stands at the first or last place of the
first row and also at the first or last place of the second row.
Otherwise the other $m-1\ge 3$ labels would form a block.
\item\label{pos:P2} No two labels have consecutive ranks in both rows,
since they would form a block of size $2<m$.
\end{enumerate}

\paragraph{The tests.}
All tests in this proof omit a single label $r\ne s$. So $M=m-1$ is
odd. The label $r$ receives the increment $2$ in one of the rows and
$-2$ in the other row. This satisfies \ref{pos:T4}. For a row let
$\kappa=0$ if the increment at $r$ is $2$ and $\kappa=1$ if it is
$-2$, let $d=1$ if the row is of type N and $d=0$ if it is of type C,
and let $p$ be the rank of $r$ in the row, counted among all $m$
labels. We prescribe the following bits.
\begin{enumerate}
\item The gap $0$ has index $0$ and the bit $d$, and the gap $m$ has
index $M$ and the bit $0$. As in the proof of \Cref{lem:pos:odd}, the
currents are $1$ and $2$ if $d=1$, and $2$ and $3$ if $d=0$, as
required by the type of the row.
\item The gaps $p-1$ and $p$ next to $r$ both have index $p-1$. The
gap before $r$ has the bit $b\equiv\kappa+d+p+1$, and the gap after
$r$ has the bit $b'\equiv\kappa+d+p$. The increment at $r$ is
$(-1)^{p-1+d}\cdot 2(b'-b)$. If $b'=1$, then $b=0$ and
$p-1+d\equiv\kappa$, and the increment is $(-1)^\kappa\,2$. If
$b'=0$, then $b=1$ and $p-1+d\equiv\kappa+1$, and the increment is
again $(-1)^\kappa\,2$.
\end{enumerate}
If $p=1$, the gap before $r$ is the gap $0$, and the two prescriptions
$d$ and $\kappa+d$ for it coincide only if $\kappa=0$. If $p=m$, the
gap after $r$ is the gap $m$, and the two prescriptions $0$ and
$\kappa+d$ coincide only if $\kappa=d$. So $r$ may stand at the first
place of a row only if its increment there is $2$. In our tests $r$
stands at the last place of a row only if this row is of type N and
the increment of $r$ in it is $-2$; then $\kappa=d=1$, as required.
We call $r$ \emph{interior} in a row if $1<p<m$.

We determine the tips of a row. The initial tip of the row, present
for $p>1$, has the colour $1+d$ and the bit $d$, so its preferred
value is $1$. The final tip of the row, present for $p<m$, belongs to
the vertex number $M$ and has the colour $1+d$ and the bit $0$; its
preferred value is $1-d$. The tip before $r$, present for $p>1$,
belongs to the vertex number $p-1$. It has the colour $p-1+d$ and the
bit $\kappa+d+p+1$, and its preferred value is $\kappa$. The tip
after $r$, present for $p<m$, belongs to the vertex number $p$. It
has the colour $p+d$ and the bit $\kappa+d+p$, and its preferred
value is again $\kappa$. Since the preferred value is the sum of the
colour and the bit, a tip next to $r$ is selected if and only if its
colour is $1-\kappa$. If $r$ is interior, the two tips next to $r$
have different colours, so exactly one of them is selected.
The array \eqref{eq:pos:rows} lists the resulting contributions of a
row to the numbers $f$, $f_1$, $q_1$ and $q_0$, together with the
preferred values of the initial and the final tip of each portion, in
the order of the portions. For $p=1$ and $\kappa=0$ the tip
after $r$ has the colour $1+d$ and the bit $1+d$: for $d=1$ it is
unselected and has colour $0$, and for $d=0$ it is selected and has
colour $1$. For $p=m$ and $\kappa=d=1$ the tip before $r$ has the
colour $m=0$ and the bit $m+3=1$ modulo $2$, so it is selected and
has colour $0$.

\begin{equation}\label{eq:pos:rows}
\begin{array}{ccccccccc}
\text{type} & \text{increment} & \text{place of } r &
 \text{preferred values} & f & f_1 & q_1 & q_0 & f_1+3q_0-q_1\\
\hline
\mathrm{N} & 2 & \text{first} & (0,0) & 2 & 0 & 0 & 0 & 0\\
\mathrm{C} & 2 & \text{first} & (0,1) & 2 & 2 & 1 & 0 & 1\\
\mathrm{N} & 2 & \text{interior} & (1,0),\ (0,0) & 4 & 1 & 1 & 1 & 3\\
\mathrm{C} & 2 & \text{interior} & (1,0),\ (0,1) & 4 & 3 & 1 & 0 & 2\\
\mathrm{N} & -2 & \text{interior} & (1,1),\ (1,0) & 4 & 1 & 0 & 2 & 7\\
\mathrm{C} & -2 & \text{interior} & (1,1),\ (1,1) & 4 & 3 & 0 & 1 & 6\\
\mathrm{N} & -2 & \text{last} & (1,1) & 2 & 0 & 0 & 2 & 6
\end{array}
\end{equation}

In every line of \eqref{eq:pos:rows} the number $2f_1-f+4q_0-4q_1$ is $-2$ if the
increment is $2$, and $6$ if the increment is $-2$. Each test has one
row of each kind, so the two numbers sum to $4$, which is
\eqref{eq:pos:balance}. Hence all tests are balanced. By
\eqref{eq:pos:budget} the budget $K$ is the sum of the entries of the
last column for the two rows, minus $4$. We shall use the tests in
\eqref{eq:pos:budgets}, in which $r$ is interior in the row where its
increment is $-2$.

\begin{equation}\label{eq:pos:budgets}
\begin{array}{llcccccl}
\text{types} & \text{row with increment } 2;\ \text{place of } r
 \text{ in it} & f & f_1 & q_1 & q_0 & K &\\
\hline
\mathrm{N,\,N} & \text{type N; first} & 6 & 1 & 0 & 2 & 3 & =0+7-4\\
\mathrm{C,\,C} & \text{type C; first} & 6 & 5 & 1 & 1 & 3 & =1+6-4\\
\mathrm{N,\,C} & \text{type N; first} & 6 & 3 & 0 & 1 & 2 & =0+6-4\\
\mathrm{N,\,C} & \text{type C; first} & 6 & 3 & 1 & 2 & 4 & =1+7-4\\
\mathrm{N,\,N} & \text{type N; interior} & 8 & 2 & 1 & 3 & 6 & =3+7-4\\
\mathrm{N,\,C} & \text{type C; interior} & 8 & 4 & 1 & 2 & 5 & =2+7-4
\end{array}
\end{equation}
If $r$ stands at the last place of the row in which its increment is
$-2$, and this row is of type N, then $f$, $f_1$ and $K$ are smaller
by $2$, $1$ and $1$.

\emph{Condition \ref{pos:T5}.} We compare the selected tips in each line
of \eqref{eq:pos:rows}. The lines with at most one selected tip cause
no coincidence. In the third line the two selected tips have
different colours, so their vertices are different. In the last line
the selected tips are at the vertices number $1$ and $M\ge 3$. In the
fifth line the initial tip of the row is at the vertex number $1$,
and the selected tip next to $r$ is the one of colour $0$. It is at
the vertex number $p-1$ if $p$ is even, and at the vertex number $p$
if $p$ is odd. The two vertices coincide only if $p=2$. Finally, a
selected tip of colour $1$ occurs only next to $r$ in the row in
which the increment is $2$. So \ref{pos:T5} holds if and only if the
following two conditions are satisfied.
\begin{enumerate}[label=\textup{(D\arabic*)},leftmargin=3.2em]
\item\label{pos:D1} If the row in which $r$ has the increment $-2$ is of
type N, then the rank of $r$ in this row is not $2$.
\item\label{pos:D2} The selected tip of colour $1$ next to $r$ in the row
in which $r$ has the increment $2$, if there is one, is not at an
occurrence of $s$.
\end{enumerate}

In each case below we show that a suitable test that satisfies
\ref{pos:D1} and \ref{pos:D2} leads to a contradiction if $H-D$ has no
perfect matching; then the required quadruple extends over $T$ by
\Cref{lem:pos:test}. The function $\zeta$ is always the one of
\Cref{lem:pos:hall} for the test in question. By \ref{pos:Z1} we have
$\zeta=1$ at the vertices of selected tips of colour $0$, and
$\zeta=0$ at the vertices of selected tips of colour $1$. In
particular, in a row of type N whose first label is not $r$, this
first label has $\zeta=1$, because the initial tip is selected.

\paragraph{Two rows of type N.}
Let $a=\alpha_1$ and $b=\beta_1$. By \ref{pos:P1}, $a\ne b$. Suppose that
$a\ne s$. By \ref{pos:P1} the label $a$ is interior in the second row.
Let $p$ be its rank there. If $p\ge 3$, consider the test with $r=a$
and with the increment $2$ in the first row. The first line of
\eqref{eq:pos:budgets} gives $K=3$. Condition \ref{pos:D1} holds since
$p\ne 2$, and \ref{pos:D2} holds since the first row has no selected tip.
The first row has one portion, with preferred values $(0,0)$. The
second row has a portion before $a$, with preferred values $(1,1)$,
and one after $a$, with $(1,0)$.

\emph{Claim.} Suppose that $a\ne s$, and that either $p\ge 3$ and the
test just described has no perfect matching, or $p=2$ and $b\ne s$. Then
$b\ne s$, and there is a set $W$ of labels with $b\in W$ and
$a,s\notin W$ whose labels have consecutive ranks in the first row
and for which $W\cup\set{a}$ is an initial segment of the second row.

\emph{Proof of the claim.} If $p=2$ and $b\ne s$, let $W=\set{b}$;
the second row begins with $b,a$. Let $p\ge 3$, and let $\zeta$ be
as in \Cref{lem:pos:hall}.
The portion after $a$ in the second row costs at least $1$, so at
most $2$ remains for all other payments. At the first label $b$ of
the second row $\zeta=1$.

Suppose that $\zeta=0$ on the whole first row. Then $2$ is paid for
every ordinary label with $\zeta=1$ in the second row: if the label
is different from $s$, it disagrees, and if it is $s$, the amount is
paid for its occurrence in the second row. In particular $2$ is paid
for $b$, and nothing remains. So the portion before $a$ in the second
row costs $0$, and $\zeta=1$ on this portion by \ref{pos:Z4}. It
contains $\beta_2\ne b$, since $p\ge 3$. So another $2$ has to be paid
for $\beta_2$, a contradiction.

Hence $\zeta$ is not constantly $0$ on the first row. By \ref{pos:Z4} the
first row costs exactly $2$, and the labels with $\zeta=1$ in it have
consecutive ranks. Let $W$ be the set of these labels. Nothing else
is paid: the portion after $a$ in the second row costs exactly $1$,
the portion before $a$ costs $0$, no label disagrees, and $\zeta=0$
at both occurrences of $s$. In particular $b\ne s$, because $\zeta=1$
at $b$ in the second row. Moreover, $W$ is also the set of labels with
$\zeta=1$ in the second row, and $s\notin W$. By \ref{pos:Z4} and
\ref{pos:Z3} this set consists of all labels before $a$ and of the labels
at the first places after $a$, possibly none. So $b\in W$, and
$W\cup\set{a}$ is an initial segment of the second row. Finally
$a\notin W$, because $a$ is omitted. This proves the claim.

\emph{Case 1: $a\ne s$ and $b\ne s$.} Besides the test with $r=a$
there is the test in which the two rows are interchanged: $r=b$, with
the increment $2$ in the second row and $-2$ in the first row, which
is available if the rank of $b$ in the first row is at least $3$. If
one of the two tests is available and has a perfect matching, we are
done. Otherwise the claim applies to both. It gives a set $W$ as
stated and, with the rows interchanged, a set $W'$ with $a\in W'$ and
$b,s\notin W'$ whose labels have consecutive ranks in the second row
and for which $W'\cup\set{b}$ is an initial segment of the first row.
Consider $W\cup W'$. In the first row it is the union of the initial
segment $W'\cup\set{b}$ and of the set $W$ of consecutive labels,
which contains $b$. In the second row it is the union of the initial
segment $W\cup\set{a}$ and of the set $W'$ of consecutive labels,
which contains $a$. So $W\cup W'$ is an initial segment of both rows,
that is, a block. It contains $a$ and $b$ and does not contain $s$,
which contradicts the primitivity of $T$.

\emph{Case 2: one of $a$ and $b$ is $s$.} By \Cref{lem:symmetry}(d)
we may assume that $b=s$. Then $a\ne s$. If the rank $p$ of $a$ in
the second row is at least $3$, the test with $r=a$ has a perfect
matching by the claim, since $b=s$. So let $p=2$. The second
row begins with $s,a,c$ for some label $c$. Let $a'=\alpha_2$. Since
$a$ and $s$ have consecutive ranks in the second row, and so do $a$
and $c$, \ref{pos:P2} gives $a'\ne s$ and $a'\ne c$. So the rank $p'$ of
$c$ in the first row is at least $3$.

Consider the test with $r=c$ and with the increment $2$ in the second
row. The rank of $c$ in the second row is $3\le m-1$, so $c$ is
interior there. By the fifth line of \eqref{eq:pos:budgets} and the
remark after this array we have $K\le 6$, whether or not $c$ is the
last label of the first row.
Condition \ref{pos:D1} holds since $p'\ge 3$. In the second row the
vertices number $2$ and $3$ are next to $c$; the vertex number $2$
has the colour $2+1\equiv 1$ and belongs to the label $a$. So the
selected tip of colour $1$ is at $a\ne s$, and \ref{pos:D2} holds.

The preferred values are $(1,1)$ before $c$ in the first row, and
$(1,0)$ on the portion $s,a$ and $(0,0)$ after $c$ in the second row.
The following amounts are paid.
\begin{enumerate}
\item At the first label $s$ of the second row $\zeta=1$; this costs
$2$.
\item At the first label $a$ of the first row $\zeta=1$, and at the
occurrence of $a$ in the second row $\zeta=0$, since it is the vertex
of a selected tip of colour $1$. So $a$ disagrees, which costs $2$.
\item The portion $s,a$ in the second row costs at least $1$.
\end{enumerate}
These amounts sum to at least $5$, so at most $1$ remains. By
\ref{pos:Z4}, $\zeta=1$ on the portion before $c$ in the first row, and
$\zeta=0$ on the portion after $c$ in the second row, since otherwise
one of these portions would cost at least $2$. The label $a'$
has rank $2<p'$ in the first row, and in the second row it stands
after $c$, because it is different from $s$, $a$ and $c$. So $a'$
disagrees. As $a'\ne a$ and $a'\ne s$, this costs another $2$, a
contradiction.

\paragraph{Two rows of type C.}
The reversal of a row preserves type C. Since $m\ge 4$, the label $s$
is not both among the first two and among the last two labels of the
first row. So we may choose the direction of the first row in such a
way that $a=\alpha_1$ and $b=\alpha_2$ are different from $s$.
Consider the test with $r=a$ and with the increment $2$ in the first
row. By \ref{pos:P1} the label $a$ is interior in the second row, and
$K=3$. Condition \ref{pos:D1} is void. The selected tip of colour $1$ is
the initial tip of the portion $\alpha_2,\dots,\alpha_m$. It is at
$b\ne s$, so \ref{pos:D2} holds, and $\zeta=0$ at the occurrence of $b$
in the first row. The preferred values are $(0,1)$ in the first row
and $(1,1)$ on both portions of the second row.

The first row costs at least $1$, so at most $2$ remains. If
$\zeta=1$ on the whole second row, then $2$ is paid for the
occurrence of $s$ there and $2$ for $b$, which disagrees. This is too
much. So one of the two portions of the second row is not constantly
$1$. By \ref{pos:Z4} it costs at least $2$, hence exactly $2$, and
nothing remains. So the first row costs exactly $1$, the other
portion of the second row costs $0$, no label disagrees, and
$\zeta=0$ at both occurrences of $s$. By \ref{pos:Z4} the labels with
$\zeta=0$ in the second row have consecutive ranks. By \ref{pos:Z3} the
labels with $\zeta=0$ in the first row are $\alpha_2,\dots,\alpha_g$
for some $g\ge 2$. The two sets coincide. So they form a block, which
contains $b$ and $s$ and does not contain $a$. This contradicts the
primitivity of $T$.

\paragraph{One row of each type.}
By \Cref{lem:symmetry}(d) we may assume that the first row is of type
N and the second row of type C. We may choose the direction of the
second row freely.

\emph{Case 1: $\alpha_1\ne s$.} Consider the test with $r=\alpha_1$
and with the increment $2$ in the first row. By \ref{pos:P1}, $r$ is
interior in the second row, and $K=2$. Conditions \ref{pos:D1} and
\ref{pos:D2} are void, because the second row is of type C and the first
row has no selected tip. The preferred values are $(0,0)$ in the
first row and $(1,1)$ on both portions of the second row.

If $\zeta=1$ on the whole second row, then $2$ is paid for the
occurrence of $s$ there, and nothing remains. So $\zeta=0$ on the
first row, and the $m-2\ge 2$ ordinary labels other than $s$
disagree, a contradiction. Hence one portion of the second row is not
constantly $1$, and it costs at least $2$, so exactly $2$. Nothing
remains. So $\zeta=0$ on the first row, no label disagrees, and
$\zeta=0$ at both occurrences of $s$. It follows that $\zeta=0$ on
the whole second row. But one of the two tips next to $r$ in the
second row is selected and has colour $0$, so $\zeta=1$ at its
vertex, a contradiction.

\emph{Case 2: $\alpha_1=s$, and $a=\alpha_2$ is interior in the
second row.} Choose the direction of the second row so that $a$
stands before $s$, and let $r=\beta_1$. Then $r\ne a$ because $a$ is
interior, and $r\ne s$ because $a$ stands before $s$. Consider the
test with this $r$ and with the increment $2$ in the second row. By
\ref{pos:P1} the label $r$ is interior in the first row, and its rank
there is at least $3$, since $\alpha_1=s$ and $\alpha_2=a$. So
\ref{pos:D1} holds, and $K=4$. The selected tip of colour $1$ is the
initial tip of the portion $\beta_2,\dots,\beta_m$. Since $a$ stands
before $s$ and $a\ne\beta_1$, we have $\beta_2\ne s$, and \ref{pos:D2}
holds.

The preferred values are $(1,1)$ before $r$ and $(1,0)$ after $r$ in
the first row, and $(0,1)$ in the second row. At the first label $s$
of the first row $\zeta=1$, which costs $2$. The portion after $r$ in
the first row and the portion in the second row cost at least $1$
each. These amounts sum to $K=4$, so nothing else is paid. Hence
$\zeta=1$ on the portion before $r$ in the first row, in particular
at $a$. The occurrence of $s$ in the second row has $\zeta=0$. By
\ref{pos:Z3} the values along the second row are first $0$ and then $1$,
so $\zeta=0$ also at $a$, which stands before $s$. Thus $a$
disagrees, a contradiction.

\emph{Case 3: $\alpha_1=s$, and $a=\alpha_2$ stands at the first or
last place of the second row.} Choose the direction of the second row
so that $\beta_1=a$, and let $c=\beta_2$. Since $s$ and $a$ have
consecutive ranks in the first row, \ref{pos:P2} gives $c\ne s$. So the
rank $p'$ of $c$ in the first row is at least $3$. Consider the test
with $r=c$ and with the increment $2$ in the second row. The label
$c$ is interior in the second row, since its rank is $2<m$. By the
last line of \eqref{eq:pos:budgets}, $K=5$ if $c$ is interior in the
first row, and $K=4$ if $p'=m$. Condition \ref{pos:D1} holds since
$p'\ge 3$. In the second row the vertex number $1$ is the occurrence
of $a$, and it has the colour $1+0=1$. So the selected tip of colour
$1$ next to $c$ is the final tip of the portion $\set{a}$. As
$a\ne s$, condition \ref{pos:D2} holds, and $\zeta=0$ at the occurrence
of $a$ in the second row.

The preferred values are $(1,1)$ before $c$ and $(1,0)$ after $c$ in
the first row, where the second portion is absent if $p'=m$, and
$(1,0)$ on the portion $\set{a}$ and $(0,1)$ after $c$ in the second
row. The following amounts are paid: $2$ for the occurrence of $s$ in
the first row, where $\zeta=1$ because it is the first label; at
least $1$ for each of the two portions of the second row; and at
least $1$ for the portion after $c$ in the first row if $p'<m$. These
amounts sum to $K$ in both cases, so nothing else is paid. Hence
$\zeta=1$ on the portion before $c$ in the first row. This portion
contains $a$, whose rank is $2<p'$. So $a$ disagrees, a
contradiction.

All combinations of types have been treated, and the proof of
\Cref{lem:singleton} is complete.\qed

\subsection{Even common intervals with one label of
\texorpdfstring{$\cO$}{O}}

In a minimal counterexample we call a common interval \emph{thin} if
it has at least two labels and contains exactly one label of $\cO$.
By \Cref{lem:pos:basic}(a) and \Cref{lem:pos:odd} every thin interval
has even size at least $4$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pos:nest}
Let $I$ and $J$ be thin intervals of a minimal counterexample.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $I$ and $J$ contain the same label of $\cO$, then
$I\subseteq J$ or $J\subseteq I$.
\item If $I$ and $J$ contain different labels of $\cO$, then
$I\cap J=\emptyset$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first show that $I$ is not the disjoint union of two common
intervals $X$ and $Y$ with $X\subseteq\cE$. Otherwise $\abs{X}=1$ by
\Cref{lem:pos:basic}(b). Hence $\abs{Y}=\abs{I}-1$ is odd and at least
$3$, and $Y$ contains exactly one label of $\cO$, namely that of $I$.
This contradicts \Cref{lem:pos:odd}. Note also that $I\cup J$ contains
at most two labels of $\cO$, so $I\cup J\ne V$.

(a) Let $s$ be the common label of $\cO$. Suppose that neither set
contains the other. By \Cref{lem:pos:overlap} the sets $I\setminus J$
and $I\cap J$ are common intervals. Their union is $I$, and
$I\setminus J\subseteq\cE$ because $s\in J$. This is a contradiction.

(b) The label of $\cO$ in $I$ is not in $J$, and that in $J$ is not in
$I$. So neither set contains the other, and $I\cap J\subseteq\cE$.
Suppose that $I\cap J\ne\emptyset$. By \Cref{lem:pos:overlap} the sets
$I\cap J$ and $I\setminus J$ are common intervals. Their union is $I$,
a contradiction.
\end{proof}

The next lemma treats the thin intervals by induction on their size.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pos:thin}
Let $I$ be a thin interval of a minimal counterexample, and let
$(\alpha,\beta)$ list the labels along the rims in such a way that
$I$ is a block of $T=(\alpha,\beta,\rho)$. Then every jump of ratio
$1$ extends over $T|I$.
\end{lemma}

\begin{proof}
We use induction on $\abs{I}$. Let $s$ be the label of $\cO$ in $I$.
The blocks of $T|I$ are the common intervals of the display that are
contained in $I$, because an arc contained in the arc $I$ is formed
by labels at consecutive ranks. A block $J$ of $T|I$ with
$2\le\abs{J}<\abs{I}$ is not contained in $\cE$, by
\Cref{lem:pos:basic}(b). So it contains $s$, and it is thin.

Suppose first that there is no such block. Then $T|I$ is primitive.
Its length is even and at least $4$, the label $s$ has ratio $1$, and
all other labels have ratio $-1$. The claim is \Cref{lem:singleton}.

Suppose now that there are such blocks. Let $J$ be one of greatest
size, and let $T'=(T|I)/_{\!1}J$. The length of $T'$ is
$\abs{I}-\abs{J}+1$. It is odd and at least $3$, because $\abs{I}$
and $\abs{J}$ are even and different. The new label $j$ has ratio
$1$, and all other labels of $T'$ have ratio $-1$. We claim that $T'$
is primitive. Let $L$ be a block of $T'$ with at least two labels and
different from the set of all labels of $T'$. If $j\notin L$, then
$L$ is a block of $T|I$ contained in $\cE$, contrary to
\Cref{lem:pos:basic}(b). If $j\in L$, then
$(L\setminus\set{j})\cup J$ is a block of $T|I$. It is different from
$I$ and larger than $J$, contrary to the choice of $J$. So $T'$ is
primitive.

Let $(x,x';y,y')$ be a jump of ratio $1$. By \Cref{lem:easy}(a) it is
the boundary of a current system on $T'$. The currents next to $j$
form a jump of ratio $1$. By the induction hypothesis it extends over
$T|J$. So $(x,x';y,y')$ extends over $T|I$ by \Cref{lem:glue}(a).
\end{proof}

\subsection{A test on the whole display}

The last test is applied to a display from which one label of ratio
$1$ is removed. This label receives the increment $2$ in both rows.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pos:root}
Let a positive display of odd length $n\ge 3$ with label set $V$ be
given, and let $P$ be a common interval with $\abs{P}\ge 2$ that is
primitive and contains at least two labels of $\cO$. Then the display
has a closed current system.
\end{lemma}

\begin{proof}
Let $r\in P\cap\cO$. Let $\alpha=(\alpha_1,\dots,\alpha_\ell)$ and
$\beta=(\beta_1,\dots,\beta_\ell)$ list the labels of
$V\setminus\set{r}$ along the two rims, beginning immediately after
$r$. Here $\ell=n-1\ge 2$ is even. If $\abs{P}=2$, let $r'$ be the
other label of $P$. It is adjacent to $r$ on both rims, and we choose
the directions of the rims in such a way that $\alpha_1=\beta_1=r'$.
Let $T=(\alpha,\beta,\rho)$ be the strip with these rows, let $t$
have multiplier $\lambda=1$, that is,
\begin{equation}\label{eq:pos:t}
  t_i\equiv j+k+\iv{i\in\cE}\pmod 2
\end{equation}
for a label $i$ of $\alpha$-rank $j$ and $\beta$-rank $k$, and let
$Q=\set{u_1,v_1}$. By \eqref{eq:blocksum}, applied to the block of
all labels, whose size $\ell$ is even, the sum of all $t_i$ has the
parity of $\abs{\cE}=n-\abs{\cO}$. This number is even, and so is
$\abs{Q}=2$. So \Cref{lem:four} can be applied.

\emph{A perfect matching suffices.} If $H(T,t)-Q$ has a perfect
matching, \Cref{lem:encode} with $d=1$ and $\lambda=1$ shows that the
quadruple
\[
  (h_0(1),h_\ell(0);h_0(1),h_\ell(0))=(4,2;4,2)
\]
extends over $T$. We put $r$ in front of both rows and the current
$2$ in front of $4$ in both rows. Then $r$ has the increment $2$ in
both rows, in accordance with $\rho_r=1$, and we have a current
system on the strip with the rows $(r,\alpha)$ and $(r,\beta)$. Its
first and last currents are $2$ in both rows, so it is closed.

\emph{There is a perfect matching.} Suppose that $H(T,t)-Q$ has no
perfect matching. By \Cref{lem:four}(b) there is an obstruction
$(\cJ,s_\alpha,s_\beta)$ for $(T,t,Q)$. By \ref{O3} the first entry
of each compressed row has the value $1$ and the last entry has the
value $0$. By \ref{O1} the first entries are labels outside the
blocks. In particular no block of $\cJ$ contains $\alpha_1$.

Let $\abs{P}=2$. The label $r'$ is the first entry of both compressed
rows, so $s_\alpha(r')+s_\beta(r')=2$. Since $P$ contains two labels
of $\cO$, we have $r'\in\cO$, and \eqref{eq:pos:t} gives
$t_{r'}\equiv 1+1\equiv 0$. This contradicts \ref{O4}.

The case $\abs{P}=3$ does not occur. In a strip of length $3$ two of
the three pairs of labels are consecutive in the first row and two of
them in the second row, so some pair forms a block, and the strip is
not primitive.

Let $\abs{P}\ge 4$. We claim that every block $J\in\cJ$ is disjoint
from $P$. The set $J$ is a common interval of the display with
$\abs{J}\ge 2$, and it contains neither $r$ nor $\alpha_1$. Suppose
that $J\cap P\ne\emptyset$. A common interval of the display that is
properly contained in $P$ is a block of the strip formed by the
labels of $P$. So, by the primitivity of $P$,
\begin{equation}\label{eq:pos:prim}
\begin{minipage}{.8\linewidth}
no common interval $L\subseteq P$ of the display satisfies
$2\le\abs{L}<\abs{P}$.
\end{minipage}
\end{equation}
Since $r\in P\setminus J$, we have $P\not\subseteq J$. If
$J\subseteq P$, then $J\ne P$, and $J$ contradicts
\eqref{eq:pos:prim}. So $J\not\subseteq P$. If $J\cup P\ne V$, then
$J\cap P$ and $P\setminus J$ are common intervals by
\Cref{lem:pos:overlap}. They partition $P$ into two non-empty sets.
Since $\abs{P}\ge 4$, one of them has at least two labels, contrary
to \eqref{eq:pos:prim}. If $J\cup P=V$, then $V\setminus J$ is a
common interval, as the complement of one, and it is contained in
$P$. It contains $r$ and $\alpha_1$, so it has at least two labels,
and it is different from $P$ because $J\cap P\ne\emptyset$. This
again contradicts \eqref{eq:pos:prim} and proves the claim.

The set $P$ is an $A$-arc that contains $r$ and is not all of $V$. So
the labels of $P\setminus\set{r}$ that follow $r$ on $C_A$ occupy the
ranks $1,\dots,g$ of $\alpha$, and those that precede $r$ occupy the
ranks $\ell-g'+1,\dots,\ell$, for some $g,g'\ge 0$ with
$g+g'=\abs{P}-1$. By the claim these labels lie outside the blocks
of $\cJ$. So the labels of ranks $1,\dots,g$ are the first $g$
entries of $\alpha/\cJ$, and those of ranks $\ell-g'+1,\dots,\ell$
are the last $g'$ entries. By \ref{O2} the values of $s_\alpha$
alternate along each of these two sequences. The first entry has the
value $1$, so the label of rank $j\le g$ has
$s_\alpha\equiv j\pmod 2$. The last entry, of rank $\ell$, has the
value $0$, so the label of rank $j>\ell-g'$ has
$s_\alpha\equiv\ell-j\equiv j\pmod 2$, because $\ell$ is even. The
same argument applies to the second row. So every label
$i\in P\setminus\set{r}$, of ranks $j$ and $k$, has
$s_\alpha(i)+s_\beta(i)\equiv j+k$. Choose $i\in P\cap\cO$ with
$i\ne r$. By \eqref{eq:pos:t} and \ref{O4},
\[
  j+k\equiv s_\alpha(i)+s_\beta(i)\equiv 1+t_i\equiv 1+j+k\pmod 2 ,
\]
a contradiction. So $H(T,t)-Q$ has a perfect matching.
\end{proof}

\subsection{Conclusion}

\begin{proof}[Proof of \Cref{prop:pp}]
By the remarks at the beginning of this section we may assume that
the display is positive, and we have to find a closed current system.

\emph{The display has no nontrivial common interval.} Let $x$ be any
label and let $P=V\setminus\set{x}$. This is a common interval of
size $n-1\ge 4$, and it contains at least $\abs{\cO}-1\ge 2$ labels
of $\cO$. We show that it is primitive. The rows of the strip formed
by the labels of $P$ list these labels along the rims, beginning
immediately after $x$ and ending immediately before $x$. So labels
that are consecutive in a row are adjacent on the rim, and every
block $J$ of this strip is a common interval of the display. If
$2\le\abs{J}<n-1$, then $J$ is nontrivial, contrary to the
hypothesis. So $P$ is primitive, and \Cref{lem:pos:root} gives a
closed current system.

\emph{The graph has no proper $3$-edge-colouring.} Suppose that the
proposition fails in this case. Then there is a minimal
counterexample. We consider it from now on, with label set $V$ and
odd length $n$.

Let $I_1,\dots,I_k$, $k\ge 0$, be the thin intervals that are maximal
under inclusion. By \Cref{lem:pos:nest} they are pairwise disjoint.
Every thin interval is contained in one of them. Each complement
$V\setminus I_\nu$ contains at least two labels of $\cO$. We replace
every $I_\nu$ by a label $i_\nu$ of ratio $1$. Let $V'$ be the set of
labels of the new display, $\cO'$ the set of its labels of ratio $1$,
and $n'=\abs{V'}$. Each $I_\nu$ contains exactly one label of $\cO$,
so $\abs{\cO'}=\abs{\cO}\ge 3$, and in particular $n'\ge 3$.

\emph{Every common interval $L$ of the new display with
$\abs{L}\ge 2$ contains at least two labels of $\cO'$.} Let $L^*$
arise from $L$ by replacing each $i_\nu\in L$ by the labels of
$I_\nu$. Each rim of the counterexample lists the labels in the cyclic
order that arises from the corresponding rim of the new display by
writing the labels of $I_\nu$, in some order, in the place of $i_\nu$,
for every $\nu$. So the labels of $L^*$ are consecutive on both rims,
as those of $L$ are in the new display, and $L^*\ne V$ because
$L\ne V'$. Thus $L^*$ is a common interval of the counterexample. It
contains as many labels of $\cO$ as $L$ contains labels of $\cO'$. If
this number is $0$, then $L^*=L\subseteq\cE$ has at least two labels,
contrary to \Cref{lem:pos:basic}(b). Suppose that it is $1$. Then
$L^*$ is thin and contained in some $I_\nu$. As the sets
$I_1,\dots,I_k$ are pairwise disjoint, every label of $L$ other than
$i_\nu$ gives rise to labels of $L^*$ outside $I_\nu$. So
$L\subseteq\set{i_\nu}$, contrary to $\abs{L}\ge 2$.

\emph{The choice of $P$.} If $n'$ is even, then $k\ge 1$, since $n'=n$
is odd for $k=0$, and we let $x=i_1$. If $n'$ is odd, let $x$ be any
label of $V'$. The set $V'\setminus\set{x}$ is a common interval of
the new display with $n'-1\ge 2$ labels. So there are common intervals
of the new display that have at least two labels and do not contain
$x$. Let $P$ be one of least size. The blocks of the strip formed by
the labels of $P$ are common intervals of the new display contained in
$P$. So $P$ is primitive by its choice, and by the previous paragraph
it contains at least two labels of $\cO'$.

\emph{Conclusion.} If $n'$ is even, replace the label $x=i_1$ by the
labels of $I_1$ again. The display obtained in this way has length
$n'-1+\abs{I_1}$, which is odd because $\abs{I_1}$ is even. It has as
many labels of ratio $1$ as before, an odd number $\abs{\cO}$. As
$x\notin P$, the set $P$ is also a common interval of this display,
with the same strip as before. If $n'$ is odd, keep the new display.
In both cases we have a positive display of odd length with a common
interval $P$ that is primitive and contains at least two labels of
ratio $1$. By \Cref{lem:pos:root} it has a closed current system.

It remains to replace each remaining label $i_\nu$ by the labels of
$I_\nu$. The currents next to $i_\nu$ form a jump of ratio $1$, and
by \Cref{lem:pos:thin} this jump extends over the strip formed by the
labels of $I_\nu$, in the directions given by the rows. So
\Cref{lem:glue}(a), applied to these labels one after another, gives
a closed current system of the counterexample. This contradiction
completes the proof.
\end{proof}
\section{Opposite rim signs}\label{sec:mixed}

In this section and the next four we prove \Cref{prop:pn}.
Throughout, $G$ is a cubic graph with a display of odd length $n$,
and $\sigma$ is a signature for which $C_A$ is positive and $C_B$ is
negative. The proof is by induction on $n$. This section contains the
base of the induction and the reductions that use a common interval
directly.

\subsection{Breaks}

As in \Cref{sec:prelim}, there is exactly one signature
$\sigma^{\circ}$ switching equivalent to $\sigma$ in which all edges
of $C_A$ and all spokes are positive: a switching that keeps these
edges positive is a switching at all vertices or at none. We call
$\sigma^{\circ}$ the \emph{reduced form} of $\sigma$. An edge of
$C_B$ is a \emph{break} if it is negative in the reduced form. Thus
$D$ is the number of breaks.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:breaks}
Let $\sigma$ be in cut form with respect to $(\alpha,\beta)$, with
ratios $\rho$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $1\le k<n$ the edge $b_{\beta_k}b_{\beta_{k+1}}$ is a break
if and only if $\rho_{\beta_k}\ne\rho_{\beta_{k+1}}$. The closing edge
$e_B=b_{\beta_n}b_{\beta_1}$ is a break if and only if
$\rho_{\beta_n}=\rho_{\beta_1}$.
\item Exactly two signatures are switching equivalent to $\sigma$ and
in cut form with respect to $(\alpha,\beta)$: the signature $\sigma$
itself, and the signature obtained from $\sigma$ by switching at all
vertices of $C_B$, whose ratios are $-\rho$.
\item The signature $\sigma$ is in cut form with respect to
$(\alpha',\beta)$ for every linear order $\alpha'$ that lists the
labels along $C_A$, and with respect to $(\alpha,\beta')$, where
$\beta'$ is the reverse of $\beta$.
\item Let $\beta'=(\beta_2,\dots,\beta_n,\beta_1)$. The signature
obtained from $\sigma$ by switching at $b_{\beta_1}$ is in cut form
with respect to $(\alpha,\beta')$. Its ratios agree with $\rho$
except at the label $\beta_1$, where the ratio is $-\rho_{\beta_1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The spoke $s_i$ is negative if and only if $\rho_i=1$. Switching
at all vertices $b_i$ with $\rho_i=1$ makes all spokes positive and
does not change the edges of $C_A$, which are positive because
$\varepsilon_A=1$. So it produces the reduced form. An edge of $C_B$
changes its sign if and only if the ratios of its two labels differ.
The edges $b_{\beta_k}b_{\beta_{k+1}}$ with $k<n$ are positive in
$\sigma$, and $e_B$ is negative.

(b) Switching at all vertices of $C_B$ changes the signs of the
spokes only, so it gives a signature in cut form with respect to
$(\alpha,\beta)$ with the ratios $-\rho$. Conversely, let $\sigma'$ be
switching equivalent to $\sigma$ and in cut form with respect to
$(\alpha,\beta)$. It arises from $\sigma$ by switching at a set $X$ of
vertices. Since the edges of the path $C_A-e_A$ remain positive, $X$
contains all vertices of $C_A$ or none, and likewise for $C_B$.
Switching at all vertices of $G$ changes nothing, so $\sigma'$ is one
of the two signatures.

(c) All edges of $C_A$ are positive in $\sigma$. The orders $\beta$
and $\beta'$ determine the same path of $C_B$ and the same closing
edge.

(d) The switching changes the signs of the edges $e_B$ and
$b_{\beta_1}b_{\beta_2}$ and of the spoke $s_{\beta_1}$. Afterwards
$b_{\beta_1}b_{\beta_2}$, the closing edge of $\beta'$, is the only
negative edge of $C_B$.
\end{proof}

Let $I$ be a nontrivial common interval. There are linear orders
$(\alpha,\beta)$ in which $I$ is a block of the strip
$T=(\alpha,\beta,\rho)$ of a cut form, for instance with the labels of
$I$ at the first places of both rows. Any two choices of $\beta$ with
this property differ by a reversal and by moving labels outside $I$
between the two ends of the row. By \Cref{lem:breaks} the ratios of
the labels of $I$ are therefore determined by $\sigma$ up to a common
sign, as was noted in \Cref{sec:prelim}.

\subsection{The display of length three}

The induction starts with the displays of length three, for which a
flow can be written down.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:base}
If $n=3$ and $D=3$, then $(G,\sigma)$ has a nowhere-zero
$\Ff$-flow.
\end{lemma}

\begin{proof}
Switch at all vertices of $C_B$ in the reduced form. Then all edges
of $C_A$ are positive and all other edges are negative. Let the
three edges of $C_B$ have the contributions $1$, $1$ and $3$, each
at both of its ends, as \ref{F1} requires for a negative edge. At
the three vertices of $C_B$ the rim edges contribute $2$, $4$ and
$4$ in total, so by \ref{F2} the spokes contribute $3$, $1$ and $1$
there, and the same at their ends on $C_A$. Let $c_j$ be the
contribution of the spoke at $a_{\alpha_j}$; then $c_1+c_2+c_3=0$ in
$\Ff$. Choose $x_0\in\Ff$ different from $0$, $c_1$ and $c_1+c_2$,
and put $x_1=x_0-c_1$, $x_2=x_1-c_2$. Let the edge
$a_{\alpha_j}a_{\alpha_{j+1}}$ contribute $x_j$ at $a_{\alpha_j}$ and
$-x_j$ at $a_{\alpha_{j+1}}$, with indices modulo $3$. Then \ref{F2}
holds at $a_{\alpha_j}$, where the contributions are $x_j$,
$-x_{j-1}$ and $c_j$; for $j=3$ this uses $x_3=x_0$ and
$x_0=x_2-c_3$.
\end{proof}

\subsection{Standard replacements}

Let $I$ be a nontrivial common interval, and let
$T=(\alpha,\beta,\rho)$ be the strip of a cut form in which $I$ is a
block. We call $I$ \emph{replaceable} if $\abs{I}$ is odd and $T|I$
is primitive or constant. Its \emph{standard replacement} is then
the display described by the strip $T/_{\!\tau}I$, where $\tau$ is
the ratio of an odd number of labels of $I$. We call $I$
\emph{erasable} if $\abs{I}$ is even, both ratio classes of $T|I$
have even size, and $T|I$ is primitive or constant. Its standard
replacement is then the display described by $T-I$. In both cases
the new display has an odd length $n'$ with $3\le n'<n$, its rims
have the same signs as before, and we write $D'$ for its number of
breaks.

These properties of $I$ do not depend on the choice of $T$, and the
standard replacement is determined up to switching. Indeed, let $T'$
be the strip of another cut form in which $I$ is a block. Each row of
$T'$ lists the labels along the same rim as the corresponding row of
$T$, so the labels of $I$ have in each row of $T'$ the same order as
in $T$ or the reverse order. By the remark after \Cref{lem:breaks}
there is a sign $s\in\set{1,-1}$ such that their ratios in $T'$ are
$s$ times those in $T$. So $I$ is replaceable or erasable with respect
to $T'$ if and only if it is so with respect to $T$, and if $\tau$ is
the ratio of an odd number of labels of $I$ in $T$, then $s\tau$ is
this ratio in $T'$.

By \Cref{lem:breaks}(b)--(d) the strip $T'$ arises from $T$ by a
sequence of changes of four kinds: replacing the first row by another
linear order that lists the labels along $C_A$; reversing the second
row; moving the first label of the second row to its end and
multiplying the ratio of this label by $-1$; multiplying all ratios by
$-1$. For a set $J$ of at least three labels let $T|J$ denote, as for
a block, the strip formed by the labels of $J$ with their orders and
ratios in $T$. It describes a display of length $\abs{J}$ with a
signature in cut form, whose first rim is positive and whose second
rim is negative. Each of the four changes of $T$ either leaves $T|J$
as it is or acts on $T|J$ as a change of the same kind, and it
commutes with the multiplication of the ratio of a fixed label by a
fixed sign. So by \Cref{lem:breaks}, applied to the display of length
$\abs{J}$, the strips $T|J$ and $T'|J$ describe the same display with
switching equivalent signatures, and this remains true if the ratio
of one label of $J$ is multiplied by the same sign in both strips. If
$I$ is erasable, we take $J=V\setminus I$; the two strips are $T-I$
and $T'-I$. If $I$ is replaceable, we take
$J=(V\setminus I)\cup\set{r}$ for some $r\in I$ and multiply the ratio
of $r$ by $\tau\rho_r$. It becomes $\tau$ in $T$ and $s\tau$ in $T'$,
and with $r$ in the role of the new label the two strips are
$T/_{\!\tau}I$ and $T'/_{\!s\tau}I$. In both cases $J$ has $n'\ge 3$
labels.

The \emph{footprint} of $I$ is the set of edges of $C_B$ with
at least one end among the vertices $b_i$, $i\in I$. The edges of
$C_B$ outside the footprint are also edges of the rim of the new
display.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:standard}
Let $I$ be a replaceable or erasable common interval.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If its standard replacement has a nowhere-zero $\Ff$-flow,
then so has $(G,\sigma)$.
\item An edge of $C_B$ outside the footprint of $I$ is a break of the
standard replacement if and only if it is a break of $(G,\sigma)$.
\item If $I$ is replaceable and constant, then $D'=D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \Cref{lem:currents} the new strip has a closed current system.
Let $I$ occupy the $\alpha$-ranks $p+1,\dots,p+\ell$ and the
$\beta$-ranks $q+1,\dots,q+\ell$ of $T$. If $I$ is replaceable, the
quadruple $(x_p,x_{p+1};y_q,y_{q+1})$ of the current system on
$T/_{\!\tau}I$ is a jump of ratio $\tau$ by \eqref{eq:ratio}, and it
extends over $T|I$ by \Cref{lem:easy}(a). If $I$ is erasable, the
through quadruple $(x_p,x_p;y_q,y_q)$ extends over $T|I$ by
\Cref{lem:easy}(b). In both cases \Cref{lem:glue} gives a current
system on $T$ with the same boundary, which is therefore closed.

(b) By \Cref{lem:breaks}(a), whether an edge of $C_B$ is a break
depends only on the ratios of its two labels and on whether it is the
closing edge. An edge outside the footprint joins two labels outside
$I$. These labels are consecutive in the second row of the new strip,
or they are its last and its first label, exactly as in $\beta$, and
their ratios are unchanged.

(c) Let all labels of $I$ have ratio $\tau$. The closing edge joins
the last label of $\beta$ to the first, so it does not join two
labels of the block $I$, and by \Cref{lem:breaks}(a) no edge between
two labels of $I$ is a break. The footprint contains two further
edges, which join the first and the last label of $I$ in $\beta$ to
labels outside $I$. In the new display they join the same labels to
the new label, which has ratio $\tau$, and each of them is the
closing edge of the new strip if and only if it is the closing edge
of $T$. So they are breaks of the new display if and only if they
are breaks of $(G,\sigma)$, and (b) completes the proof.
\end{proof}

\subsection{Expanding the exceptional display}

We call a display with a positive rim $C_A$ and a negative rim $C_B$
\emph{exceptional} if it has length $5$, all five edges of $C_B$ are
breaks, and no two labels are both $A$-adjacent and $B$-adjacent.
This is the exception in \Cref{prop:pn}. A standard replacement may
lead to an exceptional display, which has no nowhere-zero
$\Ff$-flow. The next two lemmas show that $(G,\sigma)$ has one all the
same. In the first, the labels of the exceptional display are the
elements of $\ZZ/5$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pentagon}
Let $T=(\alpha,\beta,\rho)$ be a strip of length $n$ in which a
non-empty set $I$ of $m$ labels occupies the first $m$ places of both
rows.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $n=m+4$,
$\alpha=(\alpha_1,\dots,\alpha_m,1,2,3,4)$,
$\beta=(\beta_1,\dots,\beta_m,2,4,1,3)$, $\rho_1=\rho_2=-1$ and
$\rho_3=\rho_4=1$. If one of the quadruples $(1,1;1,1)$,
$(4,1;1,2)$, $(4,1;3,4)$ extends over $T|I$, then $T$ has a current
system with $x_0=x_n$ and $y_0=-y_n$.
\item Let $n=m+5$, $j\in\ZZ/5$,
$\alpha=(\alpha_1,\dots,\alpha_m,0,1,2,3,4)$,
$\beta=(\beta_1,\dots,\beta_m,j+2,j+4,j+1,j+3,j)$,
$\rho_j=\rho_{j+1}=\rho_{j+2}=1$ and $\rho_{j+3}=\rho_{j+4}=-1$. Let
$q^{+}_j=(1,2;1,2)$ for $j\ne 0$ and $q^{+}_0=(1,2;3,4)$, and let
$q^{-}_j=(1,2;4,3)$ for $j\ne 2$ and $q^{-}_2=(1,2;2,1)$. If
$q^{+}_j$ or $q^{-}_j$ extends over $T|I$, then $T$ has a current
system with $x_0=x_n$ and $y_0=-y_n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Consider the following three rows of elements of $\Fx$.
\begin{equation}\label{eq:pent-odd}
\begin{array}{c|ccccc|ccccc}
\text{quadruple}&X_0&X_1&X_2&X_3&X_4&Y_0&Y_1&Y_2&Y_3&Y_4\\\hline
(1,1;1,1)&1&3&2&4&1&1&2&4&2&4\\
(4,1;1,2)&1&3&4&1&4&2&1&4&2&4\\
(4,1;3,4)&1&3&1&2&4&4&1&3&1&2
\end{array}
\end{equation}
Take the row of the quadruple that extends, and a current system
$x_0,\dots,x_m$, $y_0,\dots,y_m$ on $T|I$ with this boundary. The
quadruple is $(X_4,X_0;-Y_4,Y_0)$, so $x_m=X_0$ and $y_m=Y_0$. Put
$x_{m+i}=X_i$ and $y_{m+i}=Y_i$ for $1\le i\le 4$. Then
$x_n=X_4=x_0$ and $y_n=Y_4=-y_0$. Condition \eqref{eq:ratio} at the
labels $2$, $4$, $1$, $3$, which have the $\beta$-ranks
$m+1,\dots,m+4$, reads
\begin{align*}
 Y_1-Y_0&=-(X_2-X_1), & Y_2-Y_1&=X_4-X_3,\\
 Y_3-Y_2&=-(X_1-X_0), & Y_4-Y_3&=X_3-X_2 ,
\end{align*}
with all four differences non-zero. This holds in each row of
\eqref{eq:pent-odd}.

(b) Consider the following ten rows of elements of $\Fx$.
\begin{equation}\label{eq:pent-even}
\begin{array}{cc|c|ccccc|ccccc}
j&\tau&q^{\tau}_j&X_0&X_1&X_2&X_3&X_4&Y_0&Y_1&Y_2&Y_3&Y_4\\\hline
0&+&(1,2;3,4)&1&4&3&2&1&3&4&2&3&2\\
0&-&(1,2;4,3)&1&2&3&4&1&4&2&3&2&1\\
1&+&(1,2;1,2)&1&4&3&4&1&3&4&3&1&4\\
1&-&(1,2;4,3)&1&3&4&2&1&1&2&3&4&1\\
2&+&(1,2;1,2)&1&3&4&2&1&1&4&2&3&4\\
2&-&(1,2;2,1)&1&3&2&3&1&4&2&3&4&3\\
3&+&(1,2;1,2)&1&3&2&4&1&1&2&4&2&4\\
3&-&(1,2;4,3)&1&3&4&3&1&2&1&4&2&1\\
4&+&(1,2;1,2)&1&2&4&3&1&3&4&3&1&4\\
4&-&(1,2;4,3)&1&4&3&2&1&1&2&1&2&1
\end{array}
\end{equation}
Take the row for $j$ and the sign $\tau$ of the quadruple that
extends, and a current system $x_0,\dots,x_m$, $y_0,\dots,y_m$ on
$T|I$ with boundary $q^{\tau}_j$. So $x_0=1$ and $x_m=2$. Put $x_{m+1+i}=X_i$ and
$y_{m+1+i}=Y_i$ for $0\le i\le 4$. In each row $X_4=1=x_0$ and
$Y_4=-y_0$. Let $\delta_0=X_0-2$ and $\delta_i=X_i-X_{i-1}$ for
$1\le i\le 4$; these are the increments of the labels $0,\dots,4$ in
the first row. Condition \eqref{eq:ratio} at the labels $j+2$,
$j+4$, $j+1$, $j+3$, $j$ reads
\begin{align*}
 Y_0-y_m&=\delta_{j+2}, & Y_1-Y_0&=-\delta_{j+4}, & Y_2-Y_1&=\delta_{j+1},\\
 Y_3-Y_2&=-\delta_{j+3}, & Y_4-Y_3&=\delta_j , &&
\end{align*}
with all five differences non-zero, where $y_m$ is the last entry of
$q^{\tau}_j$. This holds in each row of \eqref{eq:pent-even}.
\end{proof}

With these current systems we can treat a standard replacement that
leads to the exceptional display.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:expand}
If the standard replacement of a replaceable or erasable common
interval $I$ is exceptional, then $(G,\sigma)$ has a nowhere-zero
$\Ff$-flow.
\end{lemma}

\begin{proof}
Choose a cut form whose strip $T=(\alpha,\beta,\rho)$ has the labels
of $I$ at the first $m=\abs{I}$ places of both rows.

Let $I$ be replaceable. Name the new label $0$ and the other labels
so that the first row of $T/_{\!\tau}I$ is $(0,1,2,3,4)$. In the
exceptional display $C_B$ joins exactly the pairs of labels that are
not $A$-adjacent, so the second row is $(0,2,4,1,3)$ or
$(0,3,1,4,2)$. In the second case we reverse the direction of $C_A$,
choose the first row so that it begins with the labels of $I$ again,
and rename the labels by $i\mapsto -i$; by \Cref{lem:breaks}(c) the
ratios do not change. So let the second row be $(0,2,4,1,3)$. All
its edges are breaks. By \Cref{lem:breaks}(a) this means
$\rho_2\ne\tau$, $\rho_4\ne\rho_2$, $\rho_1\ne\rho_4$,
$\rho_3\ne\rho_1$ and $\rho_3=\tau$. Multiplying all ratios by $-1$
if necessary, as \Cref{lem:breaks}(b) allows, we have $\tau=1$,
$\rho_1=\rho_2=-1$ and $\rho_3=\rho_4=1$. This is the situation of
\Cref{lem:pentagon}(a), where $T|I$ is primitive or constant, has
odd length $m\ge 3$, and an odd number of its labels have ratio $1$.
If $T|I$ is constant, all its ratios are $1$, and $(1,1;1,1)$ extends
over it by \Cref{lem:oddthrough}. Let $T|I$ be primitive, let $t$ be
the function with multiplier $-1$ on $T|I$, let $d=1$, and let
$Q=\set{u_1,u_m,v_1}$ and $Q'=\set{u_1,u_m,v_m}$. The sum of the
values of $t$ has the parity of the number of labels of ratio $1$,
by \eqref{eq:total-bits}, so it is odd. If $H(T|I,t)-Q$ or
$H(T|I,t)-Q'$ has a perfect matching, \Cref{lem:encode} shows that
$(4,1;-4,-3)=(4,1;1,2)$ or $(4,1;-2,-1)=(4,1;3,4)$ extends. Otherwise
\Cref{lem:four}(c) gives an obstruction for the set of all four
ends. Since $T|I$ is primitive, and by \ref{O1} and \ref{O3}, it has
no blocks. By \eqref{eq:alt} a label of ranks $j$ and $k$ has
$s_\alpha\equiv j$ and $s_\beta\equiv k$, and then \ref{O4} and
\eqref{eq:phase} give $\iv{\rho_i\ne -1}=1$ for every label. So all
ratios of $T|I$ are $1$, and $(1,1;1,1)$ extends over $T|I$ by
\Cref{lem:oddthrough}. Hence one of the three quadruples extends in
all cases, and \Cref{lem:pentagon}(a) and \Cref{lem:currents} give the
flow.

Let $I$ be erasable. Name the labels outside $I$ so that the first
row of $T-I$ is $(0,1,2,3,4)$. Consecutive labels of its second row
differ by $2$ throughout or by $-2$ throughout. In the second case
we reverse the direction of $C_A$ as before and rename by
$i\mapsto 4-i$. So the second row is $(j+2,j+4,j+1,j+3,j)$ for some
$j\in\ZZ/5$. All its edges are breaks, so by \Cref{lem:breaks}(a)
consecutive labels of this row have different ratios, and
$\rho_j=\rho_{j+2}$. After multiplying all ratios by $-1$ if
necessary, $\rho_j=\rho_{j+1}=\rho_{j+2}=1$ and
$\rho_{j+3}=\rho_{j+4}=-1$. This is the situation of
\Cref{lem:pentagon}(b). Let $\tau$ be the ratio of some label of
$I$. The quadruple $q^{\tau}_j=(x,x';y,y')$ is a jump of ratio
$\tau$ with $x'\ne -x$ and $y'\ne -y$, so it extends over $T|I$ by
\Cref{lem:easy}(b). \Cref{lem:pentagon}(b) and \Cref{lem:currents}
give the flow.
\end{proof}

\subsection{The standing hypotheses}

The rest of the proof of \Cref{prop:pn} works under the following
hypotheses. All three are assumed in \Cref{sec:blocks}. In
\Cref{sec:tests,sec:shores,sec:moving} only \ref{H1} and \ref{H3} are
needed, together with a fourth hypothesis stated there.
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3.2em]
\item\label{H1} The length $n\ge 5$ is odd, $C_A$ is positive, $C_B$
is negative, and $D\ge 3$.
\item\label{H2} \Cref{prop:pn} holds for every display of odd length
less than $n$.
\item\label{H3} Every standard replacement of a replaceable or
erasable common interval gives a display with exactly one break.
\end{enumerate}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:reduce}
If \ref{H1} and \ref{H2} hold and \ref{H3} fails, then $(G,\sigma)$
has a nowhere-zero $\Ff$-flow.
\end{lemma}

\begin{proof}
Some standard replacement gives a display of odd length $n'<n$ with
$D'\ne 1$. Since $D'$ is odd, $D'\ge 3$. By \ref{H2} this display has
a nowhere-zero $\Ff$-flow or is exceptional. In the first case
\Cref{lem:standard}(a) applies, in the second \Cref{lem:expand}.
\end{proof}

The first consequence of \ref{H3} concerns constant intervals.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:noconstant}
Under \ref{H1} and \ref{H3} no nontrivial common interval of odd
size is constant.
\end{lemma}

\begin{proof}
Such an interval is replaceable, and its standard replacement has
$D'=D\ge 3$ by \Cref{lem:standard}(c).
\end{proof}

\section{An even common interval with two odd ratio classes}\label{sec:blocks}

In this section we assume \ref{H1}, \ref{H2} and \ref{H3}. We call a
nontrivial common interval \emph{doubly odd} if both its ratio
classes have odd size. Such an interval has even size. By
\Cref{lem:breaks} the definition does not depend on the cut form in which the
interval is a block.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:blocks}
Assume \ref{H1}, \ref{H2} and \ref{H3}. If some nontrivial common
interval of even size has both ratio classes of odd size, then
$(G,\sigma)$ has a nowhere-zero $\Ff$-flow.
\end{proposition}

For the rest of the section we suppose that there is a doubly odd
interval. We fix one of largest size, call it $E$, and put
$O=V\setminus E$. Thus $\abs{O}$ is odd, and $\abs{O}\ge 3$ because
$\abs{E}\le n-2$. The maximality of $E$ is used in the following
form.
\begin{equation}\label{eq:blk:max}
\begin{minipage}{.82\linewidth}
If a nontrivial common interval $X$ of even size contains $E$
properly, then both ratio classes of $X$ have even size.
\end{minipage}
\end{equation}
The proof of \Cref{prop:blocks} tries to extend currents over the
complement of a doubly odd interval by the matchings of
\Cref{sec:encoding}. We do this first for $E$ and then, if
necessary, for a second doubly odd interval inside $O$. When both
attempts fail, the obstructions exhibit a common interval $K$ of odd
size such that $K$ and $V\setminus K$ can be treated separately.

\subsection{Cutting the rims at an interval}

A \emph{cut strip} is the strip $(\alpha,\beta,\rho)$ of a signature
that is switching equivalent to $\sigma$ and in cut form with respect
to $(\alpha,\beta)$. By \Cref{lem:currents} the signed graph
$(G,\sigma)$ has a nowhere-zero $\Ff$-flow as soon as some cut strip
has a closed current system, that is, one with $x_0=x_n$ and
$y_0=-y_n$. \Cref{lem:breaks} shows that a cut strip
$(\alpha,\beta,\rho)$ can be changed into other cut strips in the
following ways.
\begin{enumerate}[label=\textup{(M\arabic*)},leftmargin=3.2em]
\item\label{M1} Replace $\alpha$ by any linear order that lists the
labels along $C_A$, and keep $\beta$ and $\rho$.
\item\label{M2} Replace $\beta$ by its reverse, and keep $\alpha$ and
$\rho$.
\item\label{M3} If $\beta=(\beta',\beta'')$ is the concatenation of
two sequences, replace it by $(\beta'',\beta')$ and multiply the
ratios of the labels of $\beta'$ by $-1$.
\item\label{M4} Multiply all ratios by $-1$.
\end{enumerate}
For \ref{M3} we apply \Cref{lem:breaks}(d) to the labels of $\beta'$
one after the other.

If the labels of a set $J$ stand at consecutive places of a linear
order $\alpha$, we write $\alpha^J$ for the sequence of these labels
in the order of $\alpha$. We use the same letter for a sequence of
labels and for the set of its terms, and we write $\overline{\alpha}$
for the reverse of a sequence $\alpha$.

Let $R$ be a doubly odd interval and $P=V\setminus R$. The size of
$P$ is odd and at least $3$. A cut strip $T=(\alpha,\beta,\rho)$ is
\emph{adapted to $R$} if $\alpha=(\alpha^R,\alpha^P)$,
$\beta=(\beta^R,\beta^P)$ and the number of labels $i\in P$ with
$\rho_i=1$ is even. There is such a strip: the rows can be chosen in
this way because $R$ is a common interval, and since $\abs{P}$ is
odd, \ref{M4} changes the parity of the number of labels of ratio
$1$ in $P$. When $T$ is adapted to $R$, the letter $t$ denotes the
function with multiplier $1$ on the strip $T|P$. Thus
\begin{equation}\label{eq:blk:t}
  t_i\equiv j+k+\iv{\rho_i=-1}\pmod 2
\end{equation}
for a label $i\in P$ of ranks $j$ and $k$ in $T|P$. For a block $J$
of $T|P$ let $r_\alpha(J)$ and $r_\beta(J)$ be the least
$\alpha$-rank and the least $\beta$-rank of its labels in $T|P$, and
let $J_+=\set{i\in J:\rho_i=1}$ and $J_-=J\setminus J_+$. By
\eqref{eq:blocksum},
\begin{equation}\label{eq:blk:sum}
  t(J)\equiv\abs{J}\,(r_\alpha(J)+r_\beta(J))+\abs{J_-}\pmod 2 .
\end{equation}

A \emph{partition} of an adapted strip $T$ is a set $\mathcal L$ of
pairwise disjoint blocks of $T|P$ with union $P$. Its elements are
its \emph{parts}. An \emph{even part} is a part of even size, and an
\emph{odd part} is a part of odd size; a single label can be an odd
part. The parts follow each other in a certain order in each of the
rows $\alpha^P$ and $\beta^P$. The \emph{positions} $c_\alpha(L)$ and
$c_\beta(L)$ of a part $L$ are its places in these two orders,
counted from $1$. So ranks count labels and positions count parts.
The partition is \emph{regular} if the number of parts is odd and
\begin{equation}\label{eq:blk:part}
  t(L)\equiv 1+c_\alpha(L)+c_\beta(L)\pmod 2
  \qquad\text{for every part }L .
\end{equation}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:blk:reverse}
Let $T=(\alpha,\beta,\rho)$ be adapted to $R$. Let $\rho^{*}$ agree
with $\rho$ on $P$ and with $-\rho$ on $R$. Then the strips
\[
 \bigl((\overline{\alpha^R},\overline{\alpha^P}),\,\beta,\,\rho\bigr)
 \qquad\text{and}\qquad
 \bigl(\alpha,\,(\overline{\beta^R},\overline{\beta^P}),\,
       \rho^{*}\bigr)
\]
are cut strips adapted to $R$. They have the same function $t$ on
$P$ and the same blocks inside $P$ as $T$. The parities of
$r_\alpha(J)$ and $r_\beta(J)$ are the same as in $T$ for every such
block $J$ of odd size. A regular partition of $T$ is a regular
partition of both strips, and the parities of the positions of its
parts are the same as in $T$.
\end{lemma}

\begin{proof}
The first strip arises by \ref{M1}. For the second, \ref{M3} gives
the row $(\beta^P,\beta^R)$ with the ratios $\rho^{*}$, and \ref{M2}
reverses this row. The ratios on $P$ have not changed, so both strips
are adapted to $R$. When the row $\alpha^P$ is reversed, a label of
rank $j$ receives the rank $\abs{P}+1-j\equiv j$, because $\abs{P}$ is
odd. So $t$ does not change. If $J$ has odd size $\ell$ and the least
rank $r$, its least rank after the reversal is
$\abs{P}+1-(r+\ell-1)\equiv r$. For a partition with an odd number $N$
of parts, the position $c$ becomes $N+1-c\equiv c$. Hence
\eqref{eq:blk:part} remains true. The same computations apply to the
row $\beta^P$.
\end{proof}

We call the first strip of the lemma the strip obtained from $T$ by
\emph{reversing $\alpha$}, and the second one the strip obtained by
\emph{reversing $\beta$}.

The next lemma describes how ranks, ratios and positions change when
the rims are cut at a block $J$ of $P$ and no longer at $R$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:blk:cut}
Let $T=(\alpha,\beta,\rho)$ be adapted to $R$, let $J\ne P$ be a
block of $T|P$, and write
\[
  \alpha^P=(U_\alpha,\alpha^J,V_\alpha),\qquad
  \beta^P=(U_\beta,\beta^J,V_\beta),
\]
where some of the sequences $U_\alpha,V_\alpha,U_\beta,V_\beta$ may
be empty. Let
\[
  \alpha'=(\alpha^J,V_\alpha,\alpha^R,U_\alpha),\qquad
  \beta'=(\beta^J,V_\beta,\beta^R,U_\beta),
\]
and let $\rho'_i=-\rho_i$ for $i\in R\cup U_\beta$ and
$\rho'_i=\rho_i$ for all other labels.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $T^J=(\alpha',\beta',\rho')$ is a cut strip, and
\begin{equation}\label{eq:blk:count}
  \abs{\set{i\in V\setminus J:\rho'_i=1}}
     \equiv\abs{J_+}+r_\beta(J)\pmod 2 .
\end{equation}
\item Let $\lambda\in\set{1,-1}$ and let $t'$ be the function with
multiplier $\lambda$ on the strip $T^J|(V\setminus J)$. Then every
label $i\in P\setminus J$ satisfies
\begin{equation}\label{eq:blk:toggle}
  t'_i\equiv t_i+\iv{i\in U_\alpha}+r_\alpha(J)+r_\beta(J)
        +\iv{\lambda=-1}\pmod 2 .
\end{equation}
\item Let $\mathcal L$ be a partition of $T$ with an odd number of
parts, let $J\in\mathcal L$, and suppose that $c_\alpha(J)$ and
$c_\beta(J)$ are even. The sets in
$(\mathcal L\setminus\set{J})\cup\set{R}$ are blocks of
$T^J|(V\setminus J)$. In each of the two rows of this strip the place
of $R$ in the sequence of these blocks is even, and the place of
every $L\in\mathcal L\setminus\set{J}$ has the parity of
$c_\alpha(L)$ in the first row and of $c_\beta(L)$ in the second row.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The row $\alpha'$ lists the labels along $C_A$, so \ref{M1} allows
it. We have $\beta=(\beta^R,U_\beta,\beta^J,V_\beta)$, and \ref{M3},
used to move the initial segment $(\beta^R,U_\beta)$ to the end, gives
the row and the ratios of $T^J$. For a set $X$ of labels write $X_+$
and $X_-$ for the sets of labels $i\in X$ with $\rho_i=1$ and
$\rho_i=-1$. The left side of \eqref{eq:blk:count} is
$\abs{(V_\beta)_+}+\abs{R_-}+\abs{(U_\beta)_-}$. Since $\abs{P_+}$ is
even, $\abs{(V_\beta)_+}\equiv\abs{J_+}+\abs{(U_\beta)_+}$. Moreover
$\abs{R_-}$ is odd and
$\abs{(U_\beta)_+}+\abs{(U_\beta)_-}=\abs{U_\beta}=r_\beta(J)-1$. The
sum is congruent to $\abs{J_+}+(r_\beta(J)-1)+1$.

(b) Let $i$ have the ranks $j,k$ in $T|P$ and the ranks $j',k'$ in
$T^J|(V\setminus J)$, whose rows are $(V_\alpha,\alpha^R,U_\alpha)$
and $(V_\beta,\beta^R,U_\beta)$. If $i\in V_\alpha$, then
$j'=j-\abs{U_\alpha}-\abs{J}\equiv j+r_\alpha(J)-1+\abs{J}$. If
$i\in U_\alpha$, then $j'=j+\abs{V_\alpha}+\abs{R}$, where
$\abs{R}$ is even and, because $\abs{P}$ is odd,
$\abs{V_\alpha}=\abs{P}-\abs{J}-(r_\alpha(J)-1)
\equiv\abs{J}+r_\alpha(J)$. The same holds for the second row. So
\begin{equation}\label{eq:blk:ranks}
\begin{split}
  j'&\equiv j+\abs{J}+r_\alpha(J)+1+\iv{i\in U_\alpha},\\
  k'&\equiv k+\abs{J}+r_\beta(J)+1+\iv{i\in U_\beta}
\end{split}
\pmod 2 .
\end{equation}
By the definition of $\rho'$, and since $i\notin R$,
\[
  \iv{\rho'_i\ne\lambda}\equiv
  \iv{\rho_i=-1}+\iv{i\in U_\beta}+\iv{\lambda=-1}\pmod 2 .
\]
Adding the three congruences and comparing with \eqref{eq:blk:t}
gives \eqref{eq:blk:toggle}; the terms $\abs{J}+1$ and
$\iv{i\in U_\beta}$ occur twice.

(c) A part $L\ne J$ is a block of $T|P$ disjoint from $J$. So it is
contained in $U_\alpha$ or $V_\alpha$ and in $U_\beta$ or $V_\beta$,
and it is a block of $T^J|(V\setminus J)$. Let $N=\abs{\mathcal L}$
and $c=c_\alpha(J)$. In the first row
$(V_\alpha,\alpha^R,U_\alpha)$ the sequence $V_\alpha$ consists of
$N-c$ parts, an odd number. So $R$ has the place $N-c+1$, which is
even. A part $L$ in $V_\alpha$ has the place $c_\alpha(L)-c\equiv
c_\alpha(L)$, and a part $L$ in $U_\alpha$ has the place
$(N-c+1)+c_\alpha(L)\equiv c_\alpha(L)$. The second row is treated in
the same way.
\end{proof}

\subsection{The test at a doubly odd interval}

The following lemma is the form in which the matchings of
\Cref{sec:encoding} are applied to a strip adapted to $R$. It converts
a missing flow into a regular partition.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:blk:test}
Let $T=(\alpha,\beta,\rho)$ be adapted to $R$, and let $\mathcal E$
be a partition of $T$ with at least two parts, in which every part
with at least two labels has property \ref{C1} or \ref{C2} of
\Cref{lem:compress} with respect to $T|P$ and $t$. If $(G,\sigma)$
has no nowhere-zero $\Ff$-flow, then $T$ has a regular partition
$\mathcal L$ with the following properties. Every part of
$\mathcal L$ is an element of $\mathcal E$ or the union of at least
two elements of $\mathcal E$. In the second case, $t(L)=1$ and both
positions $c_\alpha(L)$ and $c_\beta(L)$ are even.
\end{lemma}

\begin{proof}
Let $\cJ$ be the set of elements of $\mathcal E$ with at least two
labels, let $m=\abs{P}$ and $M=\abs{\mathcal E}$, and let $S$ be the
strip $(T|P)/\cJ$ of length $M$, with the function $s=t/\cJ$. The
labels of $S$ correspond to the elements of $\mathcal E$. The number
of labels of ratio $1$ in $P$ is even and $\abs{P}$ is odd, so
\eqref{eq:blk:sum} for $J=P$ gives
\begin{equation}\label{eq:blk:oddsum}
  t(P)\equiv\abs{P}\,(1+1)+\abs{P_-}\equiv 1\pmod 2 ,
\end{equation}
and the sum of the values of $s$ is odd as well. We consider the
sets of ends
\[
  Q=\set{u_1,v_1,v_m}\qquad\text{and}\qquad Q'=\set{u_m,v_1,v_m}
\]
of $H(T|P,t)$ and the corresponding sets of ends of $H(S,s)$.

Suppose that $H(S,s)-Q$ or $H(S,s)-Q'$ has a perfect matching. By
\Cref{lem:compress} the graph $H(T|P,t)-Q$ or $H(T|P,t)-Q'$ has one.
We apply \Cref{lem:encode} with $d=-1$ and $\lambda=1$. Since $m$ is
odd, $h_0$ takes the values $h_0(0)=2$ and $h_0(1)=4$, and $h_m$ takes
the values $h_m(0)=3$ and $h_m(1)=1$. So the quadruple
\[
  (-4,-3;\,-4,-1)=(1,2;1,4)\qquad\text{or}\qquad
  (-2,-1;\,-4,-1)=(3,4;1,4)
\]
extends over $T|P$. The strip $T|R$ has even length and two ratio
classes of odd size, so by \Cref{lem:easy}(c) the quadruples
$(2,1;1,1)$ and $(4,3;1,1)$ extend over it. In the first case we
combine a current system on $T|R$ with boundary $(2,1;1,1)$ and one
on $T|P$ with boundary $(1,2;1,4)$ to a current system on $T$ with
boundary $(2,2;1,4)$. In the second case we combine boundaries
$(4,3;1,1)$ and $(3,4;1,4)$ to the boundary $(4,4;1,4)$. Since
$1=-4$ in $\Ff$, the current system on $T$ is closed in both cases,
and $(G,\sigma)$ has a nowhere-zero $\Ff$-flow.

So neither graph has a perfect matching. Since $\abs{Q}=3$ has the
parity of the sum of the values of $s$, \Cref{lem:four}(c) gives an
obstruction $(\mathcal W,s_\alpha,s_\beta)$ for $S$, $s$ and the set
of all four ends. Let $\mathcal L$ consist of the unions of the
elements of $\mathcal E$ that belong to one block of $\mathcal W$,
for every block, and of the elements of $\mathcal E$ outside the
blocks. These sets are blocks of $T|P$, so $\mathcal L$ is a
partition of $T$, and the positions of its parts are the places of
the corresponding entries in the compressed rows of $S$. All four
ends belong to the set of ends of the obstruction. So
\eqref{eq:alt} says that $s_\alpha\equiv c_\alpha(L)$ and
$s_\beta\equiv c_\beta(L)$ at the entry of a part $L$, and the number
of parts is odd. If $L$ comes from a block of $\mathcal W$, then
$s_\alpha=s_\beta=0$ and $t(L)=1$ by \ref{O1}. So both positions are
even, and \eqref{eq:blk:part} holds. If $L\in\mathcal E$ lies outside
the blocks, \ref{O4} gives $c_\alpha(L)+c_\beta(L)\equiv 1+t(L)$,
which is \eqref{eq:blk:part}.
\end{proof}

If $\mathcal E$ consists of the single labels of $P$, the condition
on $\mathcal E$ is void. The conclusion then says that $T$ has a
regular partition in which every part with at least two labels has
$t(L)=1$ and two even positions. We call a regular partition with
this property a \emph{first partition}.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:blk:first}
Let $T$ be adapted to $E$, and let $\mathcal L$ be a first partition
of $T$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every even part is doubly odd, and the number of even parts is
even.
\item If $L$ is an odd part with at least two labels, then
$r_\alpha(L)$ is even, and the number of even parts that precede $L$
in $\alpha$ is even.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An even part $L$ has at least two labels, so $t(L)=1$, and
$\abs{L_-}$ is odd by \eqref{eq:blk:sum}. Since $\abs{L}$ is even,
both ratio classes have odd size. The set $L$ is a common interval
contained in $O$, and $2\le\abs{L}\le n-\abs{E}\le n-2$. So it is
doubly odd. The number of odd parts has the parity of
$\abs{O}$, which is odd. The number of all parts is odd too, so the
number of even parts is even.

(b) Since $c_\alpha(L)$ is even, $L$ is not the only part, so
$L\ne O$. We cut at $J=L$ as in \Cref{lem:blk:cut} with $R=E$. The
set $V\setminus L$ is a common interval of even size at most $n-3$,
and it contains $E$ properly. By \eqref{eq:blk:max} its ratio classes
have even size. So the left side of \eqref{eq:blk:count} is even, and
$\abs{L_+}\equiv r_\beta(L)$. As $\abs{L}$ is odd,
$\abs{L_-}\equiv r_\beta(L)+1$, and \eqref{eq:blk:sum} gives
\[
  1=t(L)\equiv r_\alpha(L)+r_\beta(L)+r_\beta(L)+1
   \equiv r_\alpha(L)+1\pmod 2 .
\]
So $r_\alpha(L)$ is even. The parts preceding $L$ in $\alpha$ contain
$r_\alpha(L)-1$ labels, an odd number, so an odd number of them have
odd size. Their total number $c_\alpha(L)-1$ is odd as well. Hence an
even number of them have even size.
\end{proof}

\subsection{A sufficient configuration}\label{sec:blk:config}

A \emph{configuration} $(R,T,\mathcal L,K)$ consists of a doubly odd
interval $R$, a strip $T=(\alpha,\beta,\rho)$ adapted to $R$, a
regular partition $\mathcal L$ of $T$ and a part $K\in\mathcal L$
such that the following conditions hold.
\begin{enumerate}[label=\textup{(K\arabic*)},leftmargin=3.2em]
\item\label{K1} $R=E$ or $R\subseteq O$.
\item\label{K2} Every part $L$ of $\mathcal L$ is constant of odd
size or has $t(L)=1$.
\item\label{K3} $K$ has odd size and is not constant, and
$c_\alpha(K)$ and $c_\beta(K)$ are even.
\item\label{K4} Every part that precedes $K$ in $\alpha$ is constant
and has odd size.
\item\label{K5} $E$ is a proper subset of $R\cup V_\alpha$, where
$V_\alpha$ is the set of labels that follow $K$ in $\alpha$.
\end{enumerate}
In \ref{K2} and \ref{K4} a single label counts as a constant part of
odd size.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:config}
If there is a configuration, then $(G,\sigma)$ has a nowhere-zero
$\Ff$-flow.
\end{lemma}

The proof occupies the rest of this subsection. We fix a
configuration $(R,T,\mathcal L,K)$ and put $P=V\setminus R$ and
$C=V\setminus K$. We write
\[
  \alpha^P=(U_\alpha,\alpha^K,V_\alpha),\qquad
  \beta^P=(U_\beta,\beta^K,V_\beta),\qquad
  \lambda=(-1)^{r_\beta(K)} ,
\]
and we cut at $K$. Let $T^K=(\alpha',\beta',\rho')$ be the strip of
\Cref{lem:blk:cut} for $J=K$, let $S=T^K|C$, a strip with the rows
$(V_\alpha,\alpha^R,U_\alpha)$ and $(V_\beta,\beta^R,U_\beta)$, and
let $t'$ be the function with multiplier $\lambda$ on $S$. Let
$\mathcal E=(\mathcal L\setminus\set{K})\cup\set{R}$ and let
$N=\abs{\mathcal L}=\abs{\mathcal E}$, an odd number. The elements of
$\mathcal E$ are blocks of $S$, by \Cref{lem:blk:cut}(c), and we call
them the \emph{entries}. Let $\delta(e)=1$ if the entry $e$ is
contained in $U_\alpha$, and let $\delta(e)=0$ otherwise. So on the
first row of $S$ the value of $\delta$ is $0$ at the entries in
$V_\alpha$ and at $R$, and then $1$ at the entries in $U_\alpha$; see
the upper part of Figure~\hyperlink{gp:fig:rot}{1}.

\begin{figure}[t]
\hypertarget{gp:fig:rot}{}%
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
    bx/.style={pe,draw=black},
    dx/.style={pe,draw=black,fill=black!12}]
\node[anchor=west] at (0,3.35) {cut at $K$, first row of $T^K|(V\setminus K)$};
\draw[bx] (0,2.3) rectangle (4.6,2.94);
\draw[bx] (4.6,2.3) rectangle (5.8,2.94);
\draw[dx] (5.8,2.3) rectangle (11,2.94);
\node at (2.3,2.62) {$V_\alpha$};
\node at (5.2,2.62) {$R$};
\node at (8.4,2.62) {$U_\alpha$};
\node at (2.9,1.96) {$\delta=0$};
\node at (8.4,1.96) {$\delta=1$};
\node[anchor=west] at (0,1.2) {cut at $F$, first row of $T^F|(V\setminus F)$};
\draw[dx] (0,.15) rectangle (2.7,.79);
\draw[bx] (2.7,.15) rectangle (3.9,.79);
\draw[dx] (3.9,.15) rectangle (6.6,.79);
\draw[bx] (6.6,.15) rectangle (7.8,.79);
\draw[bx] (7.8,.15) rectangle (11,.79);
\node at (1.35,.47) {after $F$};
\node at (3.3,.47) {$Z$};
\node at (5.25,.47) {after $Z$};
\node at (7.2,.47) {$E$};
\node at (9.4,.47) {before $F$};
\node at (1.35,-.19) {$\delta=1$};
\node at (3.3,-.19) {$\delta=0$};
\node at (5.25,-.19) {$\delta=1$};
\node at (8.8,-.19) {$\delta=0$};
\end{tikzpicture}
\caption{The function $\delta$ in \eqref{eq:blk:one} (above) and in
\eqref{eq:blk:second} (below). Each of $R$, $Z$ and $E$ is a single
entry, and each of the other boxes consists of an odd number of
entries. Lengths are schematic.}
\label{fig:rot}
\end{figure}
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:rot}{}\fi

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:blk:bits}
The fixed configuration has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Each of $U_\alpha$ and $V_\alpha$ is the union of an odd number
of parts and has an odd number of labels. In particular
$r_\alpha(K)$ is even.
\item $\abs{K}\ge 3$, both ratio classes of $C$ have even size, and
$\abs{K_+}\equiv r_\beta(K)\pmod 2$.
\item An entry $e$ at the place $j$ of the first row and at the
place $k$ of the second row, counted in entries, satisfies
\begin{equation}\label{eq:blk:one}
  t'(e)\equiv 1+j+k+\delta(e)\pmod 2 .
\end{equation}
\item Every entry with at least two labels has property \ref{C1} or
\ref{C2} of \Cref{lem:compress} with respect to $S$ and $t'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \ref{K3}, $U_\alpha$ consists of $c_\alpha(K)-1$ parts, an odd
number, and these have odd size by \ref{K4}. So $\abs{U_\alpha}$ is
odd and $r_\alpha(K)=\abs{U_\alpha}+1$ is even. The number of parts
in $V_\alpha$ is $N-c_\alpha(K)$, which is odd, and
$\abs{V_\alpha}=\abs{P}-\abs{K}-\abs{U_\alpha}$ is odd because
$\abs{P}$, $\abs{K}$ and $\abs{U_\alpha}$ are odd.

(b) Since $K$ is not constant and has odd size, $\abs{K}\ge 3$. So
$C$ is a common interval of even size at most $n-3$, and by \ref{K5}
it contains $E$ properly. By \eqref{eq:blk:max} its ratio classes
have even size. So the left side of \eqref{eq:blk:count} for $J=K$ is
even, which gives $\abs{K_+}\equiv r_\beta(K)$.

(c) Since $r_\alpha(K)$ is even and
$\iv{\lambda=-1}\equiv r_\beta(K)$, \eqref{eq:blk:toggle} becomes
\begin{equation}\label{eq:blk:rerank}
  t'_i\equiv t_i+\iv{i\in U_\alpha}\pmod 2
  \qquad(i\in P\setminus K) .
\end{equation}
Let $e\in\mathcal L\setminus\set{K}$. If $e\subseteq V_\alpha$, then
$t'(e)=t(e)$. If $e\subseteq U_\alpha$, then $\abs{e}$ is odd by
\ref{K4}, so $t'(e)\equiv t(e)+1$. In both cases
$t'(e)\equiv t(e)+\delta(e)$. By \Cref{lem:blk:cut}(c) the places
$j,k$ of $e$ have the parities of $c_\alpha(e)$ and $c_\beta(e)$, so
\eqref{eq:blk:one} follows from \eqref{eq:blk:part}. For $e=R$ the
places $j$ and $k$ are even by \Cref{lem:blk:cut}(c), and
$\delta(R)=0$. Since $\abs{R}$ is even, $t'(R)$ has the parity of the
number of labels of $R$ with $\rho'_i\ne\lambda$, by
\eqref{eq:blocksum}. This number is odd because $R$ is doubly odd, and
\eqref{eq:blk:one} holds.

(d) We have just seen that $t'(R)=1$. Let $e\ne R$ be an entry with
at least two labels and with $t'(e)=0$. If $e\subseteq U_\alpha$,
then $e$ is constant of odd size by \ref{K4}. If
$e\subseteq V_\alpha$, then $t(e)=t'(e)=0$, and $e$ is constant of
odd size by \ref{K2}. As $e$ is contained in $U_\beta$ or in
$V_\beta$, the ratios $\rho'$ of its labels are equal too. So $e$ has
property \ref{C2} by the remark after \Cref{lem:compress}.
\end{proof}

Let $\cJ$ be the set of entries with at least two labels. We write
$S/\cJ$ for the strip of length $N$ whose labels are the entries, and
we keep the notation $t'$ for the function $t'/\cJ$, so $t'$ has the
value $t'(e)$ at the entry $e$. By \Cref{lem:blk:bits}(b) and
\eqref{eq:blocksum} the sum of all values of $t'$ is even. By
\Cref{lem:blk:bits}(d) and \Cref{lem:compress},
\begin{equation}\label{eq:blk:compressed}
\begin{minipage}{.82\linewidth}
if $H(S/\cJ,t')-Q$ has a perfect matching for a set $Q$ of ends, then
so has $H(S,t')-Q$.
\end{minipage}
\end{equation}
Let $W$ be a block of $S/\cJ$ with $\ell$ entries, whose least ranks
in the two rows of $S/\cJ$ are $j_0$ and $k_0$. The sum of the
$2\ell$ ranks of its entries is $\ell(j_0+k_0)+\ell(\ell-1)$, so
\eqref{eq:blk:one} gives
\begin{equation}\label{eq:blk:W}
  t'(W)\equiv\ell\,(1+j_0+k_0)+\sum_{e\in W}\delta(e)\pmod 2 .
\end{equation}
Suppose that $\ell$ is even and $t'(W)=1$. Then $\delta$ has an odd
sum over $W$. So $\delta$ is not constant on $W$, and because the
entries of $W$ are consecutive in the first row,
\begin{equation}\label{eq:blk:cross}
\begin{minipage}{.82\linewidth}
a block $W$ with an even number of entries and with $t'(W)=1$
contains $R$ and the first entry of $U_\alpha$.
\end{minipage}
\end{equation}
Two disjoint blocks cannot both have this property.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:blk:through}
Every through quadruple extends over $S$.
\end{lemma}

\begin{proof}
Let $(x,x;y,y)$ be a through quadruple. The length $\abs{C}$ of $S$
is even, so $h_0$ and $h_{\abs{C}}$ both take the values $2$ and $4$.
If $y=\pm x$, let $\lambda_0=y/x$ and $d=x/2$, and let $t^{0}$ be the
function with multiplier $\lambda_0$ on $S$. The sum of its values
has the parity of the number of labels $i\in C$ with
$\rho'_i\ne\lambda_0$, by \eqref{eq:blocksum}, and is even by
\Cref{lem:blk:bits}(b). So $H(S,t^{0})$ has a perfect matching by
\Cref{lem:four}(a), and \Cref{lem:encode} gives the quadruple
$(2d,2d;2\lambda_0d,2\lambda_0d)=(x,x;y,y)$.

Now let $y=\pm 2x$. We use $t'$, which has multiplier $\lambda$. Let
the first and last row vertices of $H(S,t')$ and of $H(S/\cJ,t')$ be
$u_1,u_m$ and $v_1,v_m$, where $m$ stands for the respective length.
If $y=2\lambda x$, let $d=x/2$ and $Q=\set{v_1,v_m}$. If
$y=-2\lambda x$, let $d=-x$ and $Q=\set{u_1,u_m}$. If $H(S,t')-Q$ has
a perfect matching, the quadruple of \Cref{lem:encode} is
\[
  (2d,2d;4\lambda d,4\lambda d)=(x,x;2\lambda x,2\lambda x)
  \quad\text{or}\quad
  (4d,4d;2\lambda d,2\lambda d)=(x,x;-2\lambda x,-2\lambda x),
\]
respectively, which is $(x,x;y,y)$. So suppose that $H(S,t')-Q$ has
no perfect matching. By \eqref{eq:blk:compressed} neither has
$H(S/\cJ,t')-Q$. Since $\abs{Q}=2$ and the sum of the values of $t'$
is even, \Cref{lem:four}(b) gives an obstruction
$(\mathcal W,s_\alpha,s_\beta)$ for $(S/\cJ,t',Q)$. Let
$e_\alpha=\iv{u_1\in Q}$ and $e_\beta=\iv{v_1\in Q}$. In both cases
$e_\alpha+e_\beta=1$.

In each row either both ends belong to $Q$ or none does. So the compressed rows have an odd number of entries, by the remark
after \eqref{eq:alt}. The number $N$ is odd as well, and a block of
$\mathcal W$ with $\ell$ entries reduces the number of entries by
$\ell-1$. So $\mathcal W$ contains an even number of blocks with an
even number of entries. By \ref{O1} and \eqref{eq:blk:cross} it
contains at most one, hence none. Therefore the rank in a row of $S/\cJ$
of an entry outside the blocks of $\mathcal W$, and likewise the least rank
of a block of $\mathcal W$, has the same parity as its position in the
compressed row.

Let $e$ be an entry outside the blocks of $\mathcal W$, of ranks $j$
and $k$. By \eqref{eq:alt}, $s_\alpha(e)\equiv e_\alpha+j-1$ and
$s_\beta(e)\equiv e_\beta+k-1$, with sum congruent to $1+j+k$. By
\ref{O4} the sum is $1+t'(e)$. So $t'(e)\equiv j+k$, and
$\delta(e)=1$ by \eqref{eq:blk:one}. Next let $W$ be a block of
$\mathcal W$ with least ranks $j_0$ and $k_0$. By \ref{O1} and
\eqref{eq:alt}, $0\equiv e_\alpha+j_0-1$ and
$0\equiv e_\beta+k_0-1$, so $j_0+k_0$ is odd. If $\delta$ vanished on
$W$, then \eqref{eq:blk:W} would give $t'(W)=0$, contrary to
\ref{O1}. So every block of $\mathcal W$ contains an entry of
$U_\alpha$, and all entries of $V_\alpha$ and the entry $R$ lie in
blocks of $\mathcal W$. A block that contains an entry of $V_\alpha$
or the entry $R$, and an entry of $U_\alpha$, contains $R$ because
its entries are consecutive in the first row. Hence there is a single
block $W\in\mathcal W$ that contains all entries of $V_\alpha$, the
entry $R$ and the first $g$ entries of $U_\alpha$, for some
$g\ge 1$. The number of its entries is odd, and $V_\alpha$ consists
of an odd number of entries by \Cref{lem:blk:bits}(a). So $g$ is odd.

Let $X$ be the set of labels in the entries of $W$. It is a block of
$S$, hence a common interval of the display. Its size is the sum of
$\abs{V_\alpha}$, which is odd, of $\abs{R}$, which is even, and of
$g$ odd numbers. So $\abs{X}$ is even. By \ref{K5} the set $X$
contains $E$ properly, and it is disjoint from $K$, so
$\abs{X}\le n-3$. Finally $t'(X)=t'(W)=1$, so by \eqref{eq:blocksum}
an odd number of labels $i\in X$ have $\rho'_i\ne\lambda$, and both
ratio classes of $X$ have odd size. This contradicts
\eqref{eq:blk:max}. Hence $H(S,t')-Q$ has a perfect matching.
\end{proof}

With other sets $Q$ the same argument yields two jumps over $S$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:blk:jumps}
The quadruples $(1,2;\lambda,2\lambda)$ and
$(1,2;2\lambda,\lambda)$ extend over $S$.
\end{lemma}

\begin{proof}
With $u_1,u_m,v_1,v_m$ as in the previous proof, let
$Q=\set{u_m,v_m}$ for the first quadruple and $Q=\set{u_m,v_1}$ for
the second. We take $d=3$ and the function $t'$ with multiplier
$\lambda$. In $\Ff$ we have $3\cdot 2=1$ and $3\cdot 4=2$. So if
$H(S,t')-Q$ has a perfect matching, \Cref{lem:encode} gives the
quadruple $(1,2;\lambda,2\lambda)$ in the first case and
$(1,2;2\lambda,\lambda)$ in the second.

Suppose that $H(S,t')-Q$ has no perfect matching. As in the previous
proof, \eqref{eq:blk:compressed} and \Cref{lem:four}(b) give an
obstruction $(\mathcal W,s_\alpha,s_\beta)$ for $(S/\cJ,t',Q)$. Let
$e_\alpha=\iv{u_1\in Q}=0$ and $e_\beta=\iv{v_1\in Q}$. Exactly one
end of each row is in $Q$, so the compressed rows have an even number
of entries by the remark after \eqref{eq:alt}. As $N$ is odd,
$\mathcal W$ contains an odd number of blocks with an even number of
entries. By \ref{O1} and \eqref{eq:blk:cross} there is exactly one
such block, and we denote it by $W$. It contains $R$ and the first
entry of $U_\alpha$. For an entry $e$ outside $W$ let
$g_\alpha(e)$ be $1$ if $e$ follows $W$ in the first row and $0$ if
it precedes $W$, and define $g_\beta(e)$ in the same way in the
second row. An entry that precedes $W$ in the first row lies in
$V_\alpha$, and an entry that follows it lies in $U_\alpha$. So
\begin{equation}\label{eq:blk:galpha}
  \delta(e)=g_\alpha(e)\qquad\text{for every entry }e\notin W .
\end{equation}
We claim that
\begin{equation}\label{eq:blk:gbeta}
  g_\beta(e)=e_\beta\qquad\text{for every entry }e\notin W .
\end{equation}
All blocks of $\mathcal W$ other than $W$ have an odd number of
entries. So an entry $e\notin W$ of ranks $j$ and $k$ that is outside
all blocks has positions of the parities of $j+g_\alpha(e)$ and
$k+g_\beta(e)$ in the compressed rows. By \eqref{eq:alt},
\[
  s_\alpha(e)+s_\beta(e)\equiv
  \bigl(j+g_\alpha(e)-1\bigr)+\bigl(e_\beta+k+g_\beta(e)-1\bigr)
  \pmod 2 .
\]
By \ref{O4} and \eqref{eq:blk:one} the left side is congruent to
$1+t'(e)\equiv j+k+\delta(e)$. With \eqref{eq:blk:galpha} this gives
\eqref{eq:blk:gbeta} for $e$. Now let $W'\ne W$ be a block of
$\mathcal W$, with least ranks $j_0$ and $k_0$. The functions
$g_\alpha$ and $g_\beta$ are constant on $W'$, because $W$ and $W'$
are disjoint blocks; let $g$ and $g'$ be their values. The positions
of $W'$ in the compressed rows have the parities of $j_0+g$ and
$k_0+g'$, and $s_\alpha(W')=s_\beta(W')=0$. So
$0\equiv j_0+g-1$ and $0\equiv e_\beta+k_0+g'-1$, whence
$j_0+k_0\equiv e_\beta+g+g'$. The number $\ell$ of entries of $W'$ is
odd, and $\delta$ has the constant value $g$ on $W'$. So
\eqref{eq:blk:W} and \ref{O1} give
$1=t'(W')\equiv 1+j_0+k_0+g$. Hence $j_0+k_0\equiv g$ and
$g'\equiv e_\beta$, which proves \eqref{eq:blk:gbeta} for the entries
of $W'$.

If $e_\beta=1$, then by \eqref{eq:blk:gbeta} no entry precedes $W$ in
the second row. So $W$ is the first entry of the compressed second
row, and $s_\beta(W)=1$ by \ref{O3}, since $v_1\in Q$. If
$e_\beta=0$, no entry follows $W$ in the second row, and
$s_\beta(W)=1$ by \ref{O3}, since $v_m\in Q$. Both contradict
\ref{O1}.
\end{proof}

By \Cref{lem:blk:through,lem:blk:jumps} it now suffices to find
suitable currents on $T|K$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:blk:close}
If one of the following holds, then $(G,\sigma)$ has a nowhere-zero
$\Ff$-flow.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $T|K$ has a current system with boundary $(x,x;-y,y)$ for some
$x,y\in\Fx$.
\item $(2,1;3\lambda,\lambda)$ or $(2,1;4\lambda,2\lambda)$ extends
over $T|K$.
\end{enumerate}
\end{lemma}

\begin{proof}
In $T^K$ the labels of $K$ occupy the first $\abs{K}$ places of both
rows, and $\rho'=\rho$ on $K$. So $T^K|K=T|K$ and $T^K|C=S$. In (a)
the through quadruple $(x,x;y,y)$ extends over $S$ by
\Cref{lem:blk:through}. Together the two current systems form one on
$T^K$ with boundary $(x,x;-y,y)$, which is closed. In (b) we use
\Cref{lem:blk:jumps}. The boundaries $(2,1;3\lambda,\lambda)$ on
$T|K$ and $(1,2;\lambda,2\lambda)$ on $S$ give a current system on
$T^K$ with boundary $(2,2;3\lambda,2\lambda)$, and
$3\lambda=-2\lambda$. The boundaries $(2,1;4\lambda,2\lambda)$ on
$T|K$ and $(1,2;2\lambda,\lambda)$ on $S$ give the boundary
$(2,2;4\lambda,\lambda)$, and $4\lambda=-\lambda$. Both are closed.
\end{proof}

The next lemma allows us to reverse $\alpha$ in some cases.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:blk:back}
Suppose that some erasable common interval $I$ is a proper subset of
$K$. Then $R=E$, and all labels of $O\setminus I$ have the same ratio
in $T$. Moreover, let $\widetilde T$ be the strip obtained from $T$
by reversing $\alpha$. Then $(R,\widetilde T,\mathcal L,K)$ is a
configuration, with the same value of $\lambda$.
\end{lemma}

\begin{proof}
Let $T_E=(\alpha_E,\beta_E,\rho_E)$ be a strip adapted to $E$. By
\ref{K5} the set $K$ is disjoint from $E$, so $I\subset K\subseteq
O$. The common interval $I$ is contained in the set $O$, whose labels
are consecutive in both rows of $T_E$, so $I$ is a block of $T_E$.
The standard replacement of $I$ is the display described by
$T_E-I$. By \ref{H3} it has exactly one break. The labels of $E$
occupy the first places of both rows of $T_E-I$, and $E$ is not
constant. So there are two consecutive labels of $\beta_E^E$ with
different ratios, and by \Cref{lem:breaks}(a) the edge joining them
is a break. It is the only one. By \Cref{lem:breaks}(a) again, any
two labels that are consecutive in the sequence obtained from
$\beta_E^O$ by deleting $I$ have the same ratio in $T_E$. Hence all
labels of $O\setminus I$ have the same ratio in $T_E$.

If $R\ne E$, then $R\subseteq O$ by \ref{K1}, and $R$ is disjoint
from $K$ and so from $I$. Then $R$ would be constant, but both its
ratio classes have odd size. So $R=E$, and $T$ is adapted to $E$. The
ratios on the common interval $O$ in $T$ and in $T_E$ agree up to a
common sign, as was noted after \Cref{lem:breaks}. So all labels of
$O\setminus I$ have the same ratio in $T$.

Every part $L\ne K$ is contained in $O\setminus I$, so it is
constant. If $\abs{L}$ were even, then $t(L)=0$ by the remark after
\eqref{eq:blocksum}, contrary to \ref{K2}. So all parts other than
$K$ are constant and have odd size. By \Cref{lem:blk:reverse} the
strip $\widetilde T$ is adapted to $R$, $\mathcal L$ is a regular
partition of it, the function $t$ is unchanged and the positions of
$K$ are even. This gives \ref{K1}, \ref{K2} and \ref{K3}. Condition
\ref{K4} holds because it holds for all parts other than $K$. The
labels that follow $K$ in the first row of $\widetilde T$ are those
of $U_\alpha$. They belong to $O$, and $U_\alpha$ is not empty by
\Cref{lem:blk:bits}(a). So $E$ is a proper subset of
$R\cup U_\alpha$, which is \ref{K5}. The second row and hence
$\lambda$ are unchanged.
\end{proof}

\begin{proof}[Proof of \Cref{lem:config}]
We erase $C$. The strip $T^K-C=T|K$ describes a display $\Delta$ of
length $\abs{K}$, an odd number with $3\le\abs{K}<n$, with a
signature in cut form; its first rim is positive and its second rim
is negative. So the number of breaks of $\Delta$ is odd.

\emph{Case 1: $\Delta$ has at least three breaks and is not
exceptional.} By \ref{H2} and \Cref{prop:pn} it has a nowhere-zero
$\Ff$-flow, and by \Cref{lem:currents} the strip $T|K$ has a closed
current system. Its boundary has the form $(x,x;-y,y)$, and
\Cref{lem:blk:close}(a) applies.

\emph{Case 2: $\Delta$ has exactly one break.} Since $K$ is not
constant, the ratio changes at least once along $\beta^K$, and by
\Cref{lem:breaks}(a) every change gives a break of $\Delta$. So it
changes exactly once. Let $K_\lambda=\set{i\in K:\rho_i=\lambda}$. If
$r_\beta(K)$ is even, then $\lambda=1$ and
$\abs{K_\lambda}=\abs{K_+}$ is even by \Cref{lem:blk:bits}(b). If
$r_\beta(K)$ is odd, then $\lambda=-1$, and
$\abs{K_\lambda}=\abs{K}-\abs{K_+}$ is a difference of two odd
numbers, hence even. As the ratio changes exactly once along
$\beta^K$, the set $K_\lambda$ is not empty, it is a proper subset of
$K$, and it occupies the first or the last $\abs{K_\lambda}$ places of
$\beta^K$. We show the following.
\begin{equation}\label{eq:blk:alternative}
\begin{minipage}{.82\linewidth}
Either $(G,\sigma)$ has a nowhere-zero $\Ff$-flow, or $K_\lambda$ is a
common interval whose least rank in the row $\alpha^K$ is even, and
$K_\lambda$ is erasable.
\end{minipage}
\end{equation}
Let $T_0=(\alpha^K,\beta^K,\lambda\rho)$, where the labels of
$K_\lambda$ have ratio $1$ and the other labels ratio $-1$. By
\Cref{lem:symmetry}(c), used if $\lambda=-1$, a quadruple
$(x,x';y,y')$ extends over $T_0$ if and only if
$(x,x';\lambda y,\lambda y')$ extends over $T|K$.

Suppose first that $K_\lambda$ occupies the first places of
$\beta^K$. We apply \Cref{lem:split} to $T_0$ with
$\pi=\abs{K_\lambda}$. If $(2,1;3,1)$ extends over $T_0$, then
$(2,1;3\lambda,\lambda)$ extends over $T|K$, and
\Cref{lem:blk:close}(b) gives a flow. Suppose secondly that
$K_\lambda$ occupies the last places of $\beta^K$. We apply
\Cref{lem:split} to the strip obtained from $T_0$ by reversing the
second row. If $(2,1;3,1)$ extends over it, then by
\Cref{lem:symmetry}(b) the quadruple $(2,1;-1,-3)=(2,1;4,2)$ extends
over $T_0$. So $(2,1;4\lambda,2\lambda)$ extends over $T|K$, and
\Cref{lem:blk:close}(b) gives a flow.

If \Cref{lem:split} does not give the quadruple, there is a block
$I\subseteq K_\lambda$ of $T|K$ of even size at least $2$ whose least
rank in $\alpha^K$ is even. It is a common interval of the display
and a proper subset of $K$, so it is nontrivial. It is constant and
its ratio classes have sizes $\abs{I}$ and $0$. So it is erasable. By
\Cref{lem:blk:back} the labels of $O\setminus I$ have the same ratio
in $T$. Since $K\setminus K_\lambda$ is a non-empty subset of
$O\setminus I$ with ratio $-\lambda$, no label of $K_\lambda$ lies in
$O\setminus I$. So $I=K_\lambda$, and \eqref{eq:blk:alternative} is
proved.

Suppose that $(G,\sigma)$ has no nowhere-zero $\Ff$-flow. By
\eqref{eq:blk:alternative} the least rank $r$ of $K_\lambda$ in
$\alpha^K$ is even, and $K_\lambda$ is erasable. By
\Cref{lem:blk:back} we obtain a configuration with the same $K$, the
same $\lambda$ and the same second row when we reverse $\alpha$. The
ratios on $K$ and the set $K_\lambda$ do not change, and by
\Cref{lem:breaks}(a) the display $\Delta$ again has exactly one
break. So \eqref{eq:blk:alternative} holds for the new configuration,
and the least rank of $K_\lambda$ in the reverse of $\alpha^K$ is even
too. But this rank is $\abs{K}+1-(r+\abs{K_\lambda}-1)\equiv r+1$,
since $\abs{K}$ is odd and $\abs{K_\lambda}$ is even. This
contradiction finishes Case 2.

\emph{Case 3: $\Delta$ is exceptional.} Then $\abs{K}=5$, all five
edges of the second rim of $\Delta$ are breaks, and no two labels of
$K$ are adjacent on both rims of $\Delta$. Name the labels so that
$\alpha^K=(0,1,2,3,4)$, with labels in $\ZZ/5$. Consecutive labels of
$\beta^K$ are not adjacent on the first rim, so they differ by $2$ or
by $-2$. Since the five labels are distinct, all these differences
are equal. If they equal $-2$, we reverse $\beta$. By
\Cref{lem:blk:reverse} this gives a strip adapted to $R$ with the
same function $t$, the regular partition $\mathcal L$, even positions
of $K$ and a number $r_\beta(K)$ of the same parity. The first row
and the ratios on $P$ do not change. So \ref{K1}--\ref{K5} hold for
the new strip, with the same $\lambda$, and we may assume that the
differences equal $2$. Let $j$ be the last label of $\beta^K$. Then
\begin{equation}\label{eq:blk:pent}
  \alpha^K=(0,1,2,3,4),\qquad \beta^K=(j+2,j+4,j+1,j+3,j) .
\end{equation}
By \Cref{lem:breaks}(a), consecutive labels of $\beta^K$ have
different ratios. So the labels $j+2$, $j+1$, $j$ have one ratio and
the labels $j+4$, $j+3$ have the other. If $\lambda=1$, then
$\abs{K_+}\equiv r_\beta(K)$ is even, so $\abs{K_+}=2$ and
$\rho_j=-1$. If $\lambda=-1$, then $\abs{K_+}$ is odd, so
$\abs{K_+}=3$ and $\rho_j=1$. In both cases
\begin{equation}\label{eq:blk:pentratio}
  \rho_j=\rho_{j+1}=\rho_{j+2}=-\lambda,\qquad
  \rho_{j+3}=\rho_{j+4}=\lambda .
\end{equation}

Suppose that $j\ne 0$. We cut the rims so that $C$ comes first. In
$T^K$ we move $\alpha^K$ to the end of the first row by \ref{M1} and
$\beta^K$ to the end of the second row by \ref{M3}, which multiplies
the ratios on $K$ by $-1$, and if $\lambda=-1$ we multiply all ratios
by $-1$. The result is the cut strip $T''=(\alpha'',\beta'',\rho'')$
with
\begin{gather*}
  \alpha''=(V_\alpha,\alpha^R,U_\alpha,0,1,2,3,4),\\
  \beta''=(V_\beta,\beta^R,U_\beta,j+2,j+4,j+1,j+3,j),\\
  \rho''_i=\lambda\rho'_i\ \ (i\in C),\qquad
  \rho''_i=-\lambda\rho_i\ \ (i\in K) .
\end{gather*}
By \eqref{eq:blk:pentratio}, $\rho''_j=\rho''_{j+1}=\rho''_{j+2}=1$
and $\rho''_{j+3}=\rho''_{j+4}=-1$. So $T''$ has the form of
\Cref{lem:pentagon}(b), with $C$ as the set $I$. The
first quadruple of \Cref{lem:blk:jumps} is $(1,2;\lambda,2\lambda)$.
The strip $T''|C$ arises from $S$ by multiplying the ratios by
$\lambda$, so by \Cref{lem:symmetry}(c) the quadruple $(1,2;1,2)$
extends over it. Since $j\ne 0$, this is the quadruple $q^{+}_j$. By
\Cref{lem:pentagon}(b) the strip $T''$ has a closed current system,
and $(G,\sigma)$ has a nowhere-zero $\Ff$-flow.

Finally let $j=0$, so $\beta^K=(2,4,1,3,0)$. The set
$I=\set{1,2,3,4}$ is a block of $T|K$ with the rows $(1,2,3,4)$ and
$(2,4,1,3)$. The sets of two consecutive labels of the second row are
$\set{2,4}$, $\set{1,4}$, $\set{1,3}$ and those of three are
$\set{1,2,4}$, $\set{1,3,4}$. None of them consists of consecutive
labels of the first row. So $T|I$ is primitive. By
\eqref{eq:blk:pentratio} the labels $1,2$ have the ratio $-\lambda$
and the labels $3,4$ the ratio $\lambda$. So $I$ is an erasable
common interval and a proper subset of $K$, and by
\Cref{lem:blk:back} we may reverse $\alpha$. Then we also reverse
$\beta$, which again leads to a configuration, as we saw above, with
the same parity of $r_\beta(K)$. Now the rows of $K$ are
$(4,3,2,1,0)$ and $(0,3,1,4,2)$. We rename every label $i$ of $K$ as
$4-i$ and obtain
\[
  \alpha^K=(0,1,2,3,4),\qquad \beta^K=(4,1,3,0,2) .
\]
This is \eqref{eq:blk:pent} with $j=2$. The ratios on $K$ and the
value of $\lambda$ have not changed, and \eqref{eq:blk:pentratio}
holds for $j=2$ by the same argument as before. So the case $j\ne 0$
applies.
\end{proof}

\subsection{Finding a configuration}

\begin{proof}[Proof of \Cref{prop:blocks}]
Suppose that $(G,\sigma)$ has no nowhere-zero $\Ff$-flow. We shall
find a configuration, which contradicts \Cref{lem:config}. Let
$T=(\alpha,\beta,\rho)$ be adapted to $E$. By \Cref{lem:blk:test},
applied to $R=E$ and the partition of $O$ into single labels, $T$ has
a first partition $\mathcal L$. Let $N=\abs{\mathcal L}$, an odd
number.

\emph{Case 1: some odd part that is not constant is preceded in
$\alpha$ by no even part or followed in $\alpha$ by no even part.} By
\Cref{lem:blk:reverse} we may reverse $\alpha$: the partition
$\mathcal L$ remains a first partition, because $t$ and the parities
of the positions do not change. So we may assume that some odd part
that is not constant is preceded by no even part. Let $K$ be the first
odd part in $\alpha$ that is not constant. It is the part just
mentioned or precedes it, so no even part precedes $K$, and all parts
preceding $K$ are constant of odd size. We claim that $(E,T,\mathcal
L,K)$ is a configuration. Condition \ref{K1} holds with $R=E$,
\ref{K4} has just been shown, and \ref{K2} holds because a part of the
first partition $\mathcal L$ is a single label or has $t(L)=1$. The
part $K$ has at least two labels, since it is not constant, so its
positions are even. This is \ref{K3}. As $N$ is odd and $c_\alpha(K)$
is even, some part follows $K$ in $\alpha$, and \ref{K5} holds because
$R=E$.

\emph{Case 2: there is no such part.} We first show that there are at
least two even parts. Their number is even by
\Cref{lem:blk:first}(a). Suppose that it is $0$. By the assumption of
this case all parts are constant, and they have odd size. Let $L$ be
a part. All parts before $L$ in either row have odd size, so
$r_\alpha(L)\equiv c_\alpha(L)$ and $r_\beta(L)\equiv c_\beta(L)$.
From \eqref{eq:blk:sum} and \eqref{eq:blk:part} we obtain
\[
  c_\alpha(L)+c_\beta(L)+\abs{L_-}\equiv t(L)
  \equiv 1+c_\alpha(L)+c_\beta(L)\pmod 2 .
\]
So $\abs{L_-}$ is odd, and the constant part $L$ has ratio $-1$. This
holds for all parts. Hence $O$ is constant, contrary to
\Cref{lem:noconstant}, because $O$ is a nontrivial common interval of
odd size.

Let $F$ and $Z$ be the last two even parts in $\alpha$, with $F$
before $Z$. Both have at least two labels, so their positions
$c_\alpha(F)$, $c_\beta(F)$, $c_\alpha(Z)$, $c_\beta(Z)$ are even. By
\Cref{lem:blk:first}(a) the set $F$ is doubly odd, and the number of
even parts before $F$ in $\alpha$ is even. As $c_\alpha(F)-1$ is odd,
the number of odd parts before $F$ is odd. So $r_\alpha(F)-1$, the
number of labels before $F$, is odd, and
\begin{equation}\label{eq:blk:Feven}
  r_\alpha(F)\equiv 0\pmod 2 .
\end{equation}
We also need that
\begin{equation}\label{eq:blk:afterF}
\begin{minipage}{.82\linewidth}
every part other than $Z$ that follows $F$ in $\alpha$ is constant
and has odd size.
\end{minipage}
\end{equation}
Such a part $L$ has odd size by the choice of $F$ and $Z$. If it is
not constant, it has at least two labels. If it follows $Z$, it is
followed by no even part, which this case excludes. If it stands
between $F$ and $Z$, the number of even parts preceding it is one
more than the even number of those before $F$, contrary to
\Cref{lem:blk:first}(b).

\smallskip\noindent\emph{The strip at $F$.}
Write $\alpha^O=(U_\alpha,\alpha^F,V_\alpha)$ and
$\beta^O=(U_\beta,\beta^F,V_\beta)$, let $\mu=-(-1)^{r_\beta(F)}$, and
let $T^F=(\widehat\alpha,\widehat\beta,\rho')$ be the strip of
\Cref{lem:blk:cut} for $R=E$ and $J=F$. So
\[
  \widehat\alpha=(\alpha^F,V_\alpha,\alpha^E,U_\alpha),\qquad
  \widehat\beta=(\beta^F,V_\beta,\beta^E,U_\beta) .
\]
Let $\widehat\rho=\mu\rho'$ and $\widehat
T=(\widehat\alpha,\widehat\beta,\widehat\rho)$. This is a cut strip by
\ref{M4}. By \eqref{eq:blk:count} the number of labels $i\in
V\setminus F$ with $\rho'_i=1$ has the parity of
$\abs{F_+}+r_\beta(F)\equiv 1+r_\beta(F)$. If $r_\beta(F)$ is odd,
then $\mu=1$ and this number is even. If $r_\beta(F)$ is even, then
$\mu=-1$, the number is odd, and since $\abs{V\setminus F}$ is odd, an
even number of labels $i\in V\setminus F$ have $\rho'_i=-1$. So in
both cases an even number of labels of $V\setminus F$ have
$\widehat\rho_i=1$, and $\widehat T$ is adapted to $F$.

Let $\widehat t$ be the function with multiplier $1$ on
$\widehat T|(V\setminus F)$. Since $\widehat\rho_i\ne 1$ if and only if
$\rho'_i\ne\mu$, it is also the function with multiplier $\mu$ on
$T^F|(V\setminus F)$. In \eqref{eq:blk:toggle} we have $J=F$,
$\lambda=\mu$, $r_\alpha(F)\equiv 0$ and
$\iv{\mu=-1}\equiv r_\beta(F)+1$. For $i\in O\setminus F$ we have
$\iv{i\in U_\alpha}+1\equiv\iv{i\in V_\alpha}$, so
\begin{equation}\label{eq:blk:toggleF}
  \widehat t_i\equiv t_i+\iv{i\in V_\alpha}\pmod 2
  \qquad(i\in O\setminus F) .
\end{equation}

Let $\mathcal E=(\mathcal L\setminus\set{F})\cup\set{E}$. By
\Cref{lem:blk:cut}(c) this is a partition of $\widehat T$, with $N$
parts. We call its elements the entries, and we write $j(e)$ and
$k(e)$ for the positions of the entry $e$ in the two rows of $\widehat
T|(V\setminus F)$. Let $\delta(e)=1$ if $e\subseteq V_\alpha$ and
$e\ne Z$, and let $\delta(e)=0$ for $Z$, for $E$ and for the entries
in $U_\alpha$. We claim that
\begin{equation}\label{eq:blk:second}
  \widehat t(e)\equiv 1+j(e)+k(e)+\delta(e)\pmod 2
  \qquad\text{for every entry }e .
\end{equation}
By \Cref{lem:blk:cut}(c) the numbers $j(E)$ and $k(E)$ are even, and
for all other entries $j(e)\equiv c_\alpha(e)$ and
$k(e)\equiv c_\beta(e)$. The interval $E$ has even size and two ratio
classes of odd size, so $\widehat t(E)=1$ by \eqref{eq:blocksum}, and
\eqref{eq:blk:second} holds for $E$. For an entry $e\ne E$,
\eqref{eq:blk:toggleF} gives
$\widehat t(e)\equiv t(e)+\abs{e}\,\iv{e\subseteq V_\alpha}$. If
$e\subseteq U_\alpha$ or $e=Z$, this is $t(e)$, since $\abs{Z}$ is
even. If $e\subseteq V_\alpha$ and $e\ne Z$, then $\abs{e}$ is odd by
\eqref{eq:blk:afterF}, and $\widehat t(e)\equiv t(e)+1$. So
$\widehat t(e)\equiv t(e)+\delta(e)$ in all cases, and
\eqref{eq:blk:second} follows from \eqref{eq:blk:part}.

The first row of $\widehat T|(V\setminus F)$ is
$(V_\alpha,\alpha^E,U_\alpha)$. In this row the entries before $Z$
number $c_\alpha(Z)-c_\alpha(F)-1$ and those between $Z$ and $E$
number $N-c_\alpha(Z)$. Both numbers are odd. So along the first row
the values of $\delta$ form a non-empty run of ones, a zero at $Z$,
another non-empty run of ones, and zeros from $E$ onwards; see the
lower part of Figure~\hyperlink{gp:fig:rot}{1}.

\smallskip\noindent\emph{The test at $F$.}
Every entry with at least two labels has property \ref{C1} or \ref{C2}
with respect to $\widehat T|(V\setminus F)$ and $\widehat t$. Indeed
$\widehat t(E)=1$, and $\widehat t(e)=t(e)=1$ if $e=Z$ or if
$e\subseteq U_\alpha$ has at least two labels. An entry $e\subseteq
V_\alpha$ other than $Z$ has odd size and is constant in $T$ by
\eqref{eq:blk:afterF}. It is contained in $U_\beta$ or in $V_\beta$,
so its labels also have equal ratios $\widehat\rho$. By the remark
after \Cref{lem:compress} it has property \ref{C1} or \ref{C2}. Hence
\Cref{lem:blk:test} applies to $F$, $\widehat T$ and $\mathcal E$.
Since $(G,\sigma)$ has no nowhere-zero $\Ff$-flow, it gives a regular
partition $\widehat{\mathcal L}$ of $\widehat T$ whose parts are
entries or unions of at least two entries. We call the latter
\emph{compound} parts. A compound part $W$ has $\widehat t(W)=1$ and
even positions in $\widehat{\mathcal L}$, and its entries have
consecutive positions in both rows.

Let $W$ be a compound part with an even number $\ell$ of entries,
with least positions $j_0$ and $k_0$ in the partition $\mathcal E$.
The positions $j(e)$ and $k(e)$ of its entries have the sum
$\ell(j_0+k_0)+\ell(\ell-1)$, which is even. So \eqref{eq:blk:second}
gives $1=\widehat t(W)\equiv\sum_{e\in W}\delta(e)$. If $W$ contained
neither $Z$ nor $E$, its entries would all precede $E$ in the first
row, with $\delta=1$, or all follow $E$, with $\delta=0$, and the sum
would be even. So $W$ contains $Z$ or $E$, and there are at most two
compound parts with an even number of entries. The numbers $N$ and
$\abs{\widehat{\mathcal L}}$ are odd, and a compound part with $\ell$
entries contributes $\ell-1$ to their difference. So the number of
compound parts with an even number of entries is even.

Suppose that it is $0$. Then the position of an entry that is itself a
part of $\widehat{\mathcal L}$ has the same parity in
$\widehat{\mathcal L}$ as in $\mathcal E$, in both rows. Let $e$ be
the first entry of the first row. The part of $\widehat{\mathcal L}$
that contains it has the position $1$, an odd number, so it is not
compound, and $e$ is a part of $\widehat{\mathcal L}$. By
\eqref{eq:blk:part} for $\widehat{\mathcal L}$ we have $\widehat
t(e)\equiv 1+j(e)+k(e)$, and \eqref{eq:blk:second} gives
$\delta(e)=0$. But $e$ belongs to the first run of ones. This
contradiction shows that there are exactly two compound parts with an
even number of entries. One of them contains $Z$ and does not contain
$E$; let $K$ be this part, as a set of labels. The other one contains
$E$.

\smallskip\noindent\emph{The configuration at $F$.}
We claim that $(F,\widehat T,\widehat{\mathcal L},K)$ is a
configuration. The set $F$ is doubly odd and contained in $O$, the
strip $\widehat T$ is adapted to $F$, and $\widehat{\mathcal L}$ is a
regular partition of it. This includes \ref{K1}.

For \ref{K2}, compound parts have $\widehat t=1$. A part that is an
entry is constant of odd size or satisfies $\widehat t=1$: this holds
for $E$, for $Z$, and for the entries in $V_\alpha$ by
\eqref{eq:blk:afterF}, and an entry in $U_\alpha$ is a single label or
has $\widehat t(e)=t(e)=1$.

For \ref{K3}, recall that the first row is
$(V_\alpha,\alpha^E,U_\alpha)$. The entries of $K$ are consecutive in
it and include $Z$ but not $E$, so $K\subseteq V_\alpha$. Besides
$Z$, whose size is even, $K$ contains an odd number of entries, and
these have odd size by \eqref{eq:blk:afterF}. So $\abs{K}$ is odd.
The set $K$ is not constant, since its subset $Z$ is doubly odd by
\Cref{lem:blk:first}(a). Its positions are even because it is
compound.

For \ref{K4}, let $L$ be a part of $\widehat{\mathcal L}$ that
precedes $K$ in the first row. All its entries precede $Z$, so they
lie in $V_\alpha$, and by \eqref{eq:blk:afterF} they are constant and
have odd size. If $L$ is an entry, we are done. Otherwise $L$ is
compound and contains neither $Z$ nor $E$, so the number of its
entries is odd, and $\abs{L}$ is odd. It remains to show that $L$ is
constant. Let $e$ be an entry in $L$, and let $f_\alpha(e)$ and
$f_\beta(e)$ be the numbers of even parts of $\mathcal L$ that precede
$e$ in $\alpha$ and in $\beta$. Each preceding part of odd size
contributes an odd number to the rank and $1$ to the position, and
each preceding part of even size contributes an even number to the
rank and $1$ to the position. So $r_\alpha(e)\equiv
c_\alpha(e)+f_\alpha(e)$ and $r_\beta(e)\equiv c_\beta(e)+f_\beta(e)$.
By \eqref{eq:blk:sum} and \eqref{eq:blk:part},
\[
  c_\alpha(e)+f_\alpha(e)+c_\beta(e)+f_\beta(e)+\abs{e_-}
  \equiv t(e)\equiv 1+c_\alpha(e)+c_\beta(e)\pmod 2 .
\]
Hence $\abs{e_-}\equiv 1+f_\alpha(e)+f_\beta(e)$, and all labels of
$e$ have the ratio
\begin{equation}\label{eq:blk:sign}
  \rho_i=-(-1)^{f_\alpha(e)+f_\beta(e)}\qquad(i\in e) .
\end{equation}
The entries of $L$ are consecutive in the sequence $V_\alpha$, and
none of them is an even part, so $f_\alpha$ has the same value at all
of them. In the second row $(V_\beta,\beta^E,U_\beta)$ they are
consecutive as well, and $E$ is not among them. So they all lie in
$V_\beta$ or all lie in $U_\beta$, where they are consecutive in
$\beta$, and since none of them is an even part, $f_\beta$ has the
same value at all of them. By \eqref{eq:blk:sign} all labels of $L$
have the same ratio $\rho$. By the definition of $\rho'$ we have
$\widehat\rho=\mu\rho$ on $V_\beta$ and $\widehat\rho=-\mu\rho$ on
$U_\beta$. So $L$ is constant in $\widehat T$ as well.

For \ref{K5}, the entry $E$ follows $Z$ in the first row and is not
in $K$, so all labels of $E$ follow $K$. The union of $F$ and the set
of labels that follow $K$ contains $E$ and the non-empty set $F$,
which is disjoint from $E$. So it contains $E$ properly.

Thus there is a configuration in Case 2 as well. By \Cref{lem:config}
the signed graph $(G,\sigma)$ has a nowhere-zero $\Ff$-flow, contrary
to our assumption.
\end{proof}
\section{Matching tests for the remaining displays}\label{sec:tests}

Let $G$ have a display of odd length $n=2k+1\ge 5$, and let $\sigma$
be a signature of $G$ for which \ref{H1}, \ref{H2} and \ref{H3} hold.
By \Cref{prop:blocks} the signed graph $(G,\sigma)$ has a nowhere-zero
$\Ff$-flow if some nontrivial common interval of even size has both
ratio classes of odd size. We therefore add the following hypothesis.
\begin{enumerate}[label=\textup{(H\arabic*)},start=4,leftmargin=3.2em]
\item\label{H4} No nontrivial common interval of even size has both
ratio classes of odd size.
\end{enumerate}
From here until the proof of \Cref{prop:pn} at the end of
\Cref{sec:moving}, the hypotheses \ref{H1}, \ref{H3} and \ref{H4} are
in force, and \ref{H2} is not used. In this section we attach to the
display a number of graphs, called test graphs. A perfect matching in
one of them gives a nowhere-zero $\Ff$-flow, and the absence of a
perfect matching has consequences for the two cyclic orders, which
are collected in \Cref{lem:failed,lem:runs}.

\subsection{Primitive common intervals}

We first record a general fact on common intervals, and what \ref{H3}
and \ref{H4} imply for the primitive ones.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:tst:primitive}
The common intervals of the display have the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every nontrivial common interval contains a primitive
nontrivial common interval.
\item Assume \ref{H1}, \ref{H3} and \ref{H4}. Then every primitive
nontrivial common interval $I$ is replaceable or erasable. The display
given by its standard replacement has exactly one break, and at most
one break of $(G,\sigma)$ lies outside the footprint of $I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $J$ be a nontrivial common interval, and let $I$ be a common
interval that is contained in $J$, has at least two labels, and has
as few labels as possible under these conditions. Since
$\abs{I}\le\abs{J}\le n-2$, it is nontrivial. Choose the rows so that
$I$ is a block of the strip $T=(\alpha,\beta,\rho)$. A block $J'$ of
$T|I$ with $2\le\abs{J'}<\abs{I}$ would occupy consecutive ranks in
$\alpha$ and in $\beta$, so it would be a common interval, contrary
to the choice of $I$. Hence $I$ is primitive.

(b) If $\abs{I}$ is odd, then $I$ is replaceable because it is
primitive. If $\abs{I}$ is even, the two ratio classes of $I$ have
sizes of the same parity. By \ref{H4} both are even, and $I$ is
erasable. By \ref{H3} the display given by the standard replacement
has exactly one break. By \Cref{lem:standard}(b) every break of
$(G,\sigma)$ outside the footprint of $I$ is a break of this display,
so there is at most one.
\end{proof}

For $D\ge 5$ these restrictions exclude nontrivial common intervals
altogether.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:nointerval}
Assume \ref{H1}, \ref{H3} and \ref{H4}. If $D\ge 5$, the display has
no nontrivial common interval. In particular no two labels are both
$A$-adjacent and $B$-adjacent.
\end{lemma}

\begin{proof}
Suppose that $J$ is a nontrivial common interval. Its complement is
one as well. By \Cref{lem:tst:primitive}(a) there are primitive
nontrivial common intervals $I\subseteq J$ and
$I'\subseteq V\setminus J$. By \Cref{lem:tst:primitive}(b) the
footprint of each of them contains at least $D-1$ of the $D$ breaks.
Hence at least $2(D-1)-D=D-2\ge 3$ breaks lie in both footprints. An
edge of $C_B$ in both footprints has an end $b_i$ with $i\in I$ and
an end $b_{i'}$ with $i'\in I'$. As $I$ and $I'$ are disjoint, these
are its two ends, and the edge has exactly one end among the vertices
$b_i$, $i\in I$. Since $I$ is a $B$-arc, only two edges of $C_B$ have
this property. This is a contradiction.

Two labels that are $A$-adjacent and $B$-adjacent form a common
interval of size $2\le n-2$, which is nontrivial.
\end{proof}

\subsection{The all-negative form}

Since $C_A$ is positive and $C_B$ is negative and of odd length, we
can switch so that all edges of $C_A$ are positive and all edges of
$C_B$ are negative. We say that the signature is then in
\emph{all-negative form}. Write the sign of the spoke $s_i$ as
$(-1)^{R_i}$ with $R_i\in\set{0,1}$, and call $R_i$ the \emph{bit} of
the label $i$. A switching that preserves the signs of all rim edges
is constant on each rim, so the all-negative form is unique up to
switching at all vertices of one rim, which replaces every $R_i$ by
$1-R_i$. As $n$ is odd, this changes the parity of $\sum_iR_i$. We
fix the all-negative form with
\begin{equation}\label{eq:normalise}
  \sum_{i\in V}R_i\equiv k\pmod 2,\qquad n=2k+1 .
\end{equation}

Fix a direction on each rim. Let $\prv_A(i)$ be the label for which
$a_{\prv_A(i)}$ precedes $a_i$ on $C_A$, and define $\prv_B(i)$ in
the same way.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:tst:balance}
Let $\sigma$ be in all-negative form. Then $(G,\sigma)$ has a
nowhere-zero $\Ff$-flow if and only if there are elements
$\varphi_i,\psi_i\in\Fx$, $i\in V$, with
\begin{equation}\label{eq:balance}
  \psi_i+\psi_{\prv_B(i)}
  =(-1)^{1+R_i}\bigl(\varphi_i-\varphi_{\prv_A(i)}\bigr)\ne 0
  \qquad\text{for every }i\in V .
\end{equation}
Here $\varphi_i$ is the contribution at $a_i$ of the edge of
$C_A$ from $a_i$ to the next vertex, and $\psi_i$ is the
contribution of the edge of $C_B$ from $b_i$ to the next vertex, at
both of its ends.
\end{lemma}

\begin{proof}
Let $z$ be a nowhere-zero $\Ff$-flow, and let $\varphi_i$ and
$\psi_i$ be the contributions of the two edges at $a_i$ and at $b_i$,
respectively. By \ref{F1} a negative edge has the same contribution
at both ends, and the contributions of a positive edge are opposite.
So the two rim edges at $a_i$ contribute $\varphi_i$ and
$-\varphi_{\prv_A(i)}$ there. By \ref{F2} the spoke $s_i$ contributes
$-(\varphi_i-\varphi_{\prv_A(i)})$ at $a_i$, and by \ref{F1} it
contributes $(-1)^{R_i}(\varphi_i-\varphi_{\prv_A(i)})$ at $b_i$. The
two rim edges at $b_i$ contribute $\psi_i$ and $\psi_{\prv_B(i)}$.
Condition \ref{F2} at $b_i$ is therefore the equation in
\eqref{eq:balance}, and its right side is non-zero because the
contributions of $s_i$ are. Conversely, elements of $\Fx$ with
\eqref{eq:balance} define contributions of all edges by the same
formulas, and these form a nowhere-zero $\Ff$-flow.
\end{proof}

The directions of the rims were arbitrary, so
\Cref{lem:tst:balance} holds for each choice of the directions. The
left side of \eqref{eq:balance} is the sum of the contributions of the
two edges of $C_B$ at $b_i$. It does not refer to the direction of
$C_B$, and we shall specify the elements $\psi_i$ as values on the
edges of $C_B$.

Let $H$ be the signed multigraph with vertex set $V$ that has an edge
joining $i$ and $j$ for every pair of $A$-adjacent labels, called an
\emph{$A$-edge}, and an edge joining $i$ and $j$ for every pair of
$B$-adjacent labels, called a \emph{$B$-edge}. If $i$ and $j$ are both
$A$-adjacent and $B$-adjacent, $H$ has two parallel edges joining
them. Thus every vertex of $H$ has degree $4$, and $H$ is simple if
$D\ge 5$, by \Cref{lem:nointerval}. All $A$-edges are positive in
$H$, and a $B$-edge $ij$ is negative if and only if $R_i=R_j$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:tst:H}
A $B$-edge $ij$ of $H$ is negative if and only if the edge $b_ib_j$ of
$C_B$ is a break. In particular $H$ has exactly $D$ negative edges.
\end{lemma}

\begin{proof}
Start from the all-negative form and switch at the vertices $b_i$ with
$R_i=1$. All spokes become positive, the edges of $C_A$ stay
positive, and $b_ib_j$ gets the sign $-(-1)^{R_i+R_j}$. This is the
reduced form, and in it $b_ib_j$ is negative if and only if
$R_i=R_j$.
\end{proof}

We shall also call a $B$-edge of $H$ a break if it is negative. Two
$B$-adjacent labels have different bits if and only if the $B$-edge
joining them is not a break.

\subsection{Restrictions when \texorpdfstring{$D=3$}{D is three}}
\label{sec:tst:three}

Suppose that $D=3$. Removing the three breaks from $C_B$ leaves three
paths, some of which may have a single vertex. The set of labels of
such a path is a \emph{positive run}. By \Cref{lem:tst:H} the bits
alternate along a positive run. Let $d_1$ and $d_0$ be the numbers of
breaks that join two labels of bit $1$ and two labels of bit $0$,
respectively, so that $d_1+d_0=3$. The sum of $R_i+R_j-1$ over all
$B$-edges $ij$ is $2\sum_iR_i-n$, and a term of this sum is $1$, $-1$
or $0$ according as the bits $R_i,R_j$ are both $1$, both $0$, or
different. By \eqref{eq:normalise},
\begin{equation}\label{eq:tst:d}
  d_1-d_0=2\sum_{i\in V}R_i-n\equiv 2k-(2k+1)=-1\pmod 4 .
\end{equation}
Since $d_1-d_0=2d_1-3$, the number $d_1$ is odd. So
$(d_1,d_0)=(1,2)$ or $(d_1,d_0)=(3,0)$. In particular there are
$B$-adjacent labels $r,s$ with $R_r=R_s=1$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:three}
Assume \ref{H1}, \ref{H3} and \ref{H4}, and let $D=3$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If a nontrivial common interval $I$ is contained in a positive
run $P$, then $I=P$ and $\abs{I}$ is even.
\item If $r$ and $s$ are $B$-adjacent labels with $R_r=R_s=1$, then
every common interval with at least two labels contains $r$ or $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose the rows $\alpha$ and $\beta$ so that $I$ is an initial
segment of both, and let $\rho$ be the ratios of a signature in cut
form that is switching equivalent to $\sigma$.
Since $I\subseteq P$, no edge of $C_B$ joining two labels of $I$ is a
break. By \Cref{lem:breaks}(a) consecutive labels of $I$ in $\beta$
have equal ratios, so $I$ is constant. By \Cref{lem:noconstant} the
size of $I$ is even. Hence the ratio classes of $I$ have the even
sizes $\abs{I}$ and $0$, and $I$ is erasable. By \ref{H3} its standard
replacement gives a display with exactly one break, so by
\Cref{lem:standard}(b) at most one of the three breaks lies outside
the footprint of $I$. The footprint consists of the edges joining two
labels of $I$, none of which is a break, and of the two edges of
$C_B$ leaving the path on $I$. So both of these edges are breaks, and
$I$ is the whole positive run $P$.

(b) Suppose that some common interval with at least two labels
contains neither $r$ nor $s$. It has at most $n-2$ labels, so it is
nontrivial, and by \Cref{lem:tst:primitive}(a) it contains a primitive
nontrivial common interval $I$, for which $r,s\notin I$. The edge
$e=b_rb_s$ is a break, because $R_r=R_s$, and it lies outside the
footprint of $I$. By \Cref{lem:tst:primitive}(b) all other breaks lie
in the footprint of $I$, and the display given by the standard
replacement of $I$ has exactly one break.

Let $\beta$ be the order of the labels along $C_B$ with closing
edge $e$, say $\beta_1=s$ and $\beta_n=r$, and choose $\alpha$ so that
$I$ is an initial segment of $\alpha$. Since $r,s\notin I$, the
interval $I$ is a block of the strip $T=(\alpha,\beta,\rho)$, where
$\rho$ belongs to a signature $\sigma'$ in cut form that is switching
equivalent to $\sigma$. By \Cref{lem:breaks}(b) we may assume that
$\rho_r=1$. The closing edge $e$ is a break, so $\rho_s=\rho_r=1$ by
\Cref{lem:breaks}(a). An edge of $C_B$ that joins two consecutive
labels of $\beta$ outside $I$ is different from $e$ and lies outside
the footprint of $I$, so it is not a break, and its two labels have
the same ratio. Hence the labels that precede $I$ in $\beta$ have the
ratio $\rho_s=1$, and those that follow $I$ have the ratio
$\rho_r=1$. So all labels of ratio $-1$ belong to $I$.

We claim that the number $N$ of these labels is odd. In $\sigma'$ all
rim edges except $e$ are positive, and the spoke $s_i$ is negative if
and only if $\rho_i=1$. Switch at the vertices $b_{\beta_j}$ with even
$j$. As $n$ is odd, $e$ stays negative, and all other edges of $C_B$
become negative. This is an all-negative form of $\sigma$, and in it
the bit of $\beta_j$ is congruent to $j+\iv{\rho_{\beta_j}=-1}$. The
bit of $r=\beta_n$ is $1$, because $n$ is odd and $\rho_r=1$. This
agrees with $R_r=1$, so it is the form fixed by \eqref{eq:normalise},
and
\[
  k\equiv\sum_{i\in V}R_i\equiv\sum_{j=1}^{2k+1}j+N
  =(2k+1)(k+1)+N\equiv k+1+N\pmod 2 .
\]
So $N$ is odd. If $\abs{I}$ is even, both ratio classes of $I$ have odd
size, contrary to \ref{H4}. If $\abs{I}$ is odd, the standard
replacement of $I$ is $T/_{\!-1}I$. In this strip the new label has
ratio $-1$, and all other labels have ratio $1$. The new label is
neither the first nor the last one of the second row, because
$r,s\notin I$. By \Cref{lem:breaks}(a) both edges of the second rim
at the new label are breaks, so the new display has at least two
breaks. This is a contradiction.
\end{proof}

\subsection{Test graphs}\label{sec:tst:graphs}

Let $\alpha=(\alpha_1,\dots,\alpha_m)$ be a sequence of $m\ge 2$
different labels, let $U$ be the set of its members, and let
$\beta^1,\dots,\beta^q$ be non-empty sequences that together contain
every label of $U$ exactly once and no other label. Let
$t\colon U\to\set{0,1}$. We form a graph $\Theta$ with vertices $u_i$
and $v_i$ for every $i\in U$ and a vertex $w_i$ for every $i\in U$
with $t_i=1$. Two vertices $u_i,u_{i'}$ are adjacent if $i,i'$ are
consecutive in $\alpha$, and two vertices $v_i,v_{i'}$ are adjacent if
$i,i'$ are consecutive in one of the sequences $\beta^h$. In
addition $\Theta$ has the edge $u_iv_i$ if $t_i=0$ and the edges
$u_iw_i$ and $w_iv_i$ if $t_i=1$. As before, these one or two edges
form the \emph{spoke path} of $i$. The vertices $u_i$ form the
\emph{$A$-path} of $\Theta$, and the vertices $v_i$ form its $q$
\emph{$B$-paths}, one for each sequence $\beta^h$. We call the
vertices $u_i$ and $v_i$ \emph{path vertices}. For $q=1$ the graph
$\Theta$ is the matching graph $H(T,t)$ of a strip $T$ with the rows
$\alpha$ and $\beta^1$, except that the row vertices are now indexed
by labels.

Every path has two \emph{ends}, the first and the last one. The first
end is \emph{carried} by the first vertex of the path and the last end
by the last vertex. If the path has a single vertex, this vertex
carries both ends. In the tests an end may have a \emph{prescribed
bit}, which is $0$ or $1$; an end with prescribed bit $0$ is a
\emph{$0$-end}, and an end with prescribed bit $1$ is a
\emph{$1$-end}. Let $Q$ be the set of vertices that carry a $1$-end.
There is a \emph{conflict} if some vertex carries two $1$-ends.

We shall use two kinds of graphs. In the first kind all ends have
prescribed bits. In the second kind the two ends of the $A$-path have
no prescribed bits, and $\Theta$ has one more vertex $z$, which is
joined to $u_{\alpha_1}$ and to $u_{\alpha_m}$; all ends of the
$B$-paths have prescribed bits.

Let $M$ be a perfect matching of $\Theta-Q$. We assign bits to each
path as follows. For a path with the sequence of vertices
$x_1,\dots,x_\ell$ let $c_j=\iv{x_jx_{j+1}\in M}$ for $1\le j<\ell$,
and let $c_0$ and $c_\ell$ be the prescribed bits of the first and of
the last end. For the $A$-path of a graph of the second kind let
$c_0=\iv{zu_{\alpha_1}\in M}$ and $c_m=\iv{zu_{\alpha_m}\in M}$. For
the vertex $x_j$ put $p(x_j)=c_{j-1}+c_j$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:tst:bits}
Suppose that there is no conflict, and let $M$ be a perfect matching
of $\Theta-Q$. Then $p(x)\in\set{0,1}$ for every path vertex $x$, and
$p(u_i)+p(v_i)\equiv t_i\pmod 2$ for every $i\in U$. In a graph of the
second kind $c_0+c_m=1$ on the $A$-path.
\end{lemma}

\begin{proof}
Let $x\in Q$. Exactly one of the ends carried by $x$ is a $1$-end,
because there is no conflict. A further end carried by $x$ has
prescribed bit $0$, and no edge at $x$ belongs to $M$. So $p(x)=1$.
Let $x$ be a path vertex outside $Q$. All prescribed bits of ends
carried by $x$ are $0$, so $p(x)$ is the number of edges of $M$ at $x$
that do not belong to a spoke path. This number is $0$ or $1$, and it
is $0$ if and only if $x$ is matched along its spoke path. Thus for
every path vertex $x$, in $Q$ or outside $Q$, we have $p(x)=0$ if and
only if $x$ lies on an edge of $M$ that belongs to a spoke path.

If $t_i=0$, the edge $u_iv_i$ belongs to $M$ and $p(u_i)=p(v_i)=0$, or
it does not and $p(u_i)=p(v_i)=1$. If $t_i=1$, the vertex $w_i$ is
matched to exactly one of $u_i$ and $v_i$; this vertex has $p=0$ and
the other one has $p=1$. In both cases $p(u_i)+p(v_i)\equiv t_i$. The
last assertion holds because $z$ is matched to exactly one of its two
neighbours.
\end{proof}

The bits on the $A$-path will be used with the function $h_j$ of
\eqref{eq:h}, and \eqref{eq:step} gives the differences of
consecutive values. On the $B$-paths the values are $3-2c$ or $2+2c$
with $c\in\set{0,1}$, all of which are non-zero in $\Ff$. For bits
$c,c'$ with $p=c+c'\le 1$ we have in $\Ff$
\begin{equation}\label{eq:tst:sums}
  (3-2c)+(3-2c')=1-2p=(-1)^{p},\qquad
  (2+2c)+(2+2c')=-(1-2p)=(-1)^{1+p} .
\end{equation}

\subsection{The test at a label}

The first test is attached to a label $r$ whose bit is $1$ and to a
direction of $C_A$.

\Needspace{5\baselineskip}
\begin{definition}\label{def:test-r}
Let $r$ be a label with $R_r=1$, and choose a direction of $C_A$. Let
$\alpha=(\alpha_1,\dots,\alpha_{n-1})$ be the sequence of the labels
other than $r$ in the order in which they follow $r$ in this
direction, and let $\beta=(\beta_1,\dots,\beta_{n-1})$ be the sequence
of these labels in the order in which they follow $r$ on $C_B$, in one
of the two directions. For the label $i=\alpha_j$ let $t_i\in\set{0,1}$
with
\begin{equation}\label{eq:tst:tr}
  t_i\equiv j+R_i\pmod 2 .
\end{equation}
The \emph{test at $r$} in the chosen direction uses the graph $\Theta$
of the first kind with the $A$-path $\alpha$, the single $B$-path
$\beta$ and the function $t$. The prescribed bits of the first and of
the last end are $1,0$ on the $A$-path and $1,1$ on the $B$-path.
Thus $Q=\set{u_{\alpha_1},v_{\beta_1},v_{\beta_{n-1}}}$. The test
\emph{succeeds} if $\Theta-Q$ has a perfect matching, and otherwise it
\emph{fails}.
\end{definition}

Reversing $\beta$ does not change $\Theta$ and $Q$, so the choice of
the direction of $C_B$ is irrelevant. Since $n-1\ge 4$, the set $Q$
has three elements and there is no conflict. By \eqref{eq:normalise}
and $R_r=1$,
\begin{equation}\label{eq:tst:sumr}
  \sum_{i\ne r}t_i\equiv\sum_{j=1}^{2k}j+\sum_{i\ne r}R_i
  \equiv k(2k+1)+k-1\equiv 1\pmod 2 .
\end{equation}
Hence $\Theta-Q$ has $2(n-1)+\sum_it_i-3$ vertices, an even number.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:tst:r}
If the test at $r$ in some direction of $C_A$ succeeds, then
$(G,\sigma)$ has a nowhere-zero $\Ff$-flow.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $\Theta-Q$, let $c_0,\dots,c_{n-1}$
be the bits on the $A$-path and $c'_0,\dots,c'_{n-1}$ those on the
$B$-path. Put $\alpha_0=r$ and $\beta_0=\beta_n=r$, and direct $C_A$
as chosen for the test. Let
\[
  \varphi_{\alpha_j}=h_j(c_j)\qquad(0\le j\le n-1),
\]
and let the edge of $C_B$ joining $b_{\beta_j}$ and $b_{\beta_{j+1}}$
have the contribution $3-2c'_j$ at both ends, for $0\le j\le n-1$. All
these elements are non-zero. We verify \eqref{eq:balance}.

At $r$ we have $c_0=1$ and $\prv_A(r)=\alpha_{n-1}$ with
$c_{n-1}=0$. As $n-1$ is even,
$\varphi_r-\varphi_{\prv_A(r)}=h_0(1)-h_{n-1}(0)=4-2=2$. The two
edges of $C_B$ at $b_r$ have the bits $c'_0=c'_{n-1}=1$ and
contribute $1+1=2$. Since $(-1)^{1+R_r}=1$, equation
\eqref{eq:balance} holds at $r$.

Let $i=\alpha_j$ with $1\le j\le n-1$. By \Cref{lem:tst:bits} and
\eqref{eq:step},
\[
  \varphi_i-\varphi_{\prv_A(i)}=h_j(c_j)-h_{j-1}(c_{j-1})
  =(-1)^{j-1+p(u_i)},
\]
and by \eqref{eq:tst:sums} the two edges of $C_B$ at $b_i$ contribute
$(-1)^{p(v_i)}$ in total. So \eqref{eq:balance} at $i$ says that
$p(v_i)\equiv(1+R_i)+(j-1)+p(u_i)$, that is,
$p(u_i)+p(v_i)\equiv j+R_i$. This holds by \Cref{lem:tst:bits} and
\eqref{eq:tst:tr}. The assertion follows from \Cref{lem:tst:balance}.
\end{proof}

\subsection{The test at an edge of \texorpdfstring{$C_A$}{CA}}

Let $D\ge 5$, and let $x$ and $y$ be $A$-adjacent labels. We write
$xy$ for the edge $a_xa_y$ of $C_A$ and also for the corresponding
$A$-edge of $H$. By \Cref{lem:nointerval} the labels $x$ and $y$ are
not $B$-adjacent, so each of the two paths of $C_B$ that join $b_x$ to
$b_y$ has an inner vertex. As $D$ is odd, exactly one of these paths
has an odd number of breaks. Let $E$ be the sequence of the labels of
its inner vertices, and let $F$ be the sequence of the labels of the
inner vertices of the other path, whose number of breaks is even.
Both sequences are read from $x$ to $y$. We also write $E$ and $F$ for
the sets of their members. Thus $V\setminus\set{x,y}$ is the disjoint
union of the non-empty sets $E$ and $F$.

A path of $C_B$ from $b_x$ to $b_y$ with $\ell$ inner vertices has
$\ell+1$ edges. By \Cref{lem:tst:H} an edge of it is a break unless
the bits of its two labels differ, and the number of edges where they
differ is congruent to $R_x+R_y$ modulo $2$. So the number of breaks
on the path is congruent to $\ell+1+R_x+R_y$. By the choice of $E$ and
$F$,
\begin{equation}\label{eq:arclens}
  \abs{E}\equiv R_x+R_y,\qquad
  \abs{F}\equiv 1+R_x+R_y\pmod 2 .
\end{equation}

\begin{figure}[t]
\hypertarget{gp:fig:jumps}{}%
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\footnotesize}]
% first rim, cut at x
\node[anchor=east] at (-.35,3) {$C_A$};
\draw[pe,densely dotted] (0,3)--(2.3,3) (9.1,3)--(10.6,3);
\draw[pe] (2.3,3)--(4.7,3) (6.7,3)--(9.1,3);
\node at (5.7,3) {$\cdots$};
\foreach \p/\l in {0/x,1.15/y,10.6/x}{
  \node[ov] at (\p,3) {}; \node[below=3pt] at (\p,3) {$\l$};}
\foreach \p/\l in {2.3/{\alpha_1},3.5/{\alpha_2},7.9/{\alpha_{n-3}},9.1/{\alpha_{n-2}}}{
  \node[gv] at (\p,3) {}; \node[below=3pt] at (\p,3) {$\l$};}
\draw[pe] (2.3,3)--(5.7,3.85)--(9.1,3);
\node[gv] at (5.7,3.85) {}; \node[above=2pt] at (5.7,3.85) {$z$};
% second rim
\node[anchor=east] at (-.35,.6) {$C_B$};
\draw[pe,densely dotted] (0,.6)--(1.6,1.35) (0,.6)--(1.6,-.15)
  (10.6,.6)--(9,1.35) (10.6,.6)--(9,-.15);
\foreach \h in {1.35,-.15}{
  \draw[pe] (1.6,\h)--(3.9,\h) (6.7,\h)--(9,\h);
  \foreach \p in {1.6,2.8,7.8,9} \node[gv] at (\p,\h) {};}
\node at (5.3,1.35) {$E$: \ $2+2c$};
\node at (5.3,-.15) {$F$: \ $3-2c$};
\node[ov] at (0,.6) {}; \node[below=3pt] at (0,.6) {$x$};
\node[ov] at (10.6,.6) {}; \node[below=3pt] at (10.6,.6) {$y$};
\node[above=1pt] at (.7,1.0) {$R_x$};
\node[above=1pt] at (9.9,1.0) {$R_y$};
\node[below=1pt] at (.75,.1) {$1-R_x$};
\node[below=1pt] at (9.85,.1) {$1-R_y$};
\end{tikzpicture}
\caption{The test at an edge $xy$ of $C_A$. The rim $C_A$ is cut at
$x$. The vertices of $x$ and $y$ (white) and the dotted edges do not
belong to the test graph; the spoke paths are omitted. The vertex $z$
is matched to $u_{\alpha_1}$ or to $u_{\alpha_{n-2}}$. The prescribed
bits of the four ends of the $B$-paths are written at the dotted edges
of $C_B$. An edge of $C_B$ with the bit $c$ has the contribution
$2+2c$ on the side of $E$ and $3-2c$ on the side of $F$. Each of the
two $B$-paths may have a single vertex.}
\label{fig:jumps}
\end{figure}
\ifnum\value{figure}=2\relax\else
  \PackageError{graph-puzzles}{Check references to fig:jumps}{}\fi

\Needspace{5\baselineskip}
\begin{definition}\label{def:test-xy}
Let $D\ge 5$, and let $xy$ be an edge of $C_A$. Direct $C_A$ so that
$y$ follows $x$, and let $\alpha=(\alpha_1,\dots,\alpha_{n-2})$ be the
sequence of the labels other than $x$ and $y$ in the order in which
they follow $y$. For the label $i=\alpha_j$ let $t_i\in\set{0,1}$ with
\begin{equation}\label{eq:tst:txy}
  t_i\equiv j+R_i+\iv{i\in F}\pmod 2 .
\end{equation}
The \emph{test at $xy$} uses the graph $\Theta$ of the second kind with
the $A$-path $\alpha$, the two $B$-paths $E$ and $F$, the function $t$
and the vertex $z$ joined to $u_{\alpha_1}$ and to $u_{\alpha_{n-2}}$.
The prescribed bits of the first and of the last end are $R_x,R_y$ on
$E$ and $1-R_x,1-R_y$ on $F$. The test \emph{succeeds} if there is no
conflict and $\Theta-Q$ has a perfect matching, and otherwise it
\emph{fails}.
\end{definition}

The graph is illustrated in Figure~\hyperlink{gp:fig:jumps}{2}. Exchanging $x$ and $y$
reverses the sequences $\alpha$, $E$ and $F$. The label of rank $j$ in
$\alpha$ gets the rank $n-1-j$, which has the parity of $j$ since
$n-1$ is even. So $\Theta$ and the prescribed bits at the vertices do
not change, and the test depends only on the edge $xy$.

The number of $1$-ends is $R_x+R_y+(1-R_x)+(1-R_y)=2$. There is a
conflict if and only if one vertex carries both. Then $E$ or $F$ has a
single label, and both ends of this path are $1$-ends. If
$\abs{E}=1$, then $R_x\ne R_y$ by \eqref{eq:arclens}, and only one end
of $E$ is a $1$-end. If $\abs{F}=1$, then $R_x=R_y$ by
\eqref{eq:arclens}, and both ends of $F$ are $1$-ends if and only if
$R_x=R_y=0$. Hence
\begin{equation}\label{eq:tst:conflict}
  \text{there is a conflict if and only if }\abs{F}=1
  \text{ and }R_x=R_y=0 .
\end{equation}
If there is no conflict, then $\abs{Q}=2$. By \eqref{eq:normalise} and
\eqref{eq:arclens},
\begin{equation}\label{eq:tst:sumxy}
\begin{aligned}
  \sum_{i\in E\cup F}t_i
  &\equiv\sum_{j=1}^{2k-1}j+\sum_{i\ne x,y}R_i+\abs{F}\\
  &\equiv k(2k-1)+(k-R_x-R_y)+(1+R_x+R_y)\equiv 1\pmod 2 .
\end{aligned}
\end{equation}
So $\Theta-Q$ has $2(n-2)+\sum_it_i+1-2$ vertices, an even number.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:tst:xy}
If the test at an edge $xy$ of $C_A$ succeeds, then $(G,\sigma)$ has a
nowhere-zero $\Ff$-flow.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $\Theta-Q$, and let
$c_0,\dots,c_{n-2}$ be the bits on the $A$-path. By
\Cref{lem:tst:bits}, $c_0+c_{n-2}=1$. Put
\[
  \varphi_y=h_1(c_0),\qquad
  \varphi_{\alpha_j}=h_{j+1}(c_j)\quad(1\le j\le n-2),
\]
and let $\varphi_x=4$ if $c_0=1$ and $\varphi_x=1$ if $c_{n-2}=1$.
Let $E=(e_1,\dots,e_\ell)$, $e_0=x$, $e_{\ell+1}=y$, and let
$c^E_0,\dots,c^E_\ell$ be the bits on the path $E$. The edge of $C_B$
joining $b_{e_j}$ and $b_{e_{j+1}}$ gets the contribution $2+2c^E_j$ at
both ends, for $0\le j\le\ell$. In the same way, with the bits $c^F_j$
on the path $F$, the edges of the path of $C_B$ through $F$ get the
contributions $3-2c^F_j$ at both ends. All elements are non-zero. We
verify \eqref{eq:balance}.

We have $\prv_A(x)=\alpha_{n-2}$ and $\prv_A(y)=x$, and $n-1$ is even.
If $c_0=1$ and $c_{n-2}=0$, then
\[
  (\varphi_{\alpha_{n-2}},\varphi_x,\varphi_y)
  =(h_{n-1}(0),4,h_1(1))=(2,4,1),
\]
and if $c_0=0$ and $c_{n-2}=1$, then
\[
  (\varphi_{\alpha_{n-2}},\varphi_x,\varphi_y)
  =(h_{n-1}(1),1,h_1(0))=(4,1,3) .
\]
In both cases $\varphi_x-\varphi_{\prv_A(x)}=2$ and
$\varphi_y-\varphi_{\prv_A(y)}=2$ in $\Ff$. At $b_x$ the edge on the
side of $E$ has the bit $R_x$, and the edge on the side of $F$ has the
bit $1-R_x$. Their contributions sum to
\[
  (2+2R_x)+(3-2(1-R_x))=3+4R_x ,
\]
which is $3=-2$ if $R_x=0$ and $7=2$ if $R_x=1$, hence
$(-1)^{1+R_x}\,2$. So \eqref{eq:balance} holds at $x$. At $b_y$ the
two bits are $R_y$ and $1-R_y$, and the same computation with $R_y$
gives \eqref{eq:balance} at $y$.

Let $i=\alpha_j$ with $1\le j\le n-2$. Then
$\varphi_{\prv_A(i)}=h_j(c_{j-1})$, for $j=1$ because
$\prv_A(\alpha_1)=y$. By \Cref{lem:tst:bits} and \eqref{eq:step},
\[
  \varphi_i-\varphi_{\prv_A(i)}=h_{j+1}(c_j)-h_j(c_{j-1})
  =(-1)^{j+p(u_i)} .
\]
By \eqref{eq:tst:sums} the two edges of $C_B$ at $b_i$ contribute
$(-1)^{1+p(v_i)}$ if $i\in E$ and $(-1)^{p(v_i)}$ if $i\in F$, that is,
$(-1)^{1+p(v_i)+\iv{i\in F}}$. So \eqref{eq:balance} at $i$ says that
\[
  1+p(v_i)+\iv{i\in F}\equiv (1+R_i)+j+p(u_i)\pmod 2 ,
\]
that is, $p(u_i)+p(v_i)\equiv j+R_i+\iv{i\in F}$. This holds by
\Cref{lem:tst:bits} and \eqref{eq:tst:txy}. The assertion follows from
\Cref{lem:tst:balance}.
\end{proof}

\subsection{The cost of a failed test}

From now on we use only the following tests, and we call them the
\emph{tests of $(G,\sigma)$}. If $D\ge 5$, they are the test at $r$ in
each of the two directions of $C_A$, for every label $r$ with $R_r=1$,
and the test at $xy$ for every edge $xy$ of $C_A$. If $D=3$, they are
the test at $r$ in each of the two directions of $C_A$, for every label
$r$ with $R_r=1$ that is $B$-adjacent to a label $s$ with $R_s=1$.

Consider a test of $(G,\sigma)$ with the graph $\Theta$. For a set $S$
of vertices of $\Theta$ and a label $i$ of $\alpha$ we use the
indicators
\[
  s_A(i)=\iv{u_i\in S},\qquad s_B(i)=\iv{v_i\in S} .
\]
Give the edges of the $A$-path and of the $B$-paths and the edges at
$z$ weight $1$, and the edges of the spoke paths weight $2$. For a set
$S$ of vertices let $w(S)$ be the weight of the set of edges with both
ends in $S$, and let $a(S)$ be the number of $0$-ends carried by
vertices of $S$. A $0$-end is counted in $a(S)$ even if its vertex
carries a $1$-end as well. For a component $K$ of $\Theta-S$ the
\emph{cost} $c(K)$ is the weight of $\bd V(K)$ plus the number of ends
with a prescribed bit that are carried by vertices of $K$. If $z$ is
present, let $Z$ be the circuit formed by the $A$-path and $z$. A
\emph{run} of $K$ on a $B$-path, or on the $A$-path if $z$ is absent,
is a maximal set of vertices of $K$ that are consecutive on this path.
If $z$ is present and $K$ does not contain all of $Z$, a run of $K$ on
$Z$ is a maximal set of vertices of $K$ that are consecutive on the
circuit $Z$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:failed}
Suppose that a test of $(G,\sigma)$ fails and that there is no
conflict. Then there is a set $S$ of vertices of $\Theta$ with the
following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Q\subseteq S$, $z\notin S$ if $z$ is present, and
$a(S)=w(S)=0$. So every vertex carrying a $1$-end lies in $S$, no
vertex carrying a $0$-end lies in $S$, and no edge of $\Theta$ has both
ends in $S$.
\item Every component of $\Theta-S$ has an odd number of vertices, and
exactly one component $K$ has more than one vertex. Every vertex of $K$
has at least two neighbours in $K$. The component $K$ contains vertices
$u_i$ and vertices $v_i$, and it does not contain all of $Z$ if $z$ is
present.
\item If $z\in K$, then $c(K)=4$. If $z\notin K$ or $z$ is absent, then
$c(K)=6$. If $z$ is present and $z\notin K$, then $\set{z}$ is a
component of $\Theta-S$, and the vertices $u_{\alpha_1}$ and
$u_{\alpha_{n-2}}$ lie in $S$.
\item For every label $i$ of $\alpha$ whose spoke path contains no
vertex of $K$,
\begin{equation}\label{eq:indicator}
  s_A(i)+s_B(i)\equiv 1+t_i\pmod 2 .
\end{equation}
\item Write $0$ or $1$ at every vertex of a path of $\Theta$ according
as it lies outside $S$ or in $S$, and then replace the entries of each
run of $K$ on this path by a single entry $0$. In the resulting
sequence consecutive entries are different. This holds for every
$B$-path, and for the $A$-path if $z$ is absent or $z\notin K$. The
first and the last entry of the sequence are the prescribed bits of
the first and of the last end of the path; for the $A$-path in a test
at an edge with $z\notin K$ they are $1$ and $1$.
\item In a test at an edge, $\abs{E}\ge 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof follows that of \Cref{lem:four}. We set $\zeta=1$ if $z$ is
present and $\set{z}$ is a component of $\Theta-S$, for the set $S$
chosen below, and $\zeta=0$ otherwise.

\emph{Counting.} The weighted degree of a vertex plus the number of
ends with a prescribed bit that it carries is $4$ for every vertex
other than $z$, and $2$ for $z$. Indeed, a vertex $w_i$ lies on two
edges of weight $2$. A path vertex lies on one edge of a spoke path,
of weight $2$, and to each of its two sides on its path there is
an edge of weight $1$ or an end; for the $A$-path in a test at an edge
the ends are taken over by the edges at $z$. It follows that $c(K)$ is
even for every component $K$, since it is the sum of these numbers over
$V(K)$ minus twice the weight of the edges inside $K$.

The graph $\Theta-Q$ has an even number of vertices and no perfect
matching. Let $S_0$ be a Tutte set of $\Theta-Q$ that is maximal under
inclusion, and put $S=S_0\cup Q$. The number of vertices of $\Theta-S$
has the parity of $\abs{S_0}$ and that of $o(\Theta-S)$, so
$o(\Theta-S)\ge\abs{S_0}+2=\abs{S}-\abs{Q}+2$. The number of $1$-ends
is $\abs{Q}$, because there is no conflict, and all of them are carried
by $S$. So $\abs{Q}+a(S)$ of the four ends with prescribed bits are
carried by $S$, and the sum of the costs of all components of
$\Theta-S$ is
\[
  \bigl(4\abs{S}-2\,\iv{z\in S}-\abs{Q}-a(S)\bigr)-2w(S)
  +\bigl(4-\abs{Q}-a(S)\bigr) .
\]
With $\abs{Q}=3$ in a test at a label and $\abs{Q}=2$ in a test at an
edge we obtain, with $L$ for this sum and $o$ for $o(\Theta-S)$,
\begin{equation}\label{eq:tst:LO}
\begin{aligned}
  &\text{at a label:}& o&\ge\abs{S}-1,&
  L&=4\abs{S}-2-2a(S)-2w(S);\\
  &\text{at an edge:}& o&\ge\abs{S},&
  L&=4\abs{S}-2\,\iv{z\in S}-2a(S)-2w(S).
\end{aligned}
\end{equation}

\emph{The cost of a component.} Let $K$ be a component of $\Theta-S$
that does not contain all of $Z$ if $z$ is present. At each of the two
extremities of a run of $K$, an edge of weight $1$ leaves $K$, or the
extreme vertex carries an end with a prescribed bit there. So
every run contributes $2$ to $c(K)$, and
\begin{equation}\label{eq:tst:cost}
\begin{aligned}
  c(K)={}&2\cdot(\text{number of runs of }K)\\
       &+2\cdot(\text{number of edges of spoke paths in }\bd V(K)).
\end{aligned}
\end{equation}
We claim that every component $K$ of $\Theta-S$ other than $\set{z}$
has $c(K)\ge 4$, and that $c(K)\ge 6$ if $K$ contains $Z$. As in
\Cref{sec:encoding}, a label is split by $K$ if $K$ contains some but
not all vertices of its spoke path; then an edge of this path lies in
$\bd V(K)$. If $K$ has no path vertex and is different from $\set{z}$,
it is a single vertex $w_i$, of cost $4$. Suppose that $K$ contains
$Z$. The two vertices of $Q$ are vertices $v_i$ of different labels,
and they are not in $K$. So these two labels are split, which
contributes $4$ to $c(K)$. If $K$ contains a vertex $v_i$, it has a run
on a $B$-path, which contributes $2$ more. If not, all $n-2\ge 3$
labels of $\alpha$ are split, and $c(K)\ge 6$ again. In all other cases
$K$ has a path vertex and does not contain all of $Z$. If it contains
vertices $u_i$ and vertices $v_i$, it has at least two runs, and
$c(K)\ge 4$. If it contains only one of these two kinds of vertices,
it has at least one run, and the label of a path vertex in $K$ is
split. By \eqref{eq:tst:cost} again $c(K)\ge 4$.

\emph{The components.} Let $N$ be the number of components of
$\Theta-S$. In a test at a label $4N\le L$, so $N<\abs{S}$ by
\eqref{eq:tst:LO}. With $N\ge o\ge\abs{S}-1$ this gives
$N=o=\abs{S}-1$, and
\begin{equation}\label{eq:tst:excess-r}
  \sum_K\bigl(c(K)-4\bigr)=L-4N=2-2\bigl(a(S)+w(S)\bigr).
\end{equation}
In a test at an edge, $4N-2\zeta\le L$ and $N\ge o\ge\abs{S}$. If
$z\in S$, then $\zeta=0$ and $4N\le 4\abs{S}-2$, a contradiction. So
$z\notin S$ and $4N\le 4\abs{S}+2$. This gives $N=o=\abs{S}$, and
\begin{equation}\label{eq:tst:excess-xy}
  \sum_{K\ne\set{z}}\bigl(c(K)-4\bigr)
  =L-2\zeta-4(N-\zeta)=2\zeta-2\bigl(a(S)+w(S)\bigr).
\end{equation}
In both cases all components have an odd number of vertices, because
$N=o$. The left sides are non-negative. Hence
\begin{equation}\label{eq:tst:aw}
  a(S)+w(S)\le 1 ,
\end{equation}
and in a test at an edge $a(S)+w(S)\le\zeta$. No component other than
$\set{z}$ has a cost greater than $6$, and since costs are even there
are the following possibilities.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $a(S)+w(S)=1$, all components other than $\set{z}$ have cost
$4$, and $\zeta=1$ in a test at an edge.
\item $a(S)+w(S)=0$, exactly one component has cost $6$, all others
except $\set{z}$ have cost $4$, and $\zeta=1$ in a test at an edge.
\item The test is at an edge, $\zeta=0$, $a(S)+w(S)=0$, and all
components have cost $4$. One of them contains $z$ and has more than
one vertex.
\end{enumerate}
If $\zeta=1$, both neighbours $u_{\alpha_1}$ and $u_{\alpha_{n-2}}$ of
$z$ lie in $S$. No component contains all of $Z$: if $\zeta=1$ this
holds because $\set{z}$ is a component, and in case (3) because such a
component would have cost at least $6$.

\emph{No leaves.} Let $K$ be a component with more than one vertex, and
suppose that a vertex $x$ of $K$ has exactly one neighbour $x'$ in $K$.
Add $x'$ to $S_0$. The component $K$ is replaced by the single vertex
$x$ and by components with $\abs{K}-2$ vertices in total. This number
is odd, so at least one of them is odd, and the number of odd
components grows by at least $1$. So $S_0\cup\set{x'}$ is a Tutte set
of $\Theta-Q$, contrary to the maximality of $S_0$. As $K$ is
connected, every vertex of $K$ has at least two neighbours in $K$, and
$K$ contains a circuit.

Consequently $K$ contains vertices $u_i$ and vertices $v_i$. Otherwise
$K$ would be a subgraph of the graph formed by the $A$-path, $z$ and
the edges $u_iw_i$, or of the graph formed by the $B$-paths and the
edges $v_iw_i$. The latter has no circuit. The only circuit of the
former is $Z$ if $z$ is present, and it has none if $z$ is absent; but
$K$ does not contain all of $Z$.

\emph{Components of cost $4$.} We show that a component $K$ of cost $4$
with $z\notin K$ has a single vertex. Suppose that it has more than
one. By the previous paragraph it has at least one run formed by
vertices $u_i$ and at least one formed by vertices $v_i$. By
\eqref{eq:tst:cost} it has exactly these two runs, and no label is
split. So the two runs have the same set $J$ of labels, and $K$
consists of the spoke paths of the labels of $J$ and of the path edges
between them. If $\abs{J}=1$, then $K$ is a single spoke path and has
a vertex with exactly one neighbour in $K$, which was excluded. So
$\abs{J}\ge 2$. The labels of $J$ are consecutive in $\alpha$ and in
one of the sequences $\beta^h$. As these sequences follow the rims, $J$
is a common interval. It does not contain $x$ and $y$ in a test at an
edge, and it does not contain $r$ in a test at $r$. Let $D\ge 5$. In a
test at $r$ the label $\alpha_1$ is not in $J$ either, because
$u_{\alpha_1}\in Q\subseteq S$. So $2\le\abs{J}\le n-2$, and $J$ is
nontrivial, which contradicts \Cref{lem:nointerval}. For $D=3$ the
test is at a label $r$ that is
$B$-adjacent to a label $s$ with $R_s=1$. Then $s$ is $\beta_1$ or
$\beta_{n-1}$, so $v_s\in Q\subseteq S$ and $s\notin J$. Thus $J$
contains neither $r$ nor $s$, which contradicts \Cref{lem:three}(b).

\emph{The spoke paths.} By \eqref{eq:tst:aw}, $w(S)\le 1$, so no edge
of a spoke path has both ends in $S$. Let $i$ be a label of $\alpha$
whose spoke path contains no vertex of a component with more than one
vertex. Then no edge of the spoke path has both ends outside $S$
either, since these ends would lie in a common component. So membership
in $S$ alternates along the spoke path, which has $1+t_i$ edges, and
\eqref{eq:indicator} holds for $i$.

\emph{There is a component with more than one vertex.} Suppose that
all components are single vertices. Then case (3) does not occur, and
\eqref{eq:indicator} holds for all labels of $\alpha$. Consider a path
of $\Theta$ with $\ell$ vertices, and let $g$ and $g'$ be the prescribed
bits of its first and of its last end; for the $A$-path in a test at an
edge put $g=g'=1$. Let $\epsilon_1,\dots,\epsilon_\ell$ be the
indicators of membership in $S$ along the path, and consider the
sequence
\begin{equation}\label{eq:tst:extended}
  1-g,\;\epsilon_1,\;\dots,\;\epsilon_\ell,\;1-g' .
\end{equation}
We determine the number $\delta$ of pairs of equal consecutive entries.
Two adjacent vertices of the path do not both lie outside $S$, so
$\epsilon_j=\epsilon_{j+1}$ if and only if both vertices lie in $S$. If
$g=1$, then the first vertex lies in $S$, for the $A$-path in a test at
an edge because $\zeta=1$; so the first two entries are $0,1$. If
$g=0$, the first two entries are equal if and only if the first vertex
lies in $S$, that is, if the $0$-end carried by it is counted in
$a(S)$. The same holds for the last two entries. So $\delta$ is the
number of edges of the path with both ends in $S$ plus the number of
$0$-ends of the path carried by $S$. In particular the numbers $\delta$
of all paths add up to at most $a(S)+w(S)\le 1$. On the other hand, the
sequence \eqref{eq:tst:extended} has $\ell+1$ pairs of consecutive
entries, and the number of pairs of different entries has the parity
of $g+g'$. Hence
\begin{equation}\label{eq:tst:defect}
  \delta\equiv\ell+1+g+g'\pmod 2 .
\end{equation}

Consider first a test at $r$. On the $A$-path $\ell=n-1$ is even and
$g+g'=1$, so $\delta$ is even by \eqref{eq:tst:defect} and hence $0$.
The indicators on the $A$-path therefore alternate and begin with $1$,
that is, $s_A(\alpha_j)\equiv j$. By \eqref{eq:indicator} and
\eqref{eq:tst:tr},
\[
  s_B(i)\equiv 1+t_i+s_A(i)\equiv 1+(j+R_i)+j\equiv 1+R_i
\]
for every label $i=\alpha_j$. On the $B$-path $g=g'=1$, and the first
and the last entry of \eqref{eq:tst:extended} are $0\equiv 1+R_r$. So
the sequence \eqref{eq:tst:extended} for the $B$-path consists of the
residues of $1+R_i$ for the labels $i=r,\beta_1,\dots,\beta_{n-1},r$,
which are the labels in their order around $C_B$. Equal consecutive
entries correspond to $B$-adjacent labels with equal bits, that is, to
the breaks. So $D=\delta\le 1$, which contradicts \ref{H1}.

Now consider a test at $xy$. On the $A$-path $\ell=n-2$ is odd and
$g+g'=2$, so again $\delta=0$ by \eqref{eq:tst:defect}, and
$s_A(\alpha_j)\equiv j$. By \eqref{eq:indicator} and
\eqref{eq:tst:txy},
\[
  s_B(i)\equiv 1+t_i+s_A(i)\equiv 1+R_i+\iv{i\in F}
\]
for every $i\ne x,y$. For the path $E$ the bits are $g=R_x$ and
$g'=R_y$. So the sequence \eqref{eq:tst:extended} for $E$ consists of
the residues of $1+R_i$ along the path of $C_B$ from $b_x$ to $b_y$
through $E$, including both ends, and its number $\delta$ is the number
of breaks on this path. For the path $F$ the bits are $g=1-R_x$ and
$g'=1-R_y$. So the sequence \eqref{eq:tst:extended} for $F$ consists of
the numbers $R_i$ along the path of $C_B$ from $b_x$ to $b_y$ through
$F$, and its number $\delta$ is the number of breaks on that path. The
two paths together contain every edge of $C_B$ exactly once, so $D$ is
the sum of these two numbers $\delta$. Hence $D\le 1$, which contradicts
\ref{H1}.

\emph{Conclusion.} Some component $K$ has more than one vertex. By the
paragraph on components of cost $4$, it contains $z$ or has cost
$6$. In case (1) neither is possible. In case (2) exactly one component
has cost $6$, and no component with more than one vertex contains $z$,
so $K$ is the unique component of cost $6$. In case (3) no component
has cost $6$, so $K$ is the component that contains $z$, and
$c(K)=4$. In both remaining cases $a(S)=w(S)=0$ and $K$ is the only
component with more than one vertex. This proves (a), (b) and (c), and
(d) has been shown above.

For (e), consider two consecutive vertices of a path. They do not both
lie in $S$, because $w(S)=0$. If both lie outside $S$, they belong to
the same component, which is $K$, and so to the same run of $K$. Hence
consecutive entries of the shortened sequence are different. The first
vertex of the path lies in $S$ if it carries a first end that is a
$1$-end. If the first end is a $0$-end, the first vertex lies outside
$S$ by $a(S)=0$, and the first entry is $0$, whether or not the vertex
lies in $K$. The same holds for the last vertex. For the $A$-path in a
test at an edge with $z\notin K$ the first and the last vertex lie in
$S$ by (c).

(f) If $\abs{E}=1$, the sequence of (e) for the path $E$ has a single
entry. By (e) it is equal to both prescribed bits, so $R_x=R_y$. But
then $\abs{E}$ is even by \eqref{eq:arclens}, a contradiction.
\end{proof}

We shall also use the sequences of \Cref{lem:failed}(e) with one more
entry at each end. If $g$ and $g'$ are the first and the last entry of
such a sequence, then the sequence that begins with $1-g$, continues
with the given one and ends with $1-g'$ still has different consecutive
entries. For the $B$-path in a test at $r$ both additional entries are
$0\equiv 1+R_r$. In a test at $xy$ they are congruent to $1+R_x$ and
$1+R_y$ for the path $E$, and they are $R_x$ and $R_y$ for the path
$F$. The additional entries may thus be regarded as values at the
labels $r$, or $x$ and $y$, that do not occur in $\alpha$.

\subsection{The runs of the component \texorpdfstring{$K$}{K}}

Let a test fail without conflict, and let $S$ and $K$ be as in
\Cref{lem:failed}. A run of $K$ is \emph{even} or \emph{odd} according
to its number of vertices; we use these words only for runs that do not
contain $z$. The \emph{label set} of a run is the set of
labels $i$ for which $u_i$ or $v_i$ belongs to it. An
\emph{$A$-run} of $K$ is a run on the $A$-path or on $Z$, and a
\emph{$B$-run} is a run on a $B$-path.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:runs}
Suppose that a test of $(G,\sigma)$ fails and that there is no
conflict. Let $S$ and $K$ be as in \Cref{lem:failed}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $z\in K$, then $K$ has exactly one $A$-run and exactly one
$B$-run. The $A$-run contains $z$ and both neighbours
$u_{\alpha_1}$, $u_{\alpha_{n-2}}$ of $z$, and it does not contain all
of $Z$. The $B$-run is an even run on $E$. The two runs have the same
label set $I$, and $K$ consists of $z$ and the vertices of the spoke
paths of the labels of $I$.
\item If $z\notin K$ or $z$ is absent, then $K$ has two or three runs.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Exactly one $B$-run is even; in a test at an edge it is a run on
$E$. There is at most one further $B$-run, and it is odd.
\item The $A$-runs are two even runs, two odd runs, or one odd run.
\item If $K$ has three runs, the labels of its $A$-runs are the labels
of its $B$-runs, and $K$ consists of the vertices of the spoke paths
of these labels.
\item If $K$ has two runs, then $K$ has one $A$-run and one $B$-run,
and exactly one label belongs to the label set of one of them and not
to that of the other. For every label in both label sets $K$ contains
the whole spoke path.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
Consider a path of $\Theta$ to which \Cref{lem:failed}(e) applies. Let
$\ell$ be its number of vertices, let $g$ and $g'$ be the first and the
last entry of the shortened sequence, and let $\ell'$ be the length of
this sequence. Since its entries alternate, $\ell'-1\equiv g+g'$.
Replacing a run of $\nu$ vertices by one entry shortens the sequence by
$\nu-1$, which is odd exactly for the even runs. So
\begin{equation}\label{eq:tst:evenruns}
  (\text{number of even runs of }K\text{ on the path})
  \equiv\ell-\ell'\equiv\ell+1+g+g'\pmod 2 .
\end{equation}
In a test at a label the number of even runs is odd on the $B$-path,
where $\ell=n-1$ and $g=g'=1$, and even on the $A$-path, where
$\ell=n-1$ and $g+g'=1$. In a test at an edge it is odd on $E$, where
$\ell+g+g'=\abs{E}+R_x+R_y$ is even, and even on $F$, where
$\ell+g+g'\equiv\abs{F}+R_x+R_y$ is odd, both by \eqref{eq:arclens}. If
moreover $z\notin K$, it is even on the $A$-path, where $\ell=n-2$ and
$g=g'=1$. Since $K$ does not contain all of $Z$, the cost of $K$ is
given by \eqref{eq:tst:cost}.

(a) By \Cref{lem:failed}(c), $c(K)=4$. There is a run on $Z$ that
contains $z$, and there is an even run on $E$. By \eqref{eq:tst:cost}
these are the only runs of $K$, and no edge of a spoke path leaves $K$.
So $K$ contains with a vertex $u_i$ or $v_i$ the whole spoke path of
$i$, and the two runs have the same label set $I$. A vertex $w_i\in K$
has a neighbour in $K$, so $i\in I$. By \Cref{lem:failed}(b) the
vertex $z$ has two neighbours in $K$, which are $u_{\alpha_1}$ and
$u_{\alpha_{n-2}}$.

(b) By \Cref{lem:failed}(b),(c), $c(K)=6$, and $K$ has at least one
$A$-run and at least one $B$-run. By \eqref{eq:tst:cost} it has two or
three runs, so at most two $A$-runs and at most two $B$-runs. In a test
at a label the number of even $B$-runs is odd, so it is $1$. In a test
at an edge the number of even runs on $E$ is odd, so it is $1$, and at
most one further $B$-run exists; the number of even runs on $F$ is
even, so it is $0$. This is (i). The number of even $A$-runs is $0$ or
$2$, which gives (ii).

If $K$ has three runs, they account for the cost $6$, and no edge of a
spoke path leaves $K$. As in (a) this gives (iii). Let $K$ have two
runs. They are an $A$-run and a $B$-run, and by \eqref{eq:tst:cost}
exactly one edge of a spoke path lies in $\bd V(K)$. Let $i$ be a label
of $\alpha$. If neither $u_i$ nor $v_i$ belongs to $K$, then $w_i$ does
not belong to $K$ either, because $K$ is connected and has path
vertices. So no edge of the spoke path of $i$ leaves $K$. If both $u_i$
and $v_i$ belong to $K$, then either the whole spoke path is contained
in $K$, or $t_i=1$, $w_i\notin K$, and two edges of the spoke path
leave $K$, which is impossible. If exactly one of $u_i$ and $v_i$
belongs to $K$, then exactly one edge of the spoke path leaves $K$,
since at most one vertex of this path lies strictly between $u_i$ and
$v_i$. So there is exactly one label of the last kind. This is (iv).
\end{proof}

We finally compare $s_A$ with the parity of the rank in $\alpha$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:tst:rank}
In the situation of \Cref{lem:runs}, let $\alpha_j$ be a label with
$u_{\alpha_j}\notin K$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $z\in K$, let $\alpha_{\ell_1+1}$ be the first label of
$\alpha$ that does not belong to the set $I$ of \Cref{lem:runs}(a). Then
$\ell_1\ge 1$, the labels $\alpha_j$ with $u_{\alpha_j}\notin K$
are consecutive in $\alpha$, their number is odd, and
$s_A(\alpha_j)\equiv j+\ell_1\pmod 2$.
\item If $z\notin K$ or $z$ is absent, and the $A$-runs of $K$ are odd,
then $s_A(\alpha_j)\equiv j\pmod 2$.
\item If $z\notin K$ or $z$ is absent, and $K$ has two even $A$-runs,
then $s_A(\alpha_j)\equiv j+1\pmod 2$ if $\alpha_j$ stands between the
two $A$-runs in $\alpha$, and $s_A(\alpha_j)\equiv j\pmod 2$ otherwise.
\end{enumerate}
In \textup{(b)} and \textup{(c)} the first vertex $u_{\alpha_1}$ of the
$A$-path lies in $S$.
\end{lemma}

\begin{proof}
(a) By \Cref{lem:runs}(a) the vertices of the $A$-path outside $K$ are
consecutive on the $A$-path, there is at least one of them, and
$u_{\alpha_1}\in K$, so that $\ell_1\ge 1$. The
first and the last of them are adjacent to vertices of $K$, so they
lie in $S$. Of two consecutive ones exactly one lies in $S$, because
$w(S)=0$ and no edge joins two different components of $\Theta-S$. So
their indicators alternate and begin and end with $1$. The first of
them has the rank $\ell_1+1$.

(b), (c) The first entry of the shortened sequence of
\Cref{lem:failed}(e) for the $A$-path is $1$: in a test at a label it is
the prescribed bit of the first end, and in a test at an edge it is
given there. So $u_{\alpha_1}\in S$. The runs of $K$ divide the
vertices of the $A$-path outside $K$ into stretches of consecutive
vertices. As in (a), the indicators alternate on every stretch, and a
vertex of a stretch that is adjacent to a vertex of $K$ lies in $S$.
So every stretch begins with the indicator $1$, and a stretch that is
followed by a run also ends with $1$, so that its number of vertices is
odd. In particular $s_A(\alpha_j)\equiv j$ on the first stretch. From
the first vertex of a stretch to the first vertex of the next one the
rank grows by an odd number plus the number $\nu$ of vertices of the
run between them, and both vertices have the indicator $1$. So the
residue of $s_A(\alpha_j)+j$, which is constant on every stretch,
changes at a run if and only if $\nu$ is even. This gives (b) and (c).
\end{proof}
\section{Shores of failed tests}\label{sec:shores}

The hypotheses \ref{H1}, \ref{H3} and \ref{H4} remain in force. We
continue the analysis of a failed test. For $D=3$ we show that not all
tests fail. For $D\ge 5$ we attach to every failed test a set of
labels, called a shore of the test, that has a small edge boundary in
$H$ and restricts the position of the negative edges.
\Cref{sec:moving} compares the shores of different tests.

\subsection{Shifts}

Suppose that a test of $(G,\sigma)$ fails and that there is no
conflict, and let $S$ and $K$ be as in \Cref{lem:failed}. Let $L_A$ be
the union of the label sets of the $A$-runs of $K$, and let $L_B$ be
the union of the label sets of its $B$-runs. So $i\in L_A$ if and only
if $u_i\in K$, and $i\in L_B$ if and only if $v_i\in K$. The label $r$
of a test at $r$ and the labels $x,y$ of a test at $xy$ belong to
neither set. If a label $i$ of $\alpha$ belongs to neither $L_A$ nor
$L_B$, then no vertex of its spoke path lies in $K$, because a vertex
$w_i\in K$ has two neighbours in $K$ by \Cref{lem:failed}(b), and these
are $u_i$ and $v_i$.

For every label $i\in V\setminus L_B$ we define a bit
$\omega_i\in\set{0,1}$, the \emph{shift} of $i$. In a test at $r$ let
\begin{equation}\label{eq:shr:shift-r}
  \omega_r=0,\qquad
  \omega_i\equiv 1+R_i+s_B(i)\pmod 2\quad(i\ne r),
\end{equation}
and in a test at $xy$ let
\begin{equation}\label{eq:shr:shift-xy}
  \omega_x=\omega_y=0,\qquad
  \omega_i\equiv 1+R_i+s_B(i)+\iv{i\in F}\pmod 2\quad(i\ne x,y).
\end{equation}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:shr:shift}
Suppose that a test of $(G,\sigma)$ fails without conflict.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $i$ and $i'$ be $B$-adjacent labels that do not belong to
$L_B$. The $B$-edge $ii'$ is a break if and only if
$\omega_i\ne\omega_{i'}$.
\item If $i=\alpha_j$ belongs to neither $L_A$ nor $L_B$, then
$\omega_i\equiv j+s_A(i)\pmod 2$.
\item Let $z\notin K$ or let $z$ be absent. If the $A$-runs of $K$ are
odd, then $\omega_i=0$ for every $i\in V\setminus(L_A\cup L_B)$. If
$K$ has two even $A$-runs, then for every
$i\in V\setminus(L_A\cup L_B)$ we have $\omega_i=1$ if $i$ stands
between the two $A$-runs in $\alpha$, and $\omega_i=0$ otherwise.
\item If $z\in K$, then $\omega$ is constant on the set of the labels
of $\alpha$ that belong to neither $L_A$ nor $L_B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Consider first a test at $r$, and the sequence of
\Cref{lem:failed}(e) for the $B$-path, with one more entry at each
end as described after that lemma. The additional entries are
$0\equiv 1+R_r+\omega_r$, and we regard them as entries at $r$. The
entry at a label $i\notin L_B$ of the $B$-path is
$s_B(i)\equiv 1+R_i+\omega_i$ by \eqref{eq:shr:shift-r}. The labels
$i$ and $i'$ are consecutive in the sequence
$r,\beta_1,\dots,\beta_{n-1},r$ and $v_i,v_{i'}\notin K$ if they are
different from $r$. So their entries are consecutive, and they are
different. Hence
\begin{equation}\label{eq:shr:alternate}
  R_i+\omega_i\not\equiv R_{i'}+\omega_{i'}\pmod 2 .
\end{equation}
Now consider a test at $xy$. The labels $x$ and $y$ are not
$B$-adjacent, so $i$ and $i'$ are consecutive in the sequence that
consists of $x$, $E$ and $y$, or in the one that consists of $x$, $F$
and $y$. In the first case the additional entries are $1-R_x$ and
$1-R_y$, and by \eqref{eq:shr:shift-xy} the entry at each label
$i\notin L_B$, including $x$ and $y$, is congruent to
$1+R_i+\omega_i$. In the second case the additional entries are $R_x$
and $R_y$, and the entry at each label $i\notin L_B$ is congruent to
$R_i+\omega_i$. In both cases consecutive entries are different, and
\eqref{eq:shr:alternate} holds again. The edge $ii'$ is a break if and
only if $R_i=R_{i'}$, and by \eqref{eq:shr:alternate} this means
$\omega_i\ne\omega_{i'}$.

(b) No vertex of the spoke path of $i$ lies in $K$. By
\eqref{eq:indicator}, $s_B(i)\equiv 1+t_i+s_A(i)$. By \eqref{eq:tst:tr}
or \eqref{eq:tst:txy}, $t_i\equiv j+R_i$, with the additional summand
$\iv{i\in F}$ in a test at an edge. Inserting this in the definition of
$\omega_i$ gives $\omega_i\equiv j+s_A(i)$.

(c), (d) The labels $r$, $x$ and $y$ have shift $0$, and they do not
stand between two $A$-runs in $\alpha$. For the labels of $\alpha$
the assertions follow from (b) and from \Cref{lem:tst:rank}, part (b)
or (c) if $z\notin K$ or $z$ is absent, and part (a) if $z\in K$.
\end{proof}

The second lemma fixes the parities of the numbers of labels before
and between the $A$-runs of $K$. If there are two $A$-runs, it also
restricts the breaks that join two labels of $L_A$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:shr:arcs}
Suppose that a test of $(G,\sigma)$ fails without conflict and that
$z\notin K$ or $z$ is absent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The number of labels of $\alpha$ before the first $A$-run of $K$
is odd.
\item If $K$ has two $A$-runs, the number of labels that stand between
them in $\alpha$ is odd.
\item Let the test be the test at $r$ in some direction of $C_A$, and
let $X$ be the set of all labels, including $r$, that do not belong to
$L_A$ and do not stand between two $A$-runs of $K$ in $\alpha$. Then
$X$ is an $A$-arc that contains $r$ and $\alpha_1$, and $\abs{X}$ is
even. If the labels of $X$ are numbered $1,\dots,\abs{X}$ in the
direction of the test, then $r$ has an odd number.
\item Let $K$ have two $A$-runs, and let $\kappa_i\in\set{0,1}$,
$i\in L_A$, be bits that are constant on the label set of each of them.
Suppose that, for all $B$-adjacent $i,j\in L_A$, the edge $ij$ is a
break if and only if $\kappa_i\ne\kappa_j$. Then the $A$-runs of $K$ are
odd, and $\kappa$ is constant on $L_A$.
\end{enumerate}
\end{lemma}

\begin{proof}
A vertex $u_i\notin K$ that is adjacent to a vertex of $K$ lies in $S$,
since $K$ is a component of $\Theta-S$. By \Cref{lem:tst:rank} the
vertex $u_{\alpha_1}$ lies in $S$, so $\alpha_1\notin L_A$.

(a) Let $\alpha_\ell$ be the last label before the first $A$-run. Then
$s_A(\alpha_\ell)=1$, and $s_A(\alpha_\ell)\equiv\ell$ by
\Cref{lem:tst:rank}. So $\ell$ is odd.

(b) Let $\alpha_c$ and $\alpha_{c'}$ be the first and the last label
between the two $A$-runs. They exist, since different runs are not
joined by an edge. Both have $s_A=1$. By \Cref{lem:tst:rank} the
numbers $s_A(\alpha_c)+c$ and $s_A(\alpha_{c'})+c'$ have the same
parity. So $c'-c$ is even, and the number $c'-c+1$ of labels is odd.

(c) In the direction of the test, $X$ consists of the labels after the
last $A$-run in $\alpha$, if there are any, followed by $r$ and by the
labels before the first $A$-run. So it is an $A$-arc, and it contains
$r$ and $\alpha_1$. By \Cref{lem:runs}(b) the number $\abs{L_A}$ is odd
if $K$ has one $A$-run, and then $\abs{X}=n-\abs{L_A}$ is even. If $K$
has two $A$-runs, both are even or both are odd, so $\abs{L_A}$ is
even. With (b) the number $\abs{X}$ is $n$ minus an even and an odd
number, which is even. By (a) an odd number $\ell$ of labels of $X$
follows $r$, so $r$ has the number $\abs{X}-\ell$, which is odd.

(d) Put $I=L_A$. By \Cref{lem:runs}(b) the component $K$ has exactly
one $B$-run, this run is even with the label set $I$, in a test at an
edge $I\subseteq E$, and $K$ consists of the spoke paths of the labels
of $I$. Let $I_1$ and $I_2$ be the label sets of the first and of the
second $A$-run, and let $g_1$ and $g_2$ be the values of $\kappa$ on
them. As both $A$-runs are even or both are odd, $\abs{I_1}=2q_1+e$ and
$\abs{I_2}=2q_2+e$ with the same $e\in\set{0,1}$, and $\abs{I}=2m$ with
$m=q_1+q_2+e$. For a $B$-edge $ij$ with $i,j\in I$ we have $R_i=R_j$ if
and only if $\kappa_i\ne\kappa_j$. So the residues of $R_i+\kappa_i$
alternate along the $B$-arc $I$, their sum is congruent to $m$, and
\begin{equation}\label{eq:shr:sumR}
  \sum_{i\in I}R_i\equiv m+g_1\abs{I_1}+g_2\abs{I_2}
  \equiv m+e(g_1+g_2)\pmod 2 .
\end{equation}
The number $\abs{K}=2\abs{I}+\sum_{i\in I}t_i$ is odd by
\Cref{lem:failed}(b). By \eqref{eq:tst:tr} or \eqref{eq:tst:txy},
$t_i\equiv j+R_i$ for $i=\alpha_j\in I$. With the sum $N$ of the ranks
of the labels of $I$ in $\alpha$ we obtain
\begin{equation}\label{eq:shr:sumt}
  1\equiv\sum_{i\in I}t_i\equiv N+\sum_{i\in I}R_i\pmod 2 .
\end{equation}
The sum of $2q$ consecutive integers is congruent to $q$ modulo $2$,
because it is the sum of $q$ pairs of consecutive integers. The same
holds for $2q+1$ consecutive integers if the first one is even. If
$e=1$, the first label of $I_1$ has an even rank by (a), and so has the
first label of $I_2$, because the rank grows from the one to the other
by $\abs{I_1}$ plus the number of labels between the two $A$-runs, and
both numbers are odd, the second by (b). Hence
$N\equiv q_1+q_2\equiv m+e$ in all cases. By \eqref{eq:shr:sumR} and
\eqref{eq:shr:sumt}, $1\equiv e(1+g_1+g_2)$. So $e=1$ and $g_1=g_2$.
\end{proof}

\subsection{Three breaks}

We can now settle the displays with three breaks.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:three}
Assume \ref{H1}, \ref{H3} and \ref{H4}, and let $D=3$. Then some test
of $(G,\sigma)$ succeeds, and $(G,\sigma)$ has a nowhere-zero
$\Ff$-flow.
\end{proposition}

\begin{proof}
By \Cref{lem:tst:r} it suffices to show that some test succeeds. Let
$r$ and $s$ be $B$-adjacent labels with $R_r=R_s=1$; they exist by the
remark after \eqref{eq:tst:d}. Since $D=3$, the tests at $r$ and the
tests at $s$ are tests of $(G,\sigma)$. We first study a failed test
at $r$.

\smallskip\noindent
\emph{Notation.} Suppose that the test at $r$ in some direction of
$C_A$ fails. There is no conflict, and $z$ is absent. The two
$B$-neighbours of $r$ are $\beta_1$ and $\beta_{n-1}$, and
$v_{\beta_1},v_{\beta_{n-1}}\in Q\subseteq S$. So neither of them
belongs to $L_B$. One of them is $s$. The edge $rs$ is a break, since
$R_r=R_s$, and $\omega_r=0$. So \Cref{lem:shr:shift}(a) gives
\begin{equation}\label{eq:shr:s}
  \omega_s=1 .
\end{equation}
Let $I$ be the label set of the unique even $B$-run of $K$, let
$O=V\setminus I$, and let $X$ be the set of
\Cref{lem:shr:arcs}(c). We claim that $I=L_B$ and that there is a set
$W$ with the following properties: $O$ is the disjoint union of $X$ and
$W$, $s\in W$, $\abs{W}$ is odd, $W$ is an $A$-arc, and
\begin{equation}\label{eq:shr:W}
  \omega_i=\iv{i\in W}\qquad\text{for every }i\in O .
\end{equation}

\smallskip\noindent
\emph{The set $W$ if the $A$-runs of $K$ are odd.} If $s\notin L_A$,
then $\omega_s=0$ by \Cref{lem:shr:shift}(c), contrary to
\eqref{eq:shr:s}. So $s\in L_A\setminus L_B$. By \Cref{lem:runs}(b) the
component $K$ has two runs, one $A$-run with the label set $J=L_A$ and
one $B$-run, whose label set is $I=L_B$, and $s$ is the only label that
belongs to exactly one of $I$ and $J$. Hence $J=I\cup\set{s}$. Put
$W=\set{s}$. Then $X=V\setminus J=O\setminus W$. The labels of $X$
belong to neither $L_A$ nor $L_B$, so they have shift $0$ by
\Cref{lem:shr:shift}(c), and $\omega_s=1$. This is \eqref{eq:shr:W}.

\smallskip\noindent
\emph{The set $W$ if $K$ has two even $A$-runs.} By
\Cref{lem:runs}(b) the component $K$ has three runs, exactly one of
them is a $B$-run, and $L_A=L_B=I$. Let $W$ be the set of the labels
between the two $A$-runs in $\alpha$. Then $O$ is the disjoint union of
$X$ and $W$, and $W$ is an $A$-arc of odd size by
\Cref{lem:shr:arcs}(b). \Cref{lem:shr:shift}(c) gives \eqref{eq:shr:W},
and $s\in W$ by \eqref{eq:shr:s}.

In this case at least one break joins two labels of $I$. Otherwise the
bits $\kappa_i=0$, $i\in I$, would satisfy the hypothesis of
\Cref{lem:shr:arcs}(d), and the $A$-runs of $K$ would be odd, a
contradiction.

\smallskip\noindent
\emph{Transitions.} Since $I$ is a $B$-arc with $\abs{I}\ge 2$, the
labels of $O$ form a path of $B$-edges, which contains $r$ and both
$B$-neighbours of $r$. Call an edge of this path a \emph{transition} if
exactly one of its two labels lies in $W$. By \Cref{lem:shr:shift}(a)
and \eqref{eq:shr:W} an edge of this path is a break if and only if it
is a transition. The edge $rs$ is a transition, since $r\in X$ and
$s\in W$. There are at most two transitions: if $W=\set{s}$, this holds
because $s$ lies on two $B$-edges only, and if $K$ has two even
$A$-runs, one of the three breaks joins two labels of $I$. We claim
that one of the following holds.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item\label{shr:A} The set $X$ is the positive run that contains $r$.
\item\label{shr:B} Both $B$-edges at $s$ are breaks, and $rs$ is the
only break at $r$.
\end{enumerate}
Deleting the transitions from the path on $O$ leaves two or three
paths, whose sets of labels are contained alternately in $X$ and in
$W$. If there is one transition, $X$ is one of these sets. If there
are two, the middle one of the three sets is $X$ or $W$.

Suppose that $X$ is one of these sets. Then $X$ is a $B$-arc, and by
\Cref{lem:shr:arcs}(c) it is an $A$-arc and $\abs{X}$ is even and
positive. So $X$ is a common interval with $\abs{X}\ge 2$, and it is
nontrivial since $\abs{V\setminus X}\ge\abs{I}\ge 2$. No break joins
two labels of $X$ that are consecutive on the path, so $X$ is contained
in a positive run, and it is equal to this run by \Cref{lem:three}(a).
As $r\in X$, this is \ref{shr:A}.

Suppose that there are two transitions and that $W$ is the middle set.
Then $W$ is a $B$-arc and an $A$-arc, and no break joins two labels of
$W$ that are consecutive on the path. If $\abs{W}\ge 2$, then $W$ is a
nontrivial common interval contained in a positive run, and $\abs{W}$
is even by \Cref{lem:three}(a), a contradiction. So $W=\set{s}$, and
the two transitions are the two $B$-edges at $s$. The $B$-edge at $r$
that is different from $rs$ belongs to the path on $O$ and does not
contain $s$. So it is not a transition, and it is not a break. This is
\ref{shr:B}.

\smallskip\noindent
\emph{The case $d_1=1$.} Here $rs$ is the only break that joins two
labels of bit $1$. In case \ref{shr:B} there are two breaks at $s$,
and since $R_s=1$ both join two labels of bit $1$, which is impossible.
So \ref{shr:A} holds for every failed test at $r$. Suppose that the
tests at $r$ in both directions fail. Then $X$ is the same set $P$ for
both of them, the positive run that contains $r$; there is only one
such run, because the positive runs are the label sets of disjoint
paths. By
\Cref{lem:shr:arcs}(c) the size of $P$ is even, and $r$ has an odd
number in $P$ in each of the two directions. But these two numbers add
up to $\abs{P}+1$, which is odd, a contradiction. So the test at $r$
succeeds in at least one direction.

\smallskip\noindent
\emph{The case $d_1=3$.} Here all three breaks join two labels of bit
$1$. The first and the last label of every positive run lie on breaks,
so they have bit $1$. As the bits alternate along a positive run, its
size is odd. Since $\abs{X}$ is even, \ref{shr:A} is impossible, and
\ref{shr:B} holds for every failed test at $r$. The labels $r$ and $s$
play the same role, so the same is true with $r$ and $s$ exchanged. If
a test at $r$ and a test at $s$ both failed, then both $B$-edges at
$s$ would be breaks, and $rs$ would be the only break at $s$, a
contradiction. So all tests at $r$ or all tests at $s$ succeed.

By \eqref{eq:tst:d} one of the two cases occurs.
\end{proof}

\subsection{Tight sets and balanced sets}

For the rest of the section let $D\ge 5$. By \Cref{lem:nointerval}
there is no nontrivial common interval, and $H$ is a simple graph in
which every label has two neighbours along $A$ and two along $B$. For
$T\subseteq V$ let $\bd T$ be the set of edges of $H$ with exactly one
end in $T$, and call an edge of $H$ an edge \emph{inside} $T$ if both
of its ends lie in $T$. Let $T$ be a non-empty proper subset of $V$.
An \emph{$A$-run} of $T$ is the vertex set of a component of the graph
formed by the labels of $T$ and the $A$-edges inside $T$, and a
\emph{$B$-run} of $T$ is defined in the same way. These are sets of
labels; they must not be confused with the runs of the component $K$,
which are sets of vertices of $\Theta$. Since $T\ne V$, the $A$-runs of
$T$ are $A$-arcs. If we follow $C_A$ in one direction, exactly one
$A$-edge enters a given $A$-run and exactly one leaves it. The other
ends of these two edges lie outside $T$, because an $A$-run is a
component, so both edges belong to $\bd T$. Conversely, every $A$-edge
of $\bd T$ has an end in exactly one $A$-run. So the number of
$A$-edges of $\bd T$ is twice the number of $A$-runs of $T$. The same
holds for $B$, so
\begin{equation}\label{eq:shr:count}
  \abs{\bd T}=2\cdot(\text{number of $A$-runs of }T)
   +2\cdot(\text{number of $B$-runs of }T) .
\end{equation}
As $\bd T=\bd(V\setminus T)$, the sets $T$ and $V\setminus T$ have the
same number of $A$-runs and the same number of $B$-runs. The set $T$ is
an $A$-arc if and only if it has exactly one $A$-run, so the complement
of an $A$-arc is an $A$-arc, and the same holds for $B$.

\Needspace{5\baselineskip}
\begin{definition}\label{def:shr:tight}
A set $T\subseteq V$ is \emph{tight} if $2\le\abs{T}\le n-2$ and
$\abs{\bd T}=6$. It is \emph{balanced} if the subgraph of $H$ induced
by $T$ can be switched so that all its edges are positive.
\end{definition}

Switching $H$ at the labels $i$ with $\kappa_i=1$, for given bits
$\kappa_i\in\set{0,1}$, changes the sign of an edge $ij$ if and only
if $\kappa_i\ne\kappa_j$. So $T$ is balanced if and only if there are
bits $\kappa_i\in\set{0,1}$, $i\in T$, such that
\begin{equation}\label{eq:shr:bits}
  \text{an edge $ij$ inside $T$ is negative if and only if }
  \kappa_i\ne\kappa_j .
\end{equation}
We call such $\kappa_i$ \emph{bits for $T$}. As all $A$-edges are
positive, \eqref{eq:shr:bits} says that $\kappa$ is constant on every
$A$-run of $T$ and that a $B$-edge $ij$ inside $T$ is a break if and
only if $\kappa_i\ne\kappa_j$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:shr:sets}
Let $D\ge 5$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{shr:S1} Every non-empty proper subset $T$ of $V$ has
$\abs{\bd T}\ge 4$, and $\abs{\bd T}\ge 6$ if $2\le\abs{T}\le n-2$.
\item\label{shr:S2} A tight set has one run on one of the rims and two
runs on the other, and it induces a connected subgraph of $H$. If it
has at least three labels, each of its labels has at least two
neighbours in it.
\item\label{shr:S3} If a balanced set $T$ induces a connected subgraph
of $H$, the bits for $T$ are unique up to replacing $\kappa$ by
$1-\kappa$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The set $T$ has at least one $A$-run and at least one $B$-run, so
$\abs{\bd T}\ge 4$ by \eqref{eq:shr:count}. If $\abs{\bd T}=4$, then
$T$ is an $A$-arc and a $B$-arc. As there is no nontrivial common
interval, $\abs{T}=1$ or $\abs{T}=n-1$. So $\abs{\bd T}>4$ if
$2\le\abs{T}\le n-2$, and $\abs{\bd T}$ is even by
\eqref{eq:shr:count}.

(b) By \eqref{eq:shr:count} the numbers of $A$-runs and of $B$-runs of
a tight set $T$ add up to $3$, and both are positive. Suppose that $T$
is the disjoint union of non-empty sets $T_1$ and $T_2$ with no edge of
$H$ between them. Then $\bd T$ is the disjoint union of $\bd T_1$ and
$\bd T_2$, and $\abs{\bd T}\ge 8$ by (a), a contradiction. Finally let
$\abs{T}\ge 3$, and let $i\in T$ have exactly $d$ neighbours in $T$.
The set $T'=T\setminus\set{i}$ satisfies $2\le\abs{T'}\le n-3$. Of the
four edges at $i$, those to the $4-d$ neighbours outside $T$ belong to
$\bd T$ and not to $\bd T'$, and the $d$ others belong to $\bd T'$ and
not to $\bd T$. So $\abs{\bd T'}=6-(4-d)+d=2+2d$. By (a) this number is
at least $6$, so $d\ge 2$.

(c) Let $\kappa$ and $\kappa'$ be bits for $T$. By \eqref{eq:shr:bits},
for every edge $ij$ inside $T$ we have $\kappa_i\ne\kappa_j$ if and
only if $\kappa'_i\ne\kappa'_j$, so
$\kappa_i+\kappa'_i\equiv\kappa_j+\kappa'_j$. As $T$ induces a
connected subgraph, $\kappa+\kappa'$ is constant modulo $2$ on $T$.
\end{proof}

We say that a switching of $H$ \emph{puts all negative edges inside}
$T$ if every edge that is negative after the switching is an edge
inside $T$. Let $\kappa_i$, $i\in V$, be the bits of the switching. All
edges that are not inside $T$ are positive after it, so
\begin{equation}\label{eq:shr:inside}
  \text{an edge $ij$ not inside $T$ is negative in $H$ if and only if }
  \kappa_i\ne\kappa_j .
\end{equation}
In particular the restriction of $\kappa$ to $V\setminus T$ gives bits
for $V\setminus T$, and $V\setminus T$ is balanced.

\subsection{Shores}

The main result of this section attaches a balanced tight set to
every failed test.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:shore}
Assume \ref{H1}, \ref{H3} and \ref{H4}, and let $D\ge 5$. For every
failed test of $(G,\sigma)$, with or without conflict, there is a
balanced tight set $T$ with $\abs{T}\ge 3$ and the following
properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{shr:i} If the test is the test at $r$ in a direction of
$C_A$, then $T$ contains $r$, both neighbours of $r$ along $B$, and the
next label after $r$ along $A$ in this direction. Moreover, the $A$-run
$X$ of $T$ that contains $r$ has even size, and if its labels are
numbered $1,\dots,\abs{X}$ in this direction, then $r$ has an odd
number. If the test is the test at $xy$, then $T$ contains $x$ and $y$.
\item\label{shr:ii} If some switching of $H$ puts all negative edges
inside $T$, then the test is the test at an edge $xy$ of $C_A$, the set
$T$ has a single $B$-run, and it has two $A$-runs, one of which is
$\set{x,y}$.
\item\label{shr:iii} Let the test be the test at $r$ in a direction of
$C_A$, and let $v$ be a neighbour of $r$ along $B$ with $R_v=0$ that
has exactly one neighbour $p$ in $T$ along $A$. Number all labels along
$A$ by $1,\dots,n$, starting at $v$ and continuing in the direction
from $v$ to $p$. The number of $r$ is odd if and only if the direction
from $v$ to $p$ is the direction of the test.
\end{enumerate}
\end{lemma}

A set $T$ as in the lemma is called a \emph{shore} of the failed test.
The properties refer to the test, and a set can be a shore of several
tests.

\begin{proof}
We construct $T$ in several cases and prove \ref{shr:i} and
\ref{shr:ii} in each of them. Property \ref{shr:iii} is proved at the
end.

\smallskip\noindent
\emph{Case 1: the test is at an edge $xy$ and there is a conflict.} By
\eqref{eq:tst:conflict} the set $F$ consists of a single label $f$. Put
$T=\set{x,y,f}$. The $B$-edges $xf$ and $fy$ form a path, so $T$ is a
$B$-arc. Since $H$ is simple, $f$ is $A$-adjacent to neither $x$ nor
$y$, and the $A$-runs of $T$ are $\set{x,y}$ and $\set{f}$. By
\eqref{eq:shr:count} we have $\abs{\bd T}=6$, and
$\abs{T}=3\le n-2$. So $T$ is tight. By \eqref{eq:tst:conflict} we have
$R_x=R_y=0$, so each of the edges $xf$ and $fy$ is a break if and only
if $R_f=0$. Therefore $\kappa_x=\kappa_y=0$ and $\kappa_f=1-R_f$ are
bits for $T$, and $T$ is balanced. Both \ref{shr:i}
and the conclusion of \ref{shr:ii} hold.

\smallskip
In all other cases the test fails without conflict. We use $S$, $K$,
$L_A$, $L_B$ and the shifts $\omega_i$, and we denote by $I$ the label
set of the unique even $B$-run of $K$. In a test at $xy$ it is
contained in $E$, by \Cref{lem:runs}. As $I$ is non-empty and
$\abs{I}$ is even, $\abs{I}\ge 2$. In a test at $r$ the vertices
$u_{\alpha_1}$, $v_{\beta_1}$ and $v_{\beta_{n-1}}$ belong to
$Q\subseteq S$, so
\begin{equation}\label{eq:shr:outside}
  \alpha_1\notin L_A,\qquad \beta_1,\beta_{n-1}\notin L_B .
\end{equation}
Here $\alpha_1$ is the next label after $r$ along $A$ in the direction
of the test, and $\beta_1$ and $\beta_{n-1}$ are the two neighbours of
$r$ along $B$. We shall use the following consequence of
\Cref{lem:shr:shift}(a): if $T\cap L_B=\emptyset$ and $\omega$ is
constant on every $A$-run of $T$, then the shifts $\omega_i$, $i\in T$,
are bits for $T$, and $T$ is balanced.

\smallskip\noindent
\emph{Case 2: $z\in K$.} The test is at an edge $xy$. By
\Cref{lem:runs}(a), $L_A=L_B=I$ and $\alpha_1,\alpha_{n-2}\in I$. Put
$T=V\setminus I$. The set $T$ is a $B$-arc, because $I$ is one. By
\Cref{lem:tst:rank}(a) the labels of $\alpha$ outside $I$ form a
non-empty set $W$ of consecutive labels of $\alpha$. As $\alpha_1$ and
$\alpha_{n-2}$ lie in $I$, the $A$-runs of $T$ are $\set{x,y}$ and
$W$. So $\abs{\bd T}=6$ by \eqref{eq:shr:count}, $\abs{T}\ge 3$ and
$\abs{V\setminus T}=\abs{I}\ge 2$, and $T$ is tight. The shifts are $0$
at $x$ and $y$ and constant on $W$ by \Cref{lem:shr:shift}(d). So $T$
is balanced. Again \ref{shr:i} and the conclusion of \ref{shr:ii} hold.

\smallskip
In the remaining cases $z\notin K$ or $z$ is absent, and
\Cref{lem:runs}(b), \Cref{lem:shr:shift}(c) and \Cref{lem:shr:arcs}
apply. By \Cref{lem:tst:rank} we have $\alpha_1\notin L_A$ also in a
test at an edge.

\smallskip\noindent
\emph{Case 3: $K$ has two $A$-runs.} Then $K$ has three runs, and by
\Cref{lem:runs}(b) exactly one of them is a $B$-run and
$L_A=L_B=I$. Put $T=V\setminus I$. It is a $B$-arc. Let $W$ be the set
of the labels between the two $A$-runs of $K$ in $\alpha$; it is not
empty by \Cref{lem:shr:arcs}(b). The remaining labels of $T$ are those
before the first and after the second $A$-run in $\alpha$, together
with $r$ or with $x$ and $y$. They form an $A$-arc $X$. So the $A$-runs
of $T$ are $X$ and $W$, and $\abs{\bd T}=6$ by \eqref{eq:shr:count}.
The set $X$ contains $\alpha_1$ and $r$, or $\alpha_1$, $x$ and $y$.
Hence $\abs{T}=\abs{X}+\abs{W}\ge 3$, and $\abs{V\setminus T}\ge 2$. So
$T$ is tight. By \Cref{lem:shr:shift}(c) we have $\omega_i=0$ for
$i\in X$, and on $W$ the shift is $1$ if the $A$-runs of $K$ are even
and $0$ if they are odd. So $T$ is balanced.

Property \ref{shr:i} holds in a test at $xy$. In a test at $r$ the set
$T=V\setminus I$ contains $r$, $\alpha_1$, $\beta_1$ and $\beta_{n-1}$
by \eqref{eq:shr:outside}, and $X$ is the set of
\Cref{lem:shr:arcs}(c), which gives the rest of \ref{shr:i}.

For \ref{shr:ii} we show that no switching puts all negative edges
inside $T$. Suppose that the switching with the bits $\kappa$ does so.
Then $\kappa$ gives bits for $V\setminus T=I$, and it is constant on
the label sets of the two $A$-runs of $K$, which are $A$-arcs. By
\Cref{lem:shr:arcs}(d) the $A$-runs of $K$ are odd and $\kappa$ is
constant on $I$, so no break is an edge inside $I$. Since the $A$-runs
are odd, $\omega_i=0$ for all $i\in T$, and by \Cref{lem:shr:shift}(a)
no break is an edge inside $T$ either. So all breaks are among the two
$B$-edges of $\bd T$, and $D\le 2$, a contradiction.

\smallskip\noindent
\emph{Case 4: $K$ has one $A$-run.} It is odd. Let $J=L_A$ be its label
set. By \Cref{lem:runs}(b) one of the following holds:
\begin{enumerate}[label=\textup{(4\alph*)},leftmargin=3.4em]
\item\label{shr:4a} $K$ has two $B$-runs, and $L_B=J$;
\item\label{shr:4b} $L_B=I=J\cup\set{h}$ for a label $h\notin J$;
\item\label{shr:4c} $L_B=I$ and $J=I\cup\set{h}$ for a label
$h\notin I$.
\end{enumerate}
We first show that
\begin{equation}\label{eq:shr:J}
  \abs{J}\ge 3,\quad \abs{V\setminus J}\ge 2,\quad
  \text{and $J$ has exactly two $B$-runs.}
\end{equation}
In \ref{shr:4a} and \ref{shr:4c} the odd number $\abs{J}$ is greater
than $\abs{I}\ge 2$. In \ref{shr:4b} suppose that $J=\set{i}$. Then
$u_i$ is the only vertex of the $A$-run, and its only possible
neighbour in $K$ is the next vertex of its spoke path. This contradicts
\Cref{lem:failed}(b). So $\abs{J}\ge 3$ in all cases. The set
$V\setminus J$ contains $\alpha_1$ and it contains $r$ or $x$. In
\ref{shr:4a} the two $B$-runs of $K$ are different runs on the same
$B$-path or lie on different $B$-paths. Two $B$-adjacent
labels different from $r$, $x$ and $y$ are consecutive on a $B$-path.
So no $B$-edge joins the two label sets, and these are the two
$B$-runs of $J$. In
\ref{shr:4b} the set $J$ arises from the $B$-arc $I$ by deleting one
label, and in \ref{shr:4c} it arises from the $B$-arc $I$ by adding
one label. So $J$ has at most two $B$-runs. If it had only one, $J$
would be a nontrivial common interval, contrary to
\Cref{lem:nointerval}. This proves \eqref{eq:shr:J}.

By \eqref{eq:shr:J} and \eqref{eq:shr:count} we have
$\abs{\bd J}=6$. In \ref{shr:4b} both neighbours of $h$ along $B$
belong to $J$, since otherwise $h$ would be the first or the last label
of the $B$-arc $I$, and $J$ would be a $B$-arc. In \ref{shr:4c} the
$B$-runs of $J$ are $I$ and $\set{h}$, and both neighbours of $h$ along
$A$ belong to $I$. Otherwise $h$ would be the first or the last label
of the $A$-arc $J$, and $I=J\setminus\set{h}$ would be an $A$-arc and a
$B$-arc with $\abs{I}\ge 2$ and $\abs{V\setminus I}\ge 2$, contrary to
\Cref{lem:nointerval}.

\smallskip\noindent
\emph{The set $T$ in Case 4, except for a test at a label with
\textup{\ref{shr:4c}}.} Put $T=V\setminus J$. This is an $A$-arc, and
$\bd T=\bd J$ has six edges. In a test at $r$ we are in \ref{shr:4a} or
\ref{shr:4b}, so $J\subseteq L_B$. By \eqref{eq:shr:outside} the set
$T$ contains $r$, $\alpha_1$, $\beta_1$ and $\beta_{n-1}$, and
$\abs{T}\ge 3$. In a test at $xy$ the set $T$ contains $x$ and $y$, and
by \Cref{lem:failed}(c) it contains $\alpha_1$ and $\alpha_{n-2}$, so
$\abs{T}\ge 4$. With \eqref{eq:shr:J} it follows that $T$ is tight. In
a test at $r$ the only $A$-run of $T$ is $T$ itself, and it is the set
$X$ of \Cref{lem:shr:arcs}(c). So \ref{shr:i} holds.

No $B$-edge inside $T$ is a break. Indeed, let $ij$ be such an edge. In
\ref{shr:4b} the label $h$ belongs to $T$ and both of its neighbours
along $B$ belong to $J$, so $i,j\ne h$. Hence in all cases $i$ and $j$
belong to neither $L_A$ nor $L_B$, and their shifts are $0$ by
\Cref{lem:shr:shift}(c). By \Cref{lem:shr:shift}(a) the edge $ij$ is
not a break. So all edges inside $T$ are positive, and $T$ is balanced.

For \ref{shr:ii} suppose that the switching with the bits $\kappa$ puts
all negative edges inside $T$. Then $\kappa$ gives bits for
$V\setminus T=J$. As $J$ is an $A$-arc, $\kappa$ is constant on $J$, so
no break is an edge inside $J$. No break is an edge inside $T$. So all
breaks belong to $\bd T$. By \eqref{eq:shr:J} this set contains four
$B$-edges, so $D\le 4$, a contradiction. Thus no switching puts all
negative edges inside $T$.

\smallskip\noindent
\emph{The set $T$ for a test at $r$ with \textup{\ref{shr:4c}}.} Here
$h$ may be a neighbour of $r$ along $B$, and we include it in $T$: we
put $T=V\setminus I$. This is a $B$-arc. Since both neighbours of $h$
along $A$ belong to $I$, the $A$-runs of $T$ are $X=V\setminus J$ and
$\set{h}$, and $\abs{\bd T}=6$ by \eqref{eq:shr:count}. By
\eqref{eq:shr:outside} and $L_B=I$ the set $T$ contains $r$, $\beta_1$
and $\beta_{n-1}$, and $\alpha_1\in V\setminus J\subseteq T$. So
$\abs{T}\ge 3$, and $\abs{V\setminus T}=\abs{I}\ge 2$. Hence $T$ is
tight. The set $X$ is the one of \Cref{lem:shr:arcs}(c), and
\ref{shr:i} holds. The labels of $X$ belong to neither $L_A$ nor $L_B$
and have shift $0$. So $\omega$ is constant on both $A$-runs of $T$,
and since $T\cap L_B=\emptyset$, the set $T$ is balanced.

For \ref{shr:ii} suppose that the switching with the bits $\kappa$ puts
all negative edges inside $T$. Every $A$-edge inside $J$ has an end in
$I$, so it is not an edge inside $T$. It is positive in $H$, and
$\kappa$ has the same value at both of its ends by
\eqref{eq:shr:inside}. Since $J$ is an $A$-arc, $\kappa$ is constant on
$J$. So by \eqref{eq:shr:inside} no break is an edge inside $I$. A
$B$-edge inside $T$ that does not contain $h$ joins two labels of shift
$0$ and is not a break. So every break is one of the two $B$-edges at
$h$ or one of the two $B$-edges of $\bd T$, and $D\le 4$, a
contradiction. Thus no switching puts all negative edges inside $T$.

\smallskip\noindent
\emph{Property \textup{\ref{shr:iii}}.} Let the test be at $r$, and let
$T$ be the set constructed above. Let $v$ and $p$ be as in
\ref{shr:iii}, let $X$ be the $A$-run of $T$ that contains $r$, and
call the direction from $v$ to $p$ the direction of $v$. We have
$v\in T$ by \ref{shr:i}. Because $v$ has exactly one neighbour $p$ in
$T$ along $A$, it is an end of an $A$-run of $T$ that also contains
$p$, and the direction of $v$ runs from $v$ through this $A$-run.

By \ref{shr:i} the size of $X$ is even and $r$ has an odd number in
$X$ in the direction of the test. In the opposite direction its number
is $\abs{X}+1$ minus an odd number, which is even. So the number of $r$
in $X$ in the direction of $v$ is odd if and only if this direction is
the direction of the test. It remains to show that in the numbering of
\ref{shr:iii} an even number of labels comes before the first label of
$X$.

If $v\in X$, then $v$ is the first label of $X$ in its direction, and
the number is $0$. Let $v\notin X$. Then $T$ has a second $A$-run,
which contains $v$ and $p$. This excludes the sets $T$ of Case~4: they
have one $A$-run, or their second $A$-run is $\set{h}$. So we are in
Case~3, and $v,p\in W$. If the $A$-runs of $K$ were even, then
$\omega_v=1$ and $\omega_r=0$, and the $B$-edge $vr$ would be a break
by \Cref{lem:shr:shift}(a), although $R_v=0\ne R_r$. So the $A$-runs of
$K$ are odd. Starting at $v$ in its direction we pass through all
labels of $W$, then through the label set of one of the two $A$-runs of
$K$, and then we reach $X$. Both sets have odd size, the first by
\Cref{lem:shr:arcs}(b). So an even number of labels comes before $X$.
\end{proof}
\section{Moving three negative edges}\label{sec:moving}

In this section we settle the displays with $D\ge 5$ that remain
after the reductions of
\Cref{sec:mixed,sec:blocks,sec:tests}. The aim is the following
statement.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:five}
Assume \ref{H1}, \ref{H3} and \ref{H4}, and let $D\ge 5$.
Then $(G,\sigma)$ has a nowhere-zero $\Ff$-flow, or $n=5$, $D=5$ and
no two labels are both $A$-adjacent and $B$-adjacent.
\end{proposition}

If one of the tests of \Cref{sec:tests} succeeds, then $(G,\sigma)$
has a nowhere-zero $\Ff$-flow. For the rest of the section we
therefore assume \ref{H1}, \ref{H3} and \ref{H4}, $D\ge 5$, and that
\emph{every test fails}: the test at $r$ in each of the two
directions of $C_A$, for every label $r$ with $R_r=1$, and the test
at every edge of $C_A$. We show that this determines the display and
the signature, and we then write down a flow for $n\ge 7$.

\subsection{Facts from the previous sections}

Let $H$ be the signed graph of \Cref{sec:tests} on the label set
$V$, and let $\eta$ be its signature. Every $A$-edge is positive in
$\eta$, and a $B$-edge is negative in $\eta$ if and only if it is a
break, so $\eta$ has exactly $D$ negative edges. The $A$-edges form a
circuit through all labels, and so do the $B$-edges; we denote these
circuits of $H$ by $A$ and $B$ like the cyclic orders. By
\Cref{lem:nointerval} the graph $H$ is simple, and every label has
exactly four neighbours, two along $A$ and two along $B$.

We use the notions of \Cref{sec:shores}: the boundary $\bd T$ of a
set $T\subseteq V$, the edges inside $T$, the $A$-runs and the
$B$-runs of a non-empty proper subset $T$ of $V$, tight sets, balanced
sets, and bits for a balanced set as in \eqref{eq:shr:bits}. As
explained before \eqref{eq:shr:count}, the $A$-runs of $T$ are
$A$-arcs, and the $A$-edges leaving an $A$-run lead to labels outside
$T$. So an $A$-run is the vertex set of a path of $A$. If it has at
least two labels, it has two different ends, and each of them has
exactly one neighbour along $A$ in $T$. The same holds for $B$. The
three parts of \Cref{lem:shr:sets} are quoted as follows.
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=3.2em]
\item\label{mov:S1} Every non-empty proper subset $T$ of $V$ has
$\abs{\bd T}\ge 4$, and $\abs{\bd T}\ge 6$ if
$2\le\abs{T}\le n-2$.
\item\label{mov:S2} A tight set has one run on one of the rims and two
runs on the other, and it induces a connected subgraph of $H$. If it
has at least three labels, each of its labels has at least two
neighbours in it.
\item\label{mov:S3} If a balanced set $T$ induces a connected
subgraph of $H$, the bits for $T$ are unique up to replacing $\kappa$
by $1-\kappa$.
\end{enumerate}
A subset of a balanced set is balanced, and switching $H$ at any
labels does not change which sets are balanced. Tightness does not
depend on the signature at all.

All tests fail, so by \Cref{lem:shore} every test has a shore. This is
a balanced tight set with at least three labels that has the
properties \ref{shr:i}, \ref{shr:ii} and \ref{shr:iii} of
\Cref{lem:shore} with respect to the test. In this section (i), (ii)
and (iii) always refer to these three properties. Of (i) we use only
which labels a shore contains: a shore of the test at $r$ in a
direction of $C_A$ contains $r$, both neighbours of $r$ along $B$ and
the next label after $r$ along $A$ in this direction, and a shore of
the test at the edge $xy$ of $C_A$ contains $x$ and $y$.
Property (iii) excludes the following situation, which occurs twice
below.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:mov:twice}
Let $R_r=1$, and let $T_1$ and $T_2$ be shores of the tests at $r$
in the two directions of $C_A$. There are no labels $v$ and $p$ such
that $v$ is a neighbour of $r$ along $B$, $R_v=0$, $p$ is a
neighbour of $v$ along $A$, and the neighbours of $v$ in $T_1$ and
the neighbours of $v$ in $T_2$ are exactly $p$ and $r$.
\end{lemma}

\begin{proof}
Suppose that $v$ and $p$ are such labels. Since $H$ is simple, $r$ is
not a neighbour of $v$ along $A$. So $p$ is the only neighbour of $v$
along $A$ in $T_1$, and also in $T_2$, and (iii) applies to $v$ in
both of them, with the same label $p$. So the numbering of the labels
is the same in both cases, and the number of $r$ is odd for both tests
or for neither. The direction from $v$ to $p$ is the direction of
exactly one of the two tests, a contradiction.
\end{proof}

\subsection{States}

Every signature considered from now on is a signature of $H$ that
arises from $\eta$ by switching at some set of labels. We describe
the switching by its bits $\gamma_i\in\set{0,1}$, where $\gamma_i=1$
if and only if we switch at $i$. The sign of an edge $ij$ changes if
and only if $\gamma_i\ne\gamma_j$. A \emph{state} is a signature of
this kind with exactly three negative edges. The negative edges of a
state are its \emph{marked} edges, or \emph{marks}.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:mov:few}
Let $\eta'$ arise from $\eta$ by switching. The number of
negative $A$-edges in $\eta'$ is even and the number of negative
$B$-edges in $\eta'$ is odd. If $\eta'$ has fewer than five negative
edges, then it has exactly two negative $A$-edges and exactly one
negative $B$-edge, so it is a state. In particular every state has
two marked $A$-edges and one marked $B$-edge.
\end{lemma}

\begin{proof}
Switching at a label changes the signs of two edges of the circuit
$A$ and of two edges of the circuit $B$, so it preserves the parity
of the number of negative edges on each of them. In $\eta$ these
numbers are $0$ and $D$, and $D$ is odd. Now let $\eta'$ have fewer
than five negative edges. The number of negative $A$-edges is even.
If it is $0$, then the bits $\gamma$ that lead from $\eta$ to $\eta'$
satisfy $\gamma_i=\gamma_j$ for every $A$-edge $ij$, because this edge
is positive in $\eta$ and in $\eta'$. As the circuit $A$ passes
through all labels, $\gamma$ is constant and $\eta'=\eta$ has $D\ge 5$
negative edges, a contradiction. If there are at least four negative
$A$-edges, there are at least five negative edges in total, because
the number of negative $B$-edges is odd. So there are exactly two
negative $A$-edges and at most two negative $B$-edges, hence exactly
one.
\end{proof}

The first step is to find a switching of $\eta$ with only three
negative edges.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:state}
There exists a state.
\end{lemma}

\begin{proof}
A \emph{maximal set} in this proof is a balanced tight set that is
not properly contained in a balanced tight set. Every shore is
contained in a maximal set.

\smallskip\noindent
\emph{Case 1: there are two different maximal sets $M$ and $N$ such
that at most one label lies outside $M\cup N$.} If there is such a
label, we call it $h$. The four neighbours of $h$ then lie in
$M\cup N$, so $M$ or $N$ contains at least two of them, and we
choose the names so that $M$ does. Let $P$ be the set of labels
outside $M$ that are different from $h$. Then $P\subseteq N$, so $P$
is balanced. The sets $M$ and $P$ are disjoint, so we can switch $H$
at labels of $M$ and of $P$ such that all edges inside $M$ and all
edges inside $P$ become positive. The six edges of $\bd M$ join $M$
to $P$ or to $h$. If $h$ exists, at least two of them end at $h$, so
at most four edges join $M$ to $P$. If $h$ does not exist, six edges
join $M$ to $P$. Switching at all labels of $P$ changes the signs of
all edges between $M$ and $P$ and leaves the edges inside $P$
positive. After this switching, if necessary, at most half of the
edges between $M$ and $P$ are negative: at most three if $h$ does
not exist, and at most two if $h$ exists. In the second case we
finally switch at $h$, if necessary, so that at most two of the four
edges at $h$ are negative. The other edges do not change. In total
there are at most three negative edges if $h$ does not exist and at
most $2+2=4$ if $h$ exists. By \Cref{lem:mov:few} the signature that
we have obtained is a state.

\smallskip\noindent
\emph{Case 2: for any two different maximal sets $M$ and $N$ at
least two labels lie outside $M\cup N$.} We show in several steps
that this case does not occur.

\smallskip\noindent
\emph{Step 1: two different maximal sets have at most one label in
common.} Let $M$ and $N$ be different maximal sets with
$\abs{M\cap N}\ge 2$, and let $e(M\setminus N,N\setminus M)$ be the
number of edges of $H$ between $M\setminus N$ and $N\setminus M$. We
claim that
\begin{equation}\label{eq:mov:uncross}
  \abs{\bd M}+\abs{\bd N}=\abs{\bd(M\cap N)}+\abs{\bd(M\cup N)}
     +2\,e(M\setminus N,N\setminus M) .
\end{equation}
To see this, consider the four disjoint sets $M\cap N$,
$M\setminus N$, $N\setminus M$ and $V\setminus(M\cup N)$. An edge
with both ends in the same set is counted on neither side. An edge
between $M\cap N$ and $V\setminus(M\cup N)$ lies in all four
boundaries, so it is counted twice on each side. An edge between
$M\cap N$ and $M\setminus N$ lies in $\bd N$ and in $\bd(M\cap N)$
only, and an edge between $M\setminus N$ and $V\setminus(M\cup N)$
lies in $\bd M$ and in $\bd(M\cup N)$ only; each is counted once on
each side, and the same holds with $M$ and $N$ exchanged. An edge
between $M\setminus N$ and $N\setminus M$ lies in $\bd M$ and in
$\bd N$ and in neither of the other two boundaries, so it is counted
twice on each side. This proves \eqref{eq:mov:uncross}.

The left side of \eqref{eq:mov:uncross} is $12$. The set $M\cap N$
has at least two labels, and so has its complement, which contains
$V\setminus M$. The set $M\cup N$ has at least two labels, and so
has its complement by the assumption of Case~2. By \ref{mov:S1} both
boundaries on the right have at least six edges. Hence both have
exactly six, and no edge joins $M\setminus N$ to $N\setminus M$. In
particular $M\cap N$ and $M\cup N$ are tight. Let $\kappa$ and
$\kappa'$ be bits for $M$ and for $N$ as in \ref{mov:S3}. Their
restrictions to $M\cap N$ are bits for $M\cap N$, which is connected
by \ref{mov:S2}. So $\kappa$ and $\kappa'$ either agree on
$M\cap N$ or differ at every label of $M\cap N$. In the second case
replace $\kappa'$ by $1-\kappa'$. Now $\kappa$ and $\kappa'$
together define bits on $M\cup N$. Every edge inside $M\cup N$ lies
inside $M$ or inside $N$, so it is negative if and only if its ends
have different bits. Thus $M\cup N$ is a balanced tight set. It
contains $M$ properly, since otherwise $N\subseteq M$, which is
impossible for different maximal sets. This contradicts the
maximality of $M$.

\smallskip\noindent
\emph{Step 2: every $A$-edge $xy$ lies in exactly one maximal set,
and this set has at least three labels.} Here we say that an edge
lies in a set if both its ends do. The test at $xy$ has a shore,
which contains $x$ and $y$ and has at least three labels. It is
contained in a maximal set $M$. Any maximal set that contains $x$
and $y$ has two labels in common with $M$ and is equal to $M$ by
Step~1.

\smallskip\noindent
\emph{Step 3: let $R_r=1$ and let $M$ be a maximal set that contains
$r$. Then the shores of both tests at $r$ are contained in $M$, and
$M$ contains all neighbours of $r$.} Let $T$ be a shore of one of the
two tests at $r$, and suppose that $T$ and $M$ have a label other than
$r$ in common. By (i) they also have $r$ in common. So a maximal set
that contains $T$ has two labels in common with $M$. By Step~1 it is
equal to $M$, and $T\subseteq M$.

By (i) every shore of a test at $r$ contains the two neighbours of $r$
along $B$, and each of the two neighbours of $r$ along $A$ lies in all
shores of one of the two tests. By \ref{mov:S2} the set $M$ is
connected, and it has at least two labels, so it contains a neighbour
$u$ of $r$. Let $T$ be a shore of a test at $r$ with $u\in T$. Then
$T\subseteq M$, so $M$ contains the two neighbours of $r$ along $B$.
These are labels of every shore of a test at $r$, so all these shores
are contained in $M$. Hence $M$ contains all neighbours of $r$.

As a consequence, a label of a maximal set $M$ that has a neighbour
outside $M$ has bit $R=0$.

\smallskip\noindent
\emph{Step 4: let $M$ be a maximal set that contains an $A$-edge, and
let $v$ be an end of an $A$-run of $M$ with at least two labels.
Then $v$ has exactly two neighbours in $M$, one neighbour $p$ along
$A$ and one neighbour $r$ along $B$. In particular $v$ is an end of
a $B$-run of $M$.} By Step~2 we have $\abs{M}\ge 3$. As $v$ is an
end of an $A$-run with at least two labels, exactly one of its
neighbours along $A$ lies in $M$; call it $p$, and let $w$ be the
other one. By Step~2 the $A$-edge $vw$ lies in a maximal set $N$
with at least three labels. Since $w\notin M$, the sets $M$ and $N$
are different, and $M\cap N=\set{v}$ by Step~1. By \ref{mov:S2} the
label $v$ has at least two neighbours in $M$ and at least two in
$N$. No neighbour is counted twice, and $v$ has four neighbours. So
$v$ has exactly two neighbours in $M$. One of them is $p$, and the
other is a neighbour along $B$, since $w\notin M$.

\smallskip\noindent
\emph{Step 5: in the situation of Step~4 we have $R_v=R_r=0$, and
the edge $vr$ is negative in $\eta$.} The label $v$ has the
neighbour $w$ outside $M$, so $R_v=0$ by Step~3. Suppose that
$R_r=1$. By Step~3 the shores $T_1$ and $T_2$ of the two tests at
$r$ are contained in $M$. By (i) they contain $v$, which is a
neighbour of $r$ along $B$. By \ref{mov:S2} the label $v$ has at
least two neighbours in each of $T_1$ and $T_2$, and in $M$ it has
only the neighbours $p$ and $r$. So its neighbours in $T_1$ and in
$T_2$ are exactly $p$ and $r$, which contradicts
\Cref{lem:mov:twice}. Hence $R_r=0=R_v$, and the $B$-edge $vr$ is
negative.

\smallskip\noindent
\emph{Step 6: every maximal set $M$ that contains an $A$-edge
consists of three labels $v_1,v_2,h$ such that $v_1v_2$ is an
$A$-edge and $v_1h$, $v_2h$ are $B$-edges.} Let $\kappa$ be bits for
$M$ as in \ref{mov:S3}. They are constant on every $A$-run of $M$,
because all $A$-edges are positive. Let $v$ and $r$ be as in
Step~4 for some $A$-run of $M$ with at least two labels, which
exists because $M$ contains an $A$-edge. By Step~5 the edge $vr$ is
negative, so $\kappa_v\ne\kappa_r$, and $v$ and $r$ lie in different
$A$-runs of $M$. So $M$ has at least two $A$-runs. By \ref{mov:S2}
it has exactly two $A$-runs and exactly one $B$-run. This $B$-run
has two ends. By Step~4 both ends of every $A$-run with at least two
labels are ends of the $B$-run. If both $A$-runs had at least two
labels, their four ends would be four different ends of the $B$-run,
which is impossible. So one $A$-run consists of a single label $h$,
and the ends $v_1\ne v_2$ of the other one are the two ends of the
$B$-run. By the argument just given, the only neighbour of $v_1$
along $B$ in $M$ lies in the $A$-run that does not contain $v_1$, so
it is $h$, and the same holds for $v_2$. Thus the path of $B$ on the
labels of $M$ has the ends $v_1$ and $v_2$, and both are joined to
$h$ on this path. So the path is $v_1hv_2$, and
$M=\set{v_1,h,v_2}$. The $A$-run that contains $v_1$ and $v_2$ is
$\set{v_1,v_2}$, and $v_1v_2$ is an $A$-edge.

\smallskip\noindent
\emph{Step 7: the contradiction.} By Step~2 there is a maximal set $M$
that contains an $A$-edge. Let $M=\set{v_1,v_2,h}$ as in Step~6. Then
$v_1$ and $v_2$ are the two neighbours of $h$ along $B$. Let $x$ be a
neighbour of $h$ along $A$. By Step~2 the $A$-edge $hx$ lies in a
maximal set $M'$. By Step~6 and since $H$ is simple, each of $M$ and
$M'$ contains exactly one $A$-edge. In $M$ this is $v_1v_2$, which does
not contain $h$, and in $M'$ it is $hx$. So $M\ne M'$, and by Step~6
the third label $c$ of $M'$ is a neighbour of $h$ along $B$. Hence $c$
is $v_1$ or $v_2$, and $M$ and $M'$ have the two labels $h$ and $c$ in
common. This contradicts Step~1, so Case~2 is impossible.
\end{proof}

\subsection{The position of the marks}

In a state the three marks are linked as follows.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:move}
In every state the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The two marked $A$-edges have no common end.
\item Each end of the marked $B$-edge is an end of a marked
$A$-edge.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $g$ and $g'$ be the marked $A$-edges and let $f$ be the marked
$B$-edge of a state $\eta'$; see \Cref{lem:mov:few}.

(a) Suppose that $g$ and $g'$ have a common end $c$. They are the
two $A$-edges at $c$. Switching $\eta'$ at $c$ makes both of them
positive and changes no other $A$-edge, so all $A$-edges are
positive in the new signature. It changes the signs of the two
$B$-edges at $c$, so the new signature has at most $1+2=3$ negative
edges. This contradicts \Cref{lem:mov:few}, since a signature with
fewer than five negative edges has two negative $A$-edges.

(b) We first consider a shore $T$ of an arbitrary test, and we suppose
that $T$ contains both ends of at least one marked edge. Let
$t\in\set{1,2,3}$ be the number of marked edges with both ends in $T$.
As $T$ is balanced and balance does not change under switching, there
are bits $\kappa_i$, $i\in T$, such that an edge $ij$ inside $T$ is
marked if and only if $\kappa_i\ne\kappa_j$. Let $L$ and $P$ be the
sets of labels of $T$ with $\kappa=0$ and with $\kappa=1$. The marked
edges inside $T$ are exactly the edges of $H$ between $L$ and $P$.
Since $t\ge1$, both $L$ and $P$ are non-empty. An edge of $\bd T$ lies
in exactly one of $\bd L$ and $\bd P$, an edge between $L$ and $P$
lies in both, and no other edge lies in either. As $T$ is tight,
\begin{equation}\label{eq:mov:parts}
  \abs{\bd L}+\abs{\bd P}=6+2t .
\end{equation}
The complements of $L$ and of $P$ contain $V\setminus T$, which has
at least two labels. So by \ref{mov:S1} each of the two boundaries
has at least four edges, and it has at least six if the part has at
least two labels. Because $\abs{T}\ge 3$, at least one part has at
least two labels. Hence $6+2t\ge 6+4$ and $t\ge 2$. We draw the
following conclusions.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{mov:t2} If $t=2$, there is a label $c\in T$ such that the
two marked edges inside $T$ are exactly the edges of $H$ that join
$c$ to labels of $T$. Indeed, the sum in \eqref{eq:mov:parts} is
$10$, so $L$ and $P$ cannot both have at least two labels. One of
them is $\set{c}$ for a label $c$, and the edges between $\set{c}$
and the other part are the edges from $c$ to $T$. In particular the
two marked edges inside $T$ have the common end $c$, and $c$ has
exactly two neighbours in $T$.
\item\label{mov:t3} If $t=3$, then the test of which $T$ is a shore
is the test at an edge $xy$ of $C_A$, the set $T$ has a single
$B$-run, and it has two $A$-runs, one of which is $\set{x,y}$. This
is (ii) for the switching that leads to the state.
\end{enumerate}

Now suppose that (b) fails. Then $f=vd$ for a label $d$ that is an
end of neither $g$ nor $g'$. Let $T_g$ and $T_{g'}$ be shores of the
tests at the edges of $C_A$ that correspond to $g$ and to $g'$. By
(i) the first contains both ends of $g$ and the second both ends of
$g'$. Let $t_g$ and $t_{g'}$ be the numbers of marked edges inside
$T_g$ and $T_{g'}$. Both are at least one, hence each of them is $2$
or $3$.

\smallskip\noindent
\emph{The structure of a shore with three marks.} Suppose that
$t_g=3$, so that $T_g$ contains both ends of each of $g$, $g'$ and
$f$. Since $T_g$ is a shore of the test at $g$, \ref{mov:t3} shows
that $T_g$ has a single $B$-run and two $A$-runs, one of which
consists of the two ends of $g$. Define $L$ and $P$ for $T=T_g$ as
above. The $B$-run of $T_g$ is a path of $B$ that contains the edge
$f$. Deleting $f$ from this path leaves two paths, one containing $v$
and one containing $d$. Since $f$ is the only marked $B$-edge, the
bits $\kappa$ are constant on each of the two paths, and they differ
at $v$ and $d$. So the vertex sets of the two paths are the sets $L$
and $P$. Let $S_g$ be the one that contains $d$. It consists of $d$
and of the labels that follow $d$ along $B$ in the direction away from
$v$, up to the end of the $B$-run. Each of $g$ and $g'$ joins $L$ to
$P$, so exactly one end of each of them lies in $S_g$. We need two
properties.
\begin{enumerate}[label=\textup{(\arabic*)},resume]
\item\label{mov:isolated} The end of $g$ in $S_g$ has no neighbour
along $A$ in $S_g$. Indeed, its $A$-run in $T_g$ consists of the two
ends of $g$, so its only neighbour along $A$ in $T_g$ is the other
end of $g$, which is not in $S_g$.
\item\label{mov:joined} There is a path from $d$ to the end of $g'$
in $S_g$ all of whose edges are unmarked $A$-edges and all of whose
labels lie in $S_g$. This path has at least one edge. To see this,
let $Z$ be the $A$-run of $T_g$ that is different from the set of
ends of $g$. The label $d$ belongs to $T_g$ and is not an end of
$g$, so $d\in Z$. The edge $g'$ is an $A$-edge inside $T_g$, so its
two ends belong to the same $A$-run. This run is $Z$, because the
only $A$-edge inside the other run is $g$. Deleting $g'$ from the
path of $A$ on $Z$ leaves two paths without marked edges. The bits
$\kappa$ are constant on each of them, and they differ at the two
ends of $g'$. So one of the two paths has all its labels in $S_g$
and the other has none there. The first one contains $d$, because
$d\in S_g$, and it contains the end of $g'$ in $S_g$. By assumption
$d$ is not an end of $g'$, so these two labels are different.
\end{enumerate}
If $t_{g'}=3$, the same statements hold with $g$ and $g'$ exchanged;
we write $S_{g'}$ for the corresponding set.

\smallskip\noindent
\emph{Not both $t_g$ and $t_{g'}$ are equal to $3$.} Suppose that
$t_g=t_{g'}=3$. Both $S_g$ and $S_{g'}$ consist of $d$ and the labels
that follow $d$ along $B$ in the direction away from $v$, up to a
certain label. So one of them is contained in the other. If
$S_g\subseteq S_{g'}$, let $c'$ be the end of $g'$ in $S_g$. It is
also the end of $g'$ in $S_{g'}$. By \ref{mov:joined} the label $c'$
has a neighbour along $A$ in $S_g$, and hence in $S_{g'}$. By
\ref{mov:isolated} with $g$ and $g'$ exchanged, $c'$ has no
neighbour along $A$ in $S_{g'}$, a contradiction. If
$S_{g'}\subseteq S_g$, let $c$ be the end of $g$ in $S_{g'}$. By
\ref{mov:joined} with $g$ and $g'$ exchanged, $c$ has a neighbour
along $A$ in $S_{g'}\subseteq S_g$, which contradicts
\ref{mov:isolated}.

\smallskip\noindent
\emph{Exactly one of $t_g$ and $t_{g'}$ is equal to $2$.} By the
previous paragraph at least one of them is $2$, and we choose the
names of $g$ and $g'$ so that $t_g=2$. By \ref{mov:t2} the two
marked edges inside $T_g$ have a common end. One of them is $g$. By
(a) the other one is not $g'$, so it is $f$. The common end of $g$
and $f$ is $v$, because $d$ is not an end of $g$. So $g=vp$ for a
neighbour $p$ of $v$ along $A$. The edge $g'$ does not contain $v$
by (a), and it does not contain $d$. So $g'$ has no common end with
$g$ or with $f$. If $t_{g'}$ were $2$, then by \ref{mov:t2} the edge
$g'$ would have a common end with another marked edge. Hence
$t_{g'}=3$.

\smallskip\noindent
\emph{The bits at $v$ and $d$.} We apply \ref{mov:joined} with $g$
and $g'$ exchanged. There is a path of unmarked $A$-edges from $d$
to the end of $g$ in $S_{g'}$. The ends of $g$ are $v$ and $p$, and
$v\notin S_{g'}$, since $S_{g'}$ is the part of $T_{g'}$ on the side
of $d$ after the deletion of $f=vd$. So this path leads from $d$ to
$p$. Let $\gamma$ be the bits of the switching that leads from $\eta$
to the state $\eta'$. All $A$-edges are positive in $\eta$, so an
$A$-edge $ij$ is marked if and only if $\gamma_i\ne\gamma_j$. Along
the path this gives $\gamma_d=\gamma_p$, and for the marked edge
$g=vp$ it gives $\gamma_v\ne\gamma_p$. Hence $\gamma_v\ne\gamma_d$, and
the sign of $f=vd$ is changed by the switching. As $f$ is negative
in $\eta'$, it is positive in $\eta$, and therefore $R_v\ne R_d$.

\smallskip\noindent
\emph{The contradiction.} Let $r$ be the label of $\set{v,d}$ with
$R_r=1$, and let $T_1$ and $T_2$ be shores of the tests at $r$ in
the two directions of $C_A$. Let $T$ be one of them. By (i) it
contains $r$ and both neighbours of $r$ along $B$, hence both ends
of $f$. So the number $t$ of marked edges inside $T$ is $2$ or $3$,
and by \ref{mov:t3} it is not $3$, since $T$ is a shore of the test
at a label. By \ref{mov:t2} the two marked edges inside $T$ are
$f$ and a marked edge that has a common end with $f$. We have seen
that $g'$ has no common end with $f$. So the marked edges inside $T$
are $f=vd$ and $g=vp$, their only common end is $v$, and $p$ and $d$
are the only neighbours of $v$ in $T$. This holds for $T=T_1$ and for
$T=T_2$.

If $r=v$, consider the test at $v$ in the direction of $C_A$ that
does not lead from $v$ to $p$. By (i) its shore contains the
neighbour of $v$ along $A$ that is different from $p$. This is a
third neighbour of $v$ in the shore, a contradiction. If $r=d$, then
$R_v=0$, the label $v$ is a neighbour of $r$ along $B$, the label
$p$ is a neighbour of $v$ along $A$, and the neighbours of $v$ in
$T_1$ and in $T_2$ are exactly $p$ and $r$. This contradicts
\Cref{lem:mov:twice}.
\end{proof}

\subsection{The forced display}

We now move the mark on $B$ once around the circuit $B$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:mov:forced}
Number the labels by the elements of $\ZZ/n$ such that the $B$-edges
are the pairs $\set{i,i+1}$, $i\in\ZZ/n$. Then the $A$-edges are the
pairs $\set{i,i+2}$, $i\in\ZZ/n$. Moreover, all $B$-edges are
negative in $\eta$, so $D=n$, and the bits $R_i$ are all equal.
\end{lemma}

\begin{proof}
Let $\eta'$ be a state whose marked $B$-edge is $\set{j-1,j}$. We
claim that switching $\eta'$ at the label $j$ gives a state whose
marked $B$-edge is $\set{j,j+1}$. The switching changes the signs of
the two $B$-edges and of the two $A$-edges at $j$. The $B$-edge
$\set{j-1,j}$ becomes positive and $\set{j,j+1}$ becomes negative.
By \Cref{lem:move}(b) at least one of the $A$-edges at $j$ is marked
in $\eta'$, and by \Cref{lem:move}(a) at most one is. So exactly one
is marked before the switching, and exactly the other one is
negative after it. The marked $A$-edge of $\eta'$ that does not
contain $j$ remains negative, and all other edges remain positive.
So there are again two negative $A$-edges and one negative $B$-edge.

By \Cref{lem:state} there is a state. Rotating the numbering, we may
assume that its marked $B$-edge is $\set{0,1}$, and we denote this
state by $\eta_0$. For $j=1,\dots,n$ let $\eta_j$ arise from
$\eta_{j-1}$ by switching at the label $j$. By the claim and
induction, $\eta_j$ is a state whose marked $B$-edge is
$\set{j,j+1}$. In the passage from $\eta_0$ to $\eta_n$ we switch
exactly once at every label, which changes no sign, so
$\eta_n=\eta_0$. Hence we may take the index $j$ of $\eta_j$ in
$\ZZ/n$, and $\eta_j$ arises from $\eta_{j-1}$ by switching at $j$
for every $j\in\ZZ/n$.

Let $xy$ be an $A$-edge. Its sign in $\eta_j$ differs from its sign
in $\eta_{j-1}$ if and only if $j\in\set{x,y}$. So its sign is
constant on the states $\eta_x,\eta_{x+1},\dots,\eta_{y-1}$, it is
constant on the states $\eta_y,\eta_{y+1},\dots,\eta_{x-1}$, and the
two signs are different. Let $\ell$ and $n-\ell$ be the numbers of
states in the two lists, where $1\le\ell\le n-1$ and
$y=x+\ell$. The edge $xy$ is marked in exactly $\ell$ or exactly
$n-\ell$ of the states $\eta_j$. Because $x$ and $y$ are not
$B$-adjacent, $\ell\ge 2$ and $n-\ell\ge 2$. So every $A$-edge is
marked in at least two of the $n$ states. Every state has exactly
two marked $A$-edges. Counting the pairs of a state and an $A$-edge
marked in it gives $2n$, and there are $n$ $A$-edges. Hence every
$A$-edge is marked in exactly two of the states, and $\ell=2$ or
$n-\ell=2$. In both cases the $A$-edge is a pair $\set{i,i+2}$ with
$i\in\ZZ/n$. So the two neighbours of a label $i$ along $A$, which are
different, lie in $\set{i-2,i+2}$, and they are $i-2$ and $i+2$. Hence
all pairs $\set{i,i+2}$ are $A$-edges.

The $A$-edge $\set{i,i+2}$ is marked in exactly two states. Its two
lists are $\eta_i,\eta_{i+1}$ and $\eta_{i+2},\dots,\eta_{i-1}$, and
the second one has $n-2\ge 3$ states. So it is marked exactly in
$\eta_i$ and $\eta_{i+1}$. In the state $\eta_i$ the edges
$\set{i,i+1}$ and $\set{i,i+2}$ are marked and $\set{i+1,i+2}$ is
not, since $\set{i,i+1}$ is the only marked $B$-edge. So the
triangle of $H$ on the labels $i,i+1,i+2$ has positive sign in
$\eta_i$. The sign of a circuit does not change under switching, so
this triangle also has positive sign in $\eta$. There its $A$-edge
$\set{i,i+2}$ is positive, so the $B$-edges $\set{i,i+1}$ and
$\set{i+1,i+2}$ have the same sign in $\eta$. This holds for every
$i\in\ZZ/n$, so all $B$-edges have the same sign in $\eta$. The
number $D$ of negative ones is not zero, so all are negative and
$D=n$. Finally, a $B$-edge $\set{i,i+1}$ is negative only if
$R_i=R_{i+1}$, so all bits are equal.
\end{proof}

\begin{proof}[Proof of \Cref{prop:five}]
As explained at the beginning of the section, we may assume that
every test fails. Number the labels as in \Cref{lem:mov:forced}, and
let $R\in\set{0,1}$ be the common value of the bits $R_i$. If $n=5$,
then $D=5$, and no two labels are both $A$-adjacent and
$B$-adjacent, because $H$ is simple. This is the second alternative
of the proposition.

Let $n\ge 7$. The signature $\sigma$ is switching equivalent to its
all-negative form, in which the edges of $C_A$ are positive, the
edges of $C_B$ are negative, and every spoke $s_i$ has the sign
$(-1)^R$. It suffices to find a nowhere-zero $\Ff$-flow for this
signature. By \Cref{lem:mov:forced} the edges of $C_A$ are
$a_ia_{i+2}$ and those of $C_B$ are $b_ib_{i+1}$, for $i\in\ZZ/n$.
Put $\epsilon=(-1)^{1+R}$.

\smallskip\noindent
\emph{The equations.} Let $x_i\in\Ff$, $i\in\ZZ/n$, be such that
\begin{equation}\label{eq:mov:distinct}
  x_i\ne 0,\qquad x_i\ne x_{i-1},\qquad x_i\ne x_{i-2}
  \qquad(i\in\ZZ/n) ,
\end{equation}
and put $y_i=\epsilon(x_i-x_{i-1})$. Then
\begin{equation}\label{eq:mov:balance}
  y_i+y_{i-1}=\epsilon(x_i-x_{i-1})+\epsilon(x_{i-1}-x_{i-2})
   =(-1)^{1+R}(x_i-x_{i-2}) ,
\end{equation}
and by \eqref{eq:mov:distinct} the elements $x_i$ and $y_i$ and the
right side of \eqref{eq:mov:balance} are non-zero. Direct $C_A$ from
$a_i$ to $a_{i+2}$ and $C_B$ from $b_i$ to $b_{i+1}$, so that
$\prv_A(i)=i-2$ and $\prv_B(i)=i-1$. Then \eqref{eq:mov:balance} is the
condition \eqref{eq:balance} for $\varphi_i=x_i$ and $\psi_i=y_i$. By
\Cref{lem:tst:balance} there is a nowhere-zero $\Ff$-flow.

\smallskip\noindent
\emph{The choice of $x$.} It remains to find $x_i\in\Ff$ with
\eqref{eq:mov:distinct}. We take $x_0,x_1,\dots,x_{n-1}$ to be a
concatenation of at least two blocks, each of which is $1,2,3$ or
$1,2,3,4$. This is possible: since $n\ge 7$, we have $n=3m$ with
$m\ge 3$, or $n=3m+1=3(m-1)+4$ with $m\ge 2$, or
$n=3m+2=3(m-2)+2\cdot 4$ with $m\ge 2$, and in these cases we use
$m$ blocks of length three, or $m-1$ blocks of length three and one
of length four, or $m-2$ blocks of length three and two of length
four. The numbers of blocks are $m\ge3$, $m\ge2$ and $m\ge 2$,
respectively. All values are among $1,2,3,4$, so $x_i\ne 0$ in
$\Ff$, and different values among $1,2,3,4$ are different elements
of $\Ff$.

We read the sequence cyclically, so that the last block is followed
by the first. Consider $x_{i-2},x_{i-1},x_i$ for some $i\in\ZZ/n$.
The three positions are different and consecutive. As every block has
at least three positions, they lie in one block or in two
consecutive blocks. If two of the three positions lie in the same
block, their values are different, because the values within a block
are different. Suppose that the position $i$ and the position $i-1$
or $i-2$ lie in different blocks. Then $i$ is the first or the
second position of its block. If it is the first, then $x_i=1$, and
$x_{i-2},x_{i-1}$ are the last two values of the preceding block,
which are $2,3$ or $3,4$; so both are different from $x_i$. If it is
the second, then $x_i=2$, the position $i-1$ lies in the same block,
and $x_{i-2}$ is the last value of the preceding block, which is $3$
or $4$; so it is different from $x_i$. This proves
\eqref{eq:mov:distinct}. Hence $(G,\sigma)$ has a nowhere-zero
$\Ff$-flow, which completes the proof.
\end{proof}

\subsection{Conclusion}

\begin{proof}[Proof of \Cref{prop:pn}]
We use induction on $n$. The number $D$ is odd, and $3\le D\le n$.
For $n=3$ we have $D=3$, and the assertion is \Cref{lem:base}. Let
$n\ge 5$, and suppose that the proposition holds for all displays of
odd length less than $n$. Then \ref{H1} and \ref{H2} hold. If
\ref{H3} fails, there is a nowhere-zero $\Ff$-flow by
\Cref{lem:reduce}. Let \ref{H3} hold. If some nontrivial common
interval of even size has both ratio classes of odd size, there is a
nowhere-zero $\Ff$-flow by \Cref{prop:blocks}. Otherwise \ref{H4}
holds as well. For $D=3$ there is a nowhere-zero $\Ff$-flow by
\Cref{prop:three}. For $D\ge 5$, \Cref{prop:five} gives a
nowhere-zero $\Ff$-flow unless $n=5$, $D=5$ and no two labels are both
$A$-adjacent and $B$-adjacent.
\end{proof}

\paragraph{Formalization.}
The \href{https://github.com/gexahedron/graph-puzzles-lean/tree/467e15a018e82384c474568ff4edb268c67ec505/GraphPuzzles/SignedPermutationSnarks}{Lean formalization}
proves \Cref{thm:main,thm:c5} and \Cref{cor:gap}. It includes the
calculation of both flow numbers of $P^{\sigma}$.
\Needspace{23\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}
% Keep reference text explicit for source-based bibliography extractors.

\endgroup
\end{document}